\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[a4paper,textwidth=160mm,textheight=240mm,centering,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs,needspace,xcolor,tikz,enumitem}
\usepackage[unicode,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162E41}
\definecolor{blue}{HTML}{184D72}
\definecolor{teal}{HTML}{006D63}
\definecolor{muted}{HTML}{3A5969}
\definecolor{light}{HTML}{EEF6F6}
\usetikzlibrary{arrows.meta,calc}
\definecolor{copper}{HTML}{AC4A1D}
\definecolor{guide}{HTML}{A8BBC5}
\tikzset{
  paper drawing/.style={font=\small,text=ink,line join=round,line cap=round,
    every node/.style={inner sep=2pt},>=Stealth},
  axis rule/.style={muted,thin,-{Stealth[length=4pt]}},
  faint rule/.style={guide,line width=.42pt},
  fine guide/.style={guide,densely dashed,line width=.5pt},
  main curve/.style={teal,line width=1.25pt},
  alt curve/.style={copper,line width=1.1pt,dash pattern=on 4pt off 2pt},
  stage/.style={font=\small\bfseries,text=blue,align=center}
}
\hypersetup{hidelinks,
  pdftitle={Construction of Conforming Macro-Elements and Extendability of Supersplines on Partial Barycentric Subdivisions},
  pdfsubject={Facewise interpolation, boundary lifting and extendability}}
\renewcommand{\arraystretch}{1.16}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\step}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\starS}{S_k^{\old,\ssv^\ast}}
\newcommand{\sectionstart}[1]{\par\Needspace{8\baselineskip}\section{#1}}
\newcommand{\sect}[1]{\par\Needspace{6\baselineskip}\subsection{#1}}
\setlist[enumerate]{leftmargin=2.7em,itemsep=1pt,topsep=3pt,parsep=0pt,label=\textup{(\roman*)}}
\newcommand{\PP}{\mathbb P}
\newcommand{\TT}{\mathcal T}
\newcommand{\D}{\mathcal D}
\newcommand{\cW}{\mathcal W}
\newcommand{\cod}{\operatorname{codim}}
\newcommand{\Reg}{\operatorname{relint}}
\newcommand{\old}{\boldsymbol r}
\newcommand{\RR}{\boldsymbol R}
\newcommand{\ssv}{\boldsymbol s}
\newcommand{\raw}{S_k^{\old}}
\newcommand{\wt}{S_k^{\old,\ssv}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\one}{\mathbf1}

\newcommand{\tv}{\boldsymbol t}
\newcommand{\Vt}{S_k^{\old,\tv}}
\newcommand{\ce}[1]{\lceil #1\rceil}
\title[Supersplines on partial barycentric subdivisions]{Construction of $C^r$ Conforming Macro-Elements\\
and Extendability of Supersplines\\
on Partial Barycentric Subdivisions}

\begin{document}
\begin{abstract}
We construct $C^r$ conforming macro-elements on partial barycentric subdivisions of simplices in arbitrary dimension. The matching order across an original face and the regularity of the traces within it are prescribed separately. For this family, extendability from every submesh is equivalent to assembly by unisolvent degrees of freedom shared on the original faces. We characterize the largest extendable space under a fixed matching rule and obtain sharp lower bounds on matching orders and degree. For arbitrary trace orders we give successive integer intervals for their admissible values and, conversely, the interval of admissible degrees. The proof uses a degree-preserving boundary lifting and moments against functions with homogeneous boundary data. On the full barycentric subdivision of a tetrahedron with matching orders $(1,1,2)$, the minimum degree is four. At that degree the only admissible facet and edge trace orders are $(2,3)$, giving $80$ degrees of freedom.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Consider a tetrahedron with its full barycentric subdivision. We seek a $C^1$ macro-element of piecewise degree four with second derivatives shared at the original vertices. Each vertex carries $10$ numbers. Once these $40$ numbers have been prescribed, how many more do we need on each edge? Can we then prescribe data independently on each triangular face? Can one piecewise quartic realize the values and normal derivatives on all four faces simultaneously?

We first address the construction. We proceed from vertices to edges, then to triangular faces and finally to the cell itself. In this example each edge contributes two moments and each triangular face seven. There are no interior degrees of freedom, giving $40+12+28=80$ in all. This count requires that we can prescribe the new moments arbitrarily at every stage while retaining all earlier data. Theorem~\ref{th:dof} gives the degrees of freedom in arbitrary dimension. Lemma~\ref{th:lift} supplies the required degree-preserving boundary lifting.

The second question starts with a prescribed spline space. Relaxing the regularity of the edge or face traces may enlarge the local space. Can every additional local function still be matched to arbitrary neighboring cells? For example, two tetrahedra meeting at just one vertex may agree in value and gradient there, yet filling in the surrounding tetrahedra may force a mixed second derivative to take two different values, as in Example~\ref{ex:vertex}. Theorem~\ref{th:main} characterizes the spaces for which every function on every submesh extends. Theorem~\ref{th:intervals} reduces the local space comparison to an integer test.

On unsubdivided simplices, Hu, Lin and Wu~\cite{hlw} used an intrinsic decomposition of the simplicial lattice to construct $C^r$ conforming elements in arbitrary dimension. Hu, Lin, Wu and Yuan~\cite{hlwy} used extendability to prove the necessity of the corresponding smoothness and degree bounds. If face degrees of freedom can be assigned independently, an extension is obtained by retaining their values on the submesh and setting all remaining degrees of freedom to zero. The converse requires a construction of such degrees of freedom for the given space.

Subdividing each simplex allows piecewise polynomial shape functions. Classical examples include the planar Clough--Tocher three-split~\cite{ct} and Powell--Sabin six-split~\cite{ps}, and the three-dimensional Alfeld split~\cite{alfeld}. Lai and Schumaker~\cite{ls} studied macro-elements and stable local bases on Clough--Tocher triangulations. Schenck~\cite{schenck} investigated the dimension of splines on the Alfeld split. Lin, Speleers and Wu~\cite{lsw} constructed Alfeld macro-elements in arbitrary dimension with prescribed smoothness at the split point.

Once a common face is subdivided, the trace on it may itself be piecewise polynomial. For example, an interface line on the common triangular face of two tetrahedra generally extends into the two tetrahedra along different planes. If the same boundary data must work for every position of the neighboring tetrahedron, the polynomial pieces on the two sides of the line may have to agree to higher order. We use this observation to derive lower bounds on trace regularity. For supersmoothness shared by all splines at a point of a fixed subdivision, see~\cite{floater}.

Section~\ref{sec:space} fixes the definitions. Section~\ref{sec:main} states the main results. When the trace orders are free, Theorem~\ref{th:choice} and Corollary~\ref{th:min} give the matching and degree bounds. For a prescribed space, first check whether Theorem~\ref{th:numbers} applies. Theorem~\ref{th:intervals} covers all remaining cases. The proofs begin in Section~\ref{sec:lift}.
\sectionstart{Partial barycentric subdivisions and smoothness conditions}\label{sec:space}
\sect{Meshes and induced subdivisions}
Let $\TT$ be a conforming simplicial mesh in $\mathbb R^d$. It consists of finitely many closed nondegenerate $d$-simplices and all their nonempty faces. Two simplices are either disjoint or meet in a common face. Write $\Omega=|\TT|$. We call an original $d$-simplex a macro-element. Its faces include its vertices and the simplex itself. A proper face is a nonempty face other than the simplex itself. Thus the proper faces of a tetrahedron are its vertices, edges and triangular faces. Unless otherwise stated, codimension is measured by $m=d-\dim F$. We write $T F$ for the linear space parallel to $F$, $N F=(T F)^\perp$ for its normal space, $[H,P]$ for the convex hull of $H$ and the point $P$, and $\Reg H$ for the relative interior of $H$.

Let $\PP_k(F)$ be the space of real polynomials of degree at most $k$ on $\operatorname{aff}F$, restricted to $F$. Write $D_v^n$ for the directional derivative of order $n$ along a constant vector $v$, and $D^\alpha$ for a partial derivative in multi-index notation. Derivatives through order $a$ include the function value. A piecewise polynomial is $C^a$ if, on the intersection of any two subsimplices, the two polynomial pieces agree pointwise in all derivatives through order $a$. We write $u|_F$ for the restriction of $u$ to $F$, also called the trace of $u$ on $F$. The condition $u|_F\in C^a(F)$ concerns only derivatives tangential to $F$.

Let $d\ge2$ and $k\ge0$ be integers. Let $\old=(r_1,\ldots,r_d)$ be a nondecreasing vector of positive integers with $r_1=r$. Fix an integer $0\le q\le d$ and put $\ell=d+1-q$. Starting with the faces of dimension $\ell$ and proceeding in order of increasing dimension, cone the subdivision of the boundary of each face to its barycenter. Denote the resulting mesh by $\TT_q$. The choices $q=0,1,d$ give, respectively, no subdivision, the Alfeld split, and the full barycentric subdivision. Hereafter, faces belong to the original mesh, and the simplices produced by subdivision are called subcells. In two dimensions, $q=1,2$ give the barycentric versions of the Clough--Tocher three-split and the Powell--Sabin six-split.
\sect{Splines, supersplines and traces on faces}\label{sec:alignment}
Write $K_q=\TT_q|_K$ for the induced subdivision of a macro-element $K$ and $F_q=\TT_q|_F$ for that of an original face $F$. A member of $\PP_k(K)$ is a single polynomial. For piecewise polynomials we must also specify where derivatives agree and through which order.

\begin{definition}[Spline and superspline spaces]\label{def:space}
Let $\TT_q^{(d)}$ be the set of all $d$-dimensional subcells, $\TT_q(x)=\{\tau\in\TT_q^{(d)}:x\in\tau\}$ and $u_\tau=u|_\tau$. For a scalar $r$ define
\[
 S_k^r(\TT_q)=
 \{u\in C^r(\Omega): u_\tau\in\PP_k(\tau)\ \text{for every}\ \tau\in\TT_q^{(d)}\}.
\]
By the convention in Section~\ref{sec:space}, membership in $C^r(\Omega)$ requires all $\tau\in\TT_q(x)$ to give the same derivatives through order $r$ at each $x\in\Omega$. For a vector $\old=(r_1,\ldots,r_d)$ with $r_1=r$, we further require matching through order $r_m$ on the original faces of codimension $m$. Writing $\mathcal F_m(\TT)$ for the set of these faces, define
\[
 \raw(\TT_q)=
 \left\{u\in S_k^r(\TT_q)\ \middle|\
 \begin{array}{l}
 D^\alpha u_\tau(x)=D^\alpha u_{\tau'}(x)\\
 1\le m\le d,\quad F\in\mathcal F_m(\TT),\quad x\in F,\\
 \tau,\tau'\in\TT_q(x),\quad |\alpha|\le r_m
 \end{array}\right\}.
\]
The equality holds for every indicated choice, including two subcells of the same macro-element. We call $\raw$ the original space. New barycenters carry no separate matching conditions. For $\ssv=(s_0,\ldots,s_{d-1})$ with $s_0=r$ and all other entries nonnegative integers, define
\begin{equation}\label{eq:space}
 \wt(\TT_q)=\{u\in\raw(\TT_q)\mid
 D^\alpha u|_F\in C^{s_m-|\alpha|}(F),\
 |\alpha|\le r_m,\ F\in\mathcal F_m(\TT),\ 1\le m<d\}.
\end{equation}
The regularity in~\eqref{eq:space} is tested along $F$ alone. A negative exponent $s_m-|\alpha|$ imposes no condition. For an original mesh consisting of one macro-element $K$ and its faces, the three spaces are denoted by $S_k^r(K_q)$, $\raw(K_q)$ and $\wt(K_q)$.
\end{definition}

This local definition uses only the data on $K_q$. It does not assume that a function extends to a larger mesh. By definition,
\[
 \PP_k(K)\ \subseteq\ \wt(K_q)\ \subseteq\ \raw(K_q)\ \subseteq\ S_k^r(K_q).
\]
For $q=0$ all four local spaces equal $\PP_k(K)$. Even when $q>0$, if $k\le r$ then adjacent pieces have identical Taylor expansions through degree $k$ at a common point, so they form a single polynomial. In general the inclusions can be strict. If every $r_m=r$, then $\raw=S_k^r$. If $q\le1$, all original proper faces are unsubdivided, so $\wt=\raw$. For any $q$, taking $s_1=\cdots=s_{d-1}=0$ also gives $\raw$. We omit the argument when referring to a family of spaces.

\step{Matching orders and trace regularity}
The order $r_m$ specifies which derivatives have common values on $F$. The order $s_m$ controls the regularity of these values as functions on $F$. If $s_m\le|\alpha|$, single-valuedness already gives~\eqref{eq:space}. If $s_m\ge k$, each prescribed derivative trace is a single polynomial on $F$. Indeed, a derivative of order $j$ has degree at most $k-j$, and the Taylor coefficients of adjacent trace pieces coincide through order $k-j$ at a common point. Only faces with $1\le m<q$ can be subdivided, so one may take $s_m=0$ on all other positive-dimensional proper faces.
\sect{Sharing degrees of freedom on original faces}
Fix $d,q,k,\old,\ssv$. Write $V(K_q)$ for a general local space determined by $K$ and its induced subdivision. Matching derivatives according to $\old$ on each common face of the original mesh and on all its subfaces gives the global space $V(\TT_q)$.
\begin{definition}[Finite element construction]\label{def:fem}
We say that $V$ \emph{admits a finite element construction} if each $K$ has degrees of freedom forming a basis of the dual space $V(K_q)^*$. Each degree of freedom is attached either to a proper face of $K$ or to $K$ itself. All cells incident to a face share the degrees of freedom attached to it. The assembled function belongs to $V(\TT_q)$ if and only if all shared degrees of freedom agree~\cite{hlwy}.
\end{definition}
The degrees of freedom attached to a face and the rules for evaluating them must be the same on every incident cell. Once the common face data have been fixed, the two cells remain free to choose their interior data independently.
\sect{Extension from a submesh}
From $\TT$ select any collection of whole original $d$-simplices and include all their nonempty faces to obtain $\TT'$. Retain the subdivision of every selected cell. We allow $\TT'$ to be disconnected and two cells to meet only at a vertex. Denote the induced subdivision by $\TT'_q=\TT_q|_{|\TT'|}$.
\begin{definition}[Extendability]\label{def:ext}
A family $V$ is \emph{extendable} if, for every conforming mesh $\TT$ and every such submesh $\TT'$, the restriction map
\[
 \operatorname{res}_{\TT'}:V(\TT_q)\longrightarrow V(\TT'_q),\qquad
 u\longmapsto u|_{|\TT'|}
\]
is onto. Equivalently, every function on $\TT'$ extends to $\TT$ without changing its values on any cell of $\TT'$.
\end{definition}
\sectionstart{Main results}\label{sec:main}
Fix $d,q,k,\old,\ssv$ and set $r_0=0$, $r_{d+1}=k-1$ and $s_0=r_1=r$. Only trace orders with $1\le m<q$ affect the space. The final matching inequality is a bound on the degree $k$.
\sect{Degrees of freedom on the original faces}
Define the required increments in matching order by
\begin{equation}\label{eq:increment}
 a_m=\begin{cases}
 \min\{r_m,\floor{s_{m-1}/2}\},&1\le m\le q,\\
 r_m,&q<m\le d.
 \end{cases}
\end{equation}
The construction uses the two bounds
\begin{equation}\label{eq:construct}
 \begin{aligned}
 s_m&\ge s_{m-1}+r_m &&(1\le m<q),\\
 r_{m+1}&\ge r_m+a_m &&(1\le m\le d).
 \end{aligned}
\end{equation}
For a positive-dimensional face $F$ of codimension $c$ and $0\le j\le r_c$, let $\mathcal N_{F,j}$ consist of the piecewise polynomials of degree at most $k-j$ on $F_q$ with regularity $C^{s_c-j}$ whose derivatives within $F$ through order $r_h-j$ vanish on each nonempty proper subface of codimension $h$. A negative regularity index imposes no condition. Fix a basis $\{\psi_{F,j,l}\}_{l=1}^{n_{F,j}}$ of this space.
\begin{theorem}[Construction of a conforming macro-element]\label{th:dof}
Under~\eqref{eq:construct}, the following degrees of freedom assemble to precisely $\wt(\TT_q)$ in the sense of Definition~\ref{def:fem}.
At each vertex take the value and all partial derivatives through order $r_d$. On every positive-dimensional proper face $F$ of the original mesh fix an orthonormal frame $n_F$ of the normal space. On every positive-dimensional face $F$, including $K$ itself, take the moments
\begin{equation}\label{eq:dof}
 \int_F (D_{n_F}^\beta u)\,\psi_{F,j,l}\,\mathrm dS,
 \qquad |\beta|=j\le r_{\cod F},\quad 1\le l\le n_{F,j}.
\end{equation}
For $F=K$ take only $j=0$ and set $D_{n_K}^0u=u$. Every assignment of values to these degrees of freedom is attained by a unique $u\in\wt(K_q)$. Adjacent cells agree in the degrees of freedom on a common face and all its subfaces if and only if their derivatives match as prescribed by $\old$.
\end{theorem}
\sect{Extendability of a prescribed space}
For arbitrary prescribed $\ssv$, define
\begin{equation}\label{eq:tb}
\begin{aligned}
 t_0&=r,\qquad t_m=\max\{s_m,t_{m-1}+r_m\}\quad(1\le m<d),\\
 b_m&=\begin{cases}
 \min\{r_m,\floor{t_{m-1}/2}\},&1\le m\le q,\\
 r_m,&q<m\le d.
 \end{cases}
\end{aligned}
\end{equation}
The vector $\tv$ is the least componentwise majorant of $\ssv$ satisfying $t_m\ge t_{m-1}+r_m$. Raising a trace order can shrink a local space or impose a condition already satisfied by every member.
\begin{theorem}[General criterion]\label{th:main}
Let $d\ge2$, $0\le q\le d$, $k\ge0$, $1\le r_1\le\cdots\le r_d$ and $s_0=r_1$, and let $s_1,\ldots,s_{d-1}$ be arbitrary nonnegative integers. The following statements are equivalent.
\begin{enumerate}
\item The family $\wt$ admits a finite element construction.
\item The family $\wt$ is extendable.
\item On a reference simplex $\widehat K$ and its induced subdivision $\widehat K_q$ the following two conditions hold.
\begin{equation}\label{eq:criterion}
\begin{aligned}
 &r_{m+1}\ge r_m+b_m\qquad(1\le m\le d),\\
 &\wt(\widehat K_q)=\Vt(\widehat K_q).
\end{aligned}
\end{equation}
\end{enumerate}
The last numerical inequality is $k\ge r_d+b_d+1$.
\end{theorem}
\begin{corollary}[Minimum degree under recursive trace bounds]\label{th:simple}
If $s_m\ge s_{m-1}+r_m$ for every $1\le m<q$, only the numerical inequalities in~\eqref{eq:criterion} need to be checked, and in $b_m$ we may replace $t_{m-1}$ by $s_{m-1}$. If the first $d-1$ inequalities hold, the least degree is $r_d+b_d+1$.
\end{corollary}
\begin{theorem}[Simplified criterion and two successive doublings]\label{th:numbers}
Conditions~\eqref{eq:construct} always suffice for extendability. Under either of the following hypotheses, extendability also implies~\eqref{eq:construct}.
\begin{enumerate}
\item For every $1\le h\le q-2$, we have $s_h\le3r_{h+1}+1$.
\item For every $2\le m<q$, we have $r_{m+1}<2r_m$ or $r_{m+2}<2r_{m+1}$.
\end{enumerate}
More precisely, if the family is extendable and $m$ is the first index in $1\le m<q$ with $s_m<s_{m-1}+r_m$, then $m\ge2$ and
\begin{equation}\label{eq:twice}
 s_{m-1}\ge3r_m+2,\qquad r_{m+1}\ge2r_m,\qquad r_{m+2}\ge2r_{m+1}.
\end{equation}
\end{theorem}
For example, when $d=q=3$, $\old=(1,1,2)$ and $k=5$, the pair $(s_1,s_2)=(5,1)$ is extendable. Here $s_1=3r_2+2$, $r_3=2r_2$ and $k-1=2r_3$. Thus one cannot replace the additive constant $1$ in \textup{(i)} by $2$ in general.
\sect{The largest space for a fixed matching rule}
Set
\begin{equation}\label{eq:star}
 s_0^\ast=r,\qquad s_m^\ast=r+\sum_{i=1}^m r_i\quad(1\le m<d).
\end{equation}
\begin{theorem}[Existence with freely chosen trace orders]\label{th:choice}
Fix $d,q,k,\old$. Some choice of $\ssv$ makes $\wt$ extendable if and only if $\starS$ is extendable. This holds precisely when
\begin{equation}\label{eq:choice}
 r_{m+1}\ge
 \begin{cases}
 r_m+\displaystyle\left\lfloor\frac{r+\sum_{i=1}^{m-1}r_i}{2}\right\rfloor,&1\le m\le q,\\[2pt]
 2r_m,&q<m\le d .
 \end{cases}
\end{equation}
In this case $s_h^\ast\le2r_{h+1}$ for $1\le h<q$.
\end{theorem}
The next comparison includes all local subspaces containing $\PP_k$ with the same assembly rule.
\begin{theorem}[The largest extendable subspace and the original space]\label{th:max}
Suppose $\PP_k(K)\subseteq V(K_q)\subseteq\raw(K_q)$, each $V(K_q)$ depends only on $K$, and assembly requires exactly the derivative matching prescribed by $\old$. If $V$ is extendable, then for every $K$ we have $V(K_q)\subseteq\starS(K_q)$. When $\ssv^\ast$ satisfies the numerical conditions of the extendability criterion, $\starS$ is the largest extendable space in this class under inclusion.

If $q\le1$, then $\raw=\starS$. If $q\ge2$, for every fixed degree $k$ there exists a conforming mesh on which $\raw$ fails to be extendable.
\end{theorem}
When~\eqref{eq:choice} fails, Theorem~\ref{th:choice} excludes the spaces of the form~\eqref{eq:space}. The inclusion alone does not exclude a smaller extendable subspace in the wider class of $V$.
\begin{corollary}[Componentwise minimum of the continuity vector]\label{th:min}
Fix $d,q,r$. Among the parameters $\old,\ssv,k$ allowed in~\eqref{eq:space}, start with $r_1^\ast=r$. Using~\eqref{eq:star} and the previously computed $r_i^\ast$ to obtain $s_{m-1}^\ast$, set successively
\begin{equation}\label{eq:min}
 r_{m+1}^\ast=
 \begin{cases}
 r_m^\ast+\floor{s_{m-1}^\ast/2},&m\le q,\\
 2r_m^\ast,&m>q,
 \end{cases}
 \qquad k_{\min}=r_{d+1}^\ast+1 .
\end{equation}
Then $(r_1^\ast,\ldots,r_d^\ast)$ and $k_{\min}$ are attained simultaneously. Each entry is at most the corresponding entry of any extendable choice.
If $k=k_{\min}$ and the family is extendable, then $\old=\old^\ast$ and $s_m\ge s_{m-1}+r_m$ for every $1\le m<q$.
\end{corollary}
\sect{No subdivision, the Alfeld split and two stages}
\begin{corollary}[Explicit criteria for at most two stages]\label{th:special}
For $q\le2$, conditions~\eqref{eq:construct} are necessary and sufficient without further hypotheses. In detail, the criteria are as follows.
\begin{enumerate}
\item With no subdivision, $r_{m+1}\ge2r_m$ for $1\le m\le d$. The minimum degree is $2^dr+1$, as in~\cite{hlwy}.
\item For the barycentric Alfeld split, only the first step changes to $r_2\ge\floor{3r/2}$. The bounds $r_{m+1}\ge2r_m$ still apply for $2\le m\le d$. The minimum degree is $2^{d-1}\floor{3r/2}+1$.
\item For $q=2$, the only active trace order is $s_1$. The conditions are
\[
\begin{gathered}
 s_1\ge 2r,\qquad r_2\ge\floor{3r/2},\qquad
 r_3\ge r_2+\min\{r_2,\floor{s_1/2}\},\\
 r_{m+1}\ge2r_m\qquad(3\le m\le d).
\end{gathered}
\]
\end{enumerate}
\end{corollary}
Table~\ref{tab:comparison} compares the minimum degrees across subdivisions at $r=1$. Table~\ref{tab:min} gives one choice of trace orders attaining all the bounds on full barycentric subdivisions.
\begin{table}[!htb]\centering\small
\caption{Least matching orders and degrees for $C^1$ macro-elements as the subdivision varies.}\label{tab:comparison}
\begin{tabular}{cccl@{\qquad}cccl}\toprule
$d$&$q$&$\old^\ast$&$k_{\min}$&$d$&$q$&$\old^\ast$&$k_{\min}$\\\midrule
2&0&$(1,2)$&5 &3&3&$(1,1,2)$&4\\
2&1&$(1,1)$&3 &4&0&$(1,2,4,8)$&17\\
2&2&$(1,1)$&3 &4&1&$(1,1,2,4)$&9\\
3&0&$(1,2,4)$&9 &4&2&$(1,1,2,4)$&9\\
3&1&$(1,1,2)$&5 &4&3&$(1,1,2,3)$&7\\
3&2&$(1,1,2)$&5 &4&4&$(1,1,2,3)$&6\\\bottomrule
\end{tabular}
\end{table}
\begin{table}[!htb]\centering
\caption{Componentwise minimal matching orders, minimum degree and one admissible choice of trace orders on the full barycentric subdivision.}\label{tab:min}
\begin{tabular}{ccccc}\toprule
$d$&$r$&$\old$&$(s_0,\ldots,s_{d-1})$&$k_{\min}$\\\midrule
2&1&$(1,1)$&$(1,2)$&3\\
3&1&$(1,1,2)$&$(1,2,3)$&4\\
4&1&$(1,1,2,3)$&$(1,2,3,5)$&6\\
5&1&$(1,1,2,3,5)$&$(1,2,3,5,8)$&10\\
2&2&$(2,3)$&$(2,4)$&6\\
3&2&$(2,3,5)$&$(2,4,7)$&9\\
4&2&$(2,3,5,8)$&$(2,4,7,12)$&15\\\bottomrule
\end{tabular}
\end{table}
\step{Minimum matching order at original vertices for $C^r$ macro-elements}
An original vertex has codimension $d$, so its matching order is $r_d$. Fix $r_1=r\ge1$ and define $\rho_i=\rho_i(r)$ by
\begin{equation}\label{eq:rho-rec}
 \rho_1=r,\qquad
 \rho_{i+1}=\rho_i+
 \left\lfloor\frac{r+\sum_{a=1}^{i-1}\rho_a}{2}\right\rfloor
 \quad(i\ge1).
\end{equation}
In the family of Corollary~\ref{th:min}, set $h=\min\{q,d-1\}$. The minimum vertex order and minimum degree are
\[
 r_d^\ast=2^{d-1-h}\rho_{h+1}(r),\qquad
 k_{\min}=1+2^{d-q}\rho_{q+1}(r).
\]
If the subdivision depth is free, both $q=d-1$ and $q=d$ attain the least vertex order $\rho_d(r)$. For $r=1$, the values of $\rho_d(1)$ in dimensions $2,3,4,5,6$ are $1,2,3,5,9$, respectively. For example, a fully subdivided tetrahedron requires a common value, gradient and Hessian at each original vertex, giving $1+3+6=10$ data. Increasing the degree cannot reduce the vertex order to one. See Example~\ref{ex:vertex}.

The minimum vertex order on an unrefined simplex is $2^{d-1}r$. On the full barycentric subdivision, for every positive integer $r$ we have as $d\to\infty$
\[
 \rho_d(r)\sim C_r\left(1+\frac1{\sqrt2}\right)^d,\qquad
 C_r=\frac r2+O(1)\quad(r\to\infty).
\]
Thus $\rho_d(r)/(2^{d-1}r)\to0$. Theorem~\ref{th:rho} gives a series for $C_r$, an exact rounding formula and the asymptotics as $r$ increases in fixed dimension.

\sect{Integer intervals for arbitrary parameters}\label{sec:ranges}
First check $\old,k$ against~\eqref{eq:choice}. If the bounds hold, choose $s_1,\dots,s_{q-1}$ in order. The upper bounds $U_m$ depend on the subsequent matching orders and the degree, so they can be computed in advance by working backwards. The lower bounds $L_m$ depend also on the previously chosen trace orders and are computed forwards.

\step{Upper bounds}Set $\Delta_m=r_{m+1}-r_m$ and $U_q=+\infty$. For $m=q,\ldots,1$ compute
\begin{equation}\label{eq:backward}
 U_{m-1}=
 \begin{cases}
 \min\{U_m-r_m,\,2\Delta_m+1\},&\Delta_m<r_m,\\
 U_m-r_m,&\Delta_m\ge r_m .
 \end{cases}
\end{equation}
If $\Delta_m<r_m$, condition~\eqref{eq:criterion} requires $t_{m-1}\le2\Delta_m+1$. For $m<q$ we must also subtract $r_m$ from $U_m$ to allow for the required increment at the next level.

\step{Lower bounds}
For $q\le1$ no lower bounds need to be computed. Otherwise, write $x_+=\max(x,0)$ and define
\begin{equation}\label{eq:cap}
 \Phi_i(a)=\left\lfloor\frac{(k-a)_+}{d+1-i}\right\rfloor+
            \left\lceil\frac{(k-a)_+}{d+1-i}\right\rceil,\qquad 1\le i<q.
\end{equation}
Values and positive-order derivatives require different bounds. For $1\le m<q$ precompute the following two quantities, with empty maxima set to zero throughout this subsection.
\begin{equation}\label{eq:capacities}
\begin{aligned}
 C_m^+&=\max_{m<i<q}\Phi_i(r_i+1),\\
 C_m^0&=\max_{m<i<q}\Phi_i\bigl(\max\{r_i+1,(i-m)(r_{m+1}+1)\}\bigr).
\end{aligned}
\end{equation}
Set $H_0(j)=r$. At level $m$, let $T_m=t_{m-1}+r_m$ and let $I_m(j)$ denote the lower bound on smoothness inherited from higher-dimensional faces. It applies to the coefficient of a monomial of total degree $j$ in the missing homogeneous barycentric coordinates. Proposition~\ref{th:rank} explains how these coefficients relate to physical normal derivatives. Use $C_m(j)=C_m^0$ for $j=0$ and $C_m(j)=C_m^+$ for $j>0$. Compute
\begin{equation}\label{eq:lower}
\begin{aligned}
 I_m(j)&=H_{m-1}\!\left(\left\lfloor (m-1)j/m\right\rfloor\right),\\
 W_m(j)&=\min\{T_m-j,\ \max\{\Phi_m(j),C_m(j)\}\},\\
 L_m&=\max_{\substack{0\le j\le r_m\\ I_m(j)< W_m(j)}}\bigl(j+W_m(j)\bigr).
\end{aligned}
\end{equation}
Each $j$ requires $\max\{I_m(j),s_m-j\}\ge W_m(j)$. If $I_m(j)\ge W_m(j)$, the higher-dimensional faces already give enough regularity. Otherwise $s_m\ge j+W_m(j)$ is required. The largest such bound is $L_m$. Once $s_m$ is chosen, update $t_m=\max(s_m,T_m)$ and set
\begin{equation}\label{eq:inheritrow}
 H_m(j)=
 \begin{cases}
 \max\{I_m(j),s_m-j\},&0\le j\le r_m,\\
 I_m(j),&j>r_m .
 \end{cases}
\end{equation}
For $q\ge2$, one row for $0\le j\le r_{q-1}$ suffices. The second case matters because a later level can use indices above $r_m$.
\begin{theorem}[Admissible intervals for the trace orders]\label{th:intervals}
Let $1\le r_1=r\le r_2\le\cdots\le r_d$ and $r_{d+1}=k-1$. For any prescribed $\ssv$, the family $\wt$ is extendable if and only if
\begin{equation}\label{eq:intervals}
\begin{aligned}
 r_{m+1}&\ge r_m+
  \left\lfloor\frac{r+\sum_{i=1}^{m-1}r_i}{2}\right\rfloor
    &&(1\le m\le q),\\
 r_{m+1}&\ge 2r_m &&(q<m\le d),\\
 L_m&\le s_m\le U_m &&(1\le m<q).
\end{aligned}
\end{equation}
The first two lines involve only matching orders and degree. If they hold and the earlier choices lie in their respective intervals, the current interval is nonempty and every integer in it admits an extendable completion. The third line is vacuous for $q\le1$.
\end{theorem}
\Needspace{23\baselineskip}
\sect{Computing the trace intervals on a tetrahedron}\label{sec:traceexample}
Take the full barycentric subdivision with $d=q=3$ and $\old=(1,1,2)$. The orders $s_1$ and $s_2$ control regularity within facets and along edges, respectively. The vertex order is already fixed at $r_3=2$. The three matching inequalities in~\eqref{eq:intervals} reduce to $r_2\ge1$, $r_3\ge2$ and $k-1\ge3$. Start at the minimum degree $k=4$.

\step{Work backwards from the degree}
Since $r_4=k-1=3$, we have $(\Delta_1,\Delta_2,\Delta_3)=(0,1,1)$. Starting from $U_3=+\infty$, recurrence~\eqref{eq:backward} gives
\[
\begin{aligned}
 U_2&=\min\{U_3-2,\,2\cdot1+1\}=3,\\
 U_1&=U_2-1=2,\\
 U_0&=\min\{U_1-1,\,2\cdot0+1\}=1.
\end{aligned}
\]
At the second step $\Delta_2=r_2$, so only $U_2-1$ applies. The bound $U_0=1$ agrees with $r_1=1$. Thus $s_1\le2$ and $s_2\le3$. We still need the lower bounds.

\step{Find the lower bound on the facets}
Both levels require only $j=0,1$. Since $d=3$, we obtain $\Phi_1(0)=\floor{4/3}+\ce{4/3}=3$, $\Phi_1(1)=2$ and $\Phi_2(a)=4-a$ for $0\le a\le4$. The only index in~\eqref{eq:capacities} at the first level is $i=2$, so $C_1^0=C_1^+=\Phi_2(2)=2$. At the second level $C_2^0=C_2^+=0$.

Here $T_1=t_0+r_1=2$ and $I_1(0)=I_1(1)=1$. For $j=0$,
\[
 W_1(0)=\min\{2,\max\{3,2\}\}=2> I_1(0).
\]
This row gives $s_1\ge 0+2=2$. For $j=1$ we have $W_1(1)=1=I_1(1)$, which adds no restriction. Thus $L_1=U_1=2$ forces $s_1=2$.

\step{Pass from facets to edges}
Now $t_1=2$, $H_1(0)=2$ and $H_1(1)=1$. Since $\floor{j/2}=0$ for $j=0,1$, both orders use $H_1(0)$, giving $I_2(0)=I_2(1)=2$. With $T_2=t_1+r_2=3$ we obtain the table below. The last column includes $j+W_m(j)$ only when $I_m(j)<W_m(j)$. A dash excludes that row from the maximum.
\begin{center}
\small
\begin{tabular}{cccccccc}
\toprule
$m$ & $j$ & $T_m$ & $I_m(j)$ & $\Phi_m(j)$ & $C_m(j)$ & $W_m(j)$ & Bound on $s_m$\\
\midrule
1&0&2&1&3&2&2&$2$\\
1&1&2&1&2&2&1&---\\
\midrule
2&0&3&2&4&0&3&$3$\\
2&1&3&2&3&0&2&---\\
\bottomrule
\end{tabular}
\end{center}
Thus $L_2=3=U_2$. The only admissible pair at degree four is $(s_1,s_2)=(2,3)$.

\step{Raise the degree to five}
Now $\Delta_3=2=r_3$, so $U_2=U_1=+\infty$. The first level still gives $L_1=2$. For any $s_1\ge2$ the second level gives
\[
 I_2(0)=I_2(1)=s_1,\quad
 W_2(0)=\min\{s_1+1,5\},\quad W_2(1)=\min\{s_1,4\}.
\]
Only $j=0$ can add a restriction. For $2\le s_1\le4$ we get $L_2=s_1+1$. For $s_1\ge5$ neither row contributes, giving $L_2=0$. The value and first derivatives on each facet are then single polynomials, so their edge traces already satisfy every regularity condition.

\Needspace{27\baselineskip}
\sect{Choosing the degree for prescribed matching and trace orders}\label{sec:degreeinterval}
For fixed $\old$ and $\ssv$, increasing the degree may introduce local functions that violate equality in Theorem~\ref{th:main}. Every degree meeting the numerical bounds at or above the upper endpoint gives such a difference.
\begin{corollary}[Degree interval for fixed orders]\label{th:window}
Fix $d,q,\old,\ssv$. If any of the first $d-1$ numerical bounds in~\eqref{eq:criterion} fails, no degree works. Otherwise the admissible degrees are precisely
\begin{equation}\label{eq:window}
 K_-\le k<K_+,\qquad K_-=r_d+b_d+1 .
\end{equation}
The interval may be empty. Its upper endpoint is infinite exactly when $s_m\ge s_{m-1}+r_m$ for all $1\le m<q$. Formula~\eqref{eq:firstdegree} gives the finite endpoint.
\end{corollary}
To compute the upper endpoint, consider only levels $1\le m<q$ with $s_m<t_m$. At each such level put $p_j=1+H_m(j)$ and set
\[
 F_i(p)=p+(d-i-1)\floor{p/2},\qquad
 J=J_m=\max\{0\le j\le r_m:j+p_j\le t_m\}.
\]
Take two separate one-index minima at each level, then minimize over levels. Empty minima equal $+\infty$.
\begin{equation}\label{eq:firstdegree}
\begin{aligned}
 D_m^{(0)}&=\min_{0\le j\le J}\{j+F_m(p_j)\},\\
 D_m^{(+)}&=\min_{1\le u<q-m}
 \left\{F_{m+u}(p_J)+\max\{r_{m+u}+1,\ J+u(r_{m+1}+1-J)\}\right\},\\
 K_+&=\min_{\substack{1\le m<q\\s_m<t_m}}\min\{D_m^{(0)},D_m^{(+)}\}.
\end{aligned}
\end{equation}
For example, take $d=q=3$, $\old=(1,1,2)$ and $s_1=5$. For $k=5$ any $s_2\ge0$ works, whereas $k=6$ requires $s_2\ge6$. Equivalently, fixing $(s_1,s_2)=(5,1)$ gives the degree interval $5\le k<6$.
For the same $\old=(1,1,2)$, the pair $(s_1,s_2)=(2,3)$ admits every $k\ge4$. Lowering the orders to $(2,2)$ leaves $K_-=4$, but~\eqref{eq:firstdegree} gives $K_+=3$ at $m=2$, $j=0$. The interval is empty.
\par\medskip\noindent\begin{minipage}{\linewidth}\small\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}\toprule
Question & Results & Proofs in Sections\\\midrule
Unisolvence & Theorem~\ref{th:dof} & \ref{sec:lift}, \ref{sec:prooflift}\\
Construction and extendability & Theorem~\ref{th:main}, Corollary~\ref{th:simple} & \ref{sec:suff}, \ref{sec:force}\\
Simplified test and special cases & Theorem~\ref{th:numbers}, Corollary~\ref{th:special} & \ref{sec:directproof}, \ref{sec:optimalproof}\\
Largest space and least degree & Theorems~\ref{th:choice}, \ref{th:max}, Corollary~\ref{th:min} & \ref{sec:force}, \ref{sec:rank}\\
Trace and degree intervals & Theorem~\ref{th:intervals}, Corollary~\ref{th:window} & \ref{sec:integer}, \ref{sec:intervalproof}\\\bottomrule
\end{tabular*}\end{minipage}\par
\par\smallskip Section~\ref{sec:illustrations} illustrates the spaces, Section~\ref{sec:low} gives the two- and three-dimensional classification, and Section~\ref{sec:checks} checks dimensions and counts.
\sectionstart{Geometry and examples of trace conditions}\label{sec:illustrations}
\sect{Barycentric coordinates and induced subdivisions}
For $K=[V_0,\ldots,V_d]$, write $\lambda_i$ for the barycentric coordinate associated with $V_i$. For each nonempty set $J$ of vertex indices, let $b_J=|J|^{-1}\sum_{i\in J}V_i$. If $\pi$ is a permutation of the vertices and $J_i$ consists of its first $i$ indices, the subcells and their number are given by
\[
 [V_{\pi(1)},\ldots,V_{\pi(\ell)},b_{J_{\ell+1}},\ldots,b_{J_{d+1}}],
 \qquad N_{q,d}=\frac{(d+1)!}{\ell!}.
\]
A face with $N$ barycentric coordinates is left intact if $N\le\ell$. Otherwise the subcell associated with $\pi$ is described by the following inequalities, with no prescribed order among the first $\ell$ coordinates.
\[
 \min_{i\le\ell}\lambda_{\pi(i)}\ \ge\ \lambda_{\pi(\ell+1)}\ge\cdots\ge\lambda_{\pi(N)}\ge0.
\]
To verify that the two descriptions agree, suppose there are currently $N>\ell$ coordinates and their minimum is $a$. Subtracting $a\one$ leaves a nonnegative vector with at least one zero entry. The part removed gives the current barycenter the coefficient $Na$. Repeat on the remaining face until $\ell$ coordinates remain. Permuting the first $\ell$ indices therefore leaves the subcell unchanged, so each subcell corresponds to exactly $\ell!$ permutations.

A point of $\Reg H$ is generic if its positive barycentric coordinates are pairwise distinct. This convention includes vertices. For $\cod H=m\ge2$, near a generic point of the base in $[H,P,Q]$ the two added coordinates $x,y$ are the smallest. The simplex $[H,P,Q]$ has $d+3-m$ coordinates, so precisely when $m-1\le q$ there is a local interface $x=y$. Otherwise no further subdivision occurs nearby.
 
This agrees with the coordinate description of Ahmad and Welker~\cite{aw} for $\operatorname{sd}_\ell$. In the construction of Floater and Hu~\cite[Section 5.4]{floater} for $\Delta_{\ell,d}$ one may choose a general interior point at each step. Here we use the barycenter of every face. Figure~\ref{fig:split} illustrates the three-dimensional case. Some low-degree constructions place a face point where the segment joining the incenters of adjacent cells meets the common face~\cite{fabien}. Fixed barycenters generally lack this collinearity, so the geometric assumptions behind those constructions differ from those of our degree bounds.
\begin{figure}[!htb]\centering
\begin{tikzpicture}[font=\small,line join=round]
\foreach \i/\s/\n in {0/$q=1$/4,1/$q=2$/12,2/$q=3$/24}{
\begin{scope}[xshift=\i*5.2cm]
\coordinate (a) at (-1.7,0);\coordinate (b) at (1.7,0);\coordinate (c) at (0,2.4);\coordinate (o) at (0,.8);
\filldraw[fill=light,draw=ink,thick] (a)--(b)--(c)--cycle;
\ifnum\i>0
\fill[teal!12] (a)--(o)--(b)--cycle;
\draw[blue,thick] (a)--(o)--(b) (o)--(c) (a)--(b);
\fill[blue] (o) circle (1.6pt);
\fi
\ifnum\i>1
\foreach \p in {(0,0),(-.85,1.2),(.85,1.2)}{
\draw[teal,thick] (o)--\p;\fill[teal] \p circle(1.6pt);}
\fi
\node[align=center] at (0,-.58) {\s\\$N=\n$};
\end{scope}}
\end{tikzpicture}
\caption{Subdivisions induced on a triangular face of the original tetrahedron for $q=1,2,3$, from left to right. Coning the small triangles on all four faces to the tetrahedral barycenter gives $N=4,12,24$ subtetrahedra, respectively.}\label{fig:split}
\end{figure}
\sect{Trace conditions and classical elements}
In Figure~\ref{fig:twotraces} two triangles meet along $E=AB$. Take $d=q=2$, $k=3$ and $\old=(1,1)$. Let $\xi$ vary linearly from $-1$ to $1$ along $E$ and remain constant in the normal direction. By symmetry the line $\xi=0$ follows subdivision edges in both triangles. Put $\xi_+=\max(\xi,0)$. Both $\xi_+^2$ and $\xi_+^3$ belong to $S_3^{(1,1)}(\TT_2)$. For $\ssv=(1,2)$ the second derivatives of $\xi_+^2|_E$ at the midpoint are $0$ and $2$ on the two sides, so this function is excluded. The function $\xi_+^3$ is $C^2$ on the entire mesh and satisfies every trace condition.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[paper drawing]
\begin{scope}
 \coordinate (a) at (-2.52,0); \coordinate (b) at (2.52,0);
 \foreach \d in {-1,1}{
  \coordinate (c) at (0,1.86*\d);
  \coordinate (g) at (0,.62*\d);
  \fill[teal!9] (a)--(c)--(0,0)--cycle;
  \fill[copper!9] (b)--(c)--(0,0)--cycle;
  \draw[ink,thick] (a)--(c)--(b);
  \draw[muted,thin] (a)--(g)--(b) ($(a)!.5!(c)$)--(g)--($(b)!.5!(c)$);
  \fill[teal] (g) circle (1.6pt);
 }
 \draw[blue,line width=1.2pt] (a)--(b);
 \draw[teal,densely dashed,line width=.95pt] (0,-1.86)--(0,1.86);
 \fill[blue] (a) circle(1.5pt) node[left] {$A$} (b) circle(1.5pt) node[right] {$B$};
 \fill[white] (0,0) circle(2.3pt);\draw[copper,thick] (0,0) circle(2.3pt);
 \node[below left,fill=white,inner sep=1pt] at (-.05,-.04) {$M$};
 \node[above right,teal,inner sep=1pt] at (0,1.86) {$\xi=0$};
 \node[blue,inner sep=0pt] at (-1.05,.175) {$E$};
 \node[muted] at (0,-2.18) {$r_1=1,\quad s_1=2$};
\end{scope}
\begin{scope}[shift={(7.40,-1.22)},x=3.0cm,y=2.6cm]
 \draw[axis rule] (-1.12,0)--(1.21,0) node[right] {$\xi$};
 \draw[axis rule] (0,-.14)--(0,1.24) node[above] {$u|_E$};
 \draw[fine guide] (0,1)--(1,1)--(1,0);
 \foreach \i in {-1,1}{\draw[muted] (\i,.04)--(\i,-.04) node[below] {$\i$};}
 \node[below left] at (0,0) {$0$}; \node[left] at (0,1) {$1$};
 \draw[main curve] (-1,0)--(0,0) plot[domain=0:1,samples=65] (\x,{\x*\x*\x});
 \draw[alt curve] (-1,0)--(0,0) plot[domain=0:1,samples=65] (\x,{\x*\x});
 \draw[copper] (.50,.25)--(.22,.64) node[above,copper] {$\xi_+^2$};
 \draw[teal] (.73,.389017)--(1.04,.24) node[right,teal] {$\xi_+^3$};
 \node[muted] at (0,-.37) {$\xi(A)=-1,\quad \xi(M)=0,\quad \xi(B)=1$};
\end{scope}
\end{tikzpicture}
\caption{Values and gradients agree across the shared edge on the left. Along the edge on the right, the dashed trace is only $C^1$ at $M$, whereas the solid trace is $C^2$. Both normal derivatives vanish along the entire edge.}\label{fig:twotraces}
\end{figure}

\step{Spaces associated with classical elements}
On a triangular mesh without subdivision, ordinary $C^1$ quintics and the Argyris element both use $\PP_5(K)$ on each triangle. At original vertices the former match values and gradients, while the latter also match the Hessian. The global spaces are respectively
\[
 S_5^1(\TT_0)=S_5^{(1,1)}(\TT_0)
 \quad\supseteq\quad S_5^{(1,2)}(\TT_0).
\]
For instance, take two triangles meeting along $y=0$ and prescribe zero on one and $y^2$ on the other. The pieces match through order one on the edge, but their second normal derivatives differ at its endpoints. More generally, $S_{4r+1}^{(r,2r)}(\TT_0)$ in two dimensions and $S_k^{(1,2,4)}(\TT_0)$ for $k\ge9$ in three dimensions are classical superspline spaces~\cite{hlw,hlwy,zhang}. The three entries in dimension three refer to facets, edges and vertices, in that order.

The Bell element uses the same vertex data as the Argyris element and imposes a degree restriction on the normal derivative along each edge $E$. Its local space is~\cite{kirby}
\[
 \{p\in\PP_5(K):\ \partial_{n_E}p|_E\in\PP_3(E)
 \quad\text{for every edge}\ E\subset K\}.
\]
This restriction lowers the local dimension from $21$ to $18$. Increasing $\ssv$ at $q=0$ cannot impose it, since traces on an unsplit edge are already polynomials. The full Hsieh--Clough--Tocher element uses $S_3^1(K_1)=S_3^{(1,1)}(K_1)$ on a three-split and has global space $S_3^1(\TT_1)$~\cite{ct,ls}. Figure~\ref{fig:classical} compares the degrees of freedom. Section~\ref{sec:compare} explains which point evaluations can be replaced by moments.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[paper drawing]
\foreach \i/\name/\numberv/\dimloc in {0/Argyris/6/21,1/Bell/6/18,2/HCT/3/12}{
\begin{scope}[xshift=\i*5.1cm]
 \node[stage] at (0,3.28) {\name};
 \coordinate (a) at (-1.74,0); \coordinate (b) at (1.74,0);
 \coordinate (c) at (0,2.46); \coordinate (g) at (0,.82);
 \filldraw[fill=light,draw=ink,thick] (a)--(b)--(c)--cycle;
 \ifnum\i=2
    \fill[teal!12] (a)--(b)--(g)--cycle;
    \draw[teal,thick] (a)--(g)--(b) (g)--(c);
    \fill[teal] (g) circle(1.5pt);
 \fi
 \ifnum\i=1
   \foreach \p/\q in {a/b,b/c,c/a}{
    \draw[teal,line width=1.6pt] ($(\p)!.20!(\q)$)--($(\p)!.8!(\q)$);}
 \else
    \foreach \p/\q in {a/b,b/c,c/a}{
     \coordinate (m) at ($(\p)!.5!(\q)$);
     \draw[copper,line width=1pt,-{Stealth[length=4.5pt]}] (m)--($(m)!5.7mm!-90:(\q)$);
     \fill[copper] (m) circle(1.6pt);}
 \fi
 \foreach \v in {a,b,c}{\node[circle,fill=blue,inner sep=0pt,minimum size=5.6mm,
    text=white,font=\small\bfseries] at (\v) {\numberv};}
 \node[text=muted] at (0,-.94) {$\dim=\dimloc$};
\end{scope}}
\end{tikzpicture}
\caption{The numbers count data per vertex. A $6$ includes the value, gradient and independent Hessian entries, while a $3$ includes the value and gradient. Arrows indicate normal derivatives at edge midpoints. The thick segments for Bell mark edges where this derivative has degree at most three. The right panel shows the full HCT element.}\label{fig:classical}
\end{figure}

\Needspace{12\baselineskip}
\step{Supersplines on partial barycentric subdivisions}
Fixing $K_q$ and $\old$ lets us compare the spaces before and after imposing trace conditions. Each row gives the local dimensions of three nested spaces, computed using the coefficient conditions in Section~\ref{sec:rank}. Only the orders $s_m$ on subdivided proper faces are shown. Each row uses $s_0=r=1$ and $s_m=s_{m-1}+r_m$ for $1\le m<q$, so the middle dimension is that of $\starS(K_q)$ in~\eqref{eq:star}.
\[
\begin{array}{cccccccc}
 d&q&k&\old&(s_m)_{1\le m<q}&
 \dim\PP_k(K)&\dim\wt(K_q)&\dim\raw(K_q)\\ \hline
 2&2&3&(1,1)&(2)&10&18&21\\
 3&2&5&(1,1,2)&(2)&56&116&136\\
 3&3&4&(1,1,2)&(2,3)&35&80&124
\end{array}
\]
In the first row, $\xi_+^3$ and $\xi_+^2$ in Figure~\ref{fig:twotraces} witness the first and second strict inclusions, respectively. In the last row the value and first normal derivative on each original facet must be $C^2$ and $C^1$, respectively. On each original edge the value must be $C^3$ and both first normal derivatives must be $C^2$. Across the relative interior of the common facet only the value and gradient must match. The second pure normal derivatives can differ.

The split points also matter. In Figure~\ref{fig:splitpoints} both refinements produce six triangles per cell but split the common edge at different points. A standard Powell--Sabin construction places that point on the line through the two incenters~\cite{ps,fabien}. Fixed barycenters and edge midpoints need not be collinear. Likewise, the 12- and 24-splits of Figure~\ref{fig:split} correspond to the Worsey--Farin and Worsey--Piper subdivisions in their combinatorics~\cite{wf,wp}. Equal subcell counts alone do not identify the low-degree spaces.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[paper drawing]
\foreach \i in {0,1}{
\begin{scope}[shift={(\i*7.6,0)}]
 \coordinate (a) at (-2.9,0); \coordinate (b) at (2.9,0);
 \coordinate (c) at (-2.4,2.05); \coordinate (d) at (-1.5,-2.05);
 \coordinate (m) at (0,0);
 \ifnum\i=0
   \node[stage] at (0,2.47) {Powell--Sabin};
   \coordinate (p) at (-1.786277123,.874731413);
   \coordinate (r) at (-1.185841821,-.905107559);
   \coordinate (z) at ($(p)!.4914666!(r)$);
 \else
   \node[stage] at (0,2.47) {Full barycentric subdivision};
   \coordinate (p) at (-.8,.683333333);
   \coordinate (r) at (-.5,-.683333333);
   \coordinate (z) at (m);
 \fi
 \fill[light] (a)--(c)--(b)--(d)--cycle;
 \foreach \u/\v in {p/c,r/d}{
  \draw[guide,thin] (a)--(\u)--(b) (\u)--(\v)
    ($(a)!.5!(\v)$)--(\u)--($(b)!.5!(\v)$);
 }
 \draw[ink,thick] (a)--(c)--(b)--(d)--cycle;
 \draw[blue,line width=.9pt] (a)--(b);
 \draw[teal,line width=1.15pt] (p)--(z)--(r);
 \fill[teal] (p) circle(2pt) (r) circle(2pt);
 \fill[copper] (z) circle(2.4pt);
 \node[left] at (a) {$A$};\node[right] at (b) {$B$};
 \ifnum\i=0
  \node[above right,text=copper,inner sep=1pt] at (z) {$P$};
  \draw[muted] (0,-.09)--(0,.09) node[above,inner sep=1pt] {$M$};
  \node[above right,inner sep=1pt,text=teal] at (p) {$I_+$};
  \node[below right,inner sep=1pt,text=teal] at (r) {$I_-$};
 \else
  \draw[muted,densely dashed] (p)--(r);
  \node[above right,text=copper,inner sep=1pt] at (m) {$M$};
  \node[above right,inner sep=1pt,text=teal] at (p) {$G_+$};
  \node[below right,inner sep=1pt,text=teal] at (r) {$G_-$};
 \fi
\end{scope}}
\end{tikzpicture}
\caption{Two six-splits of the same pair of triangles. Left, the line through the incenters meets $AB$ at $P$, and a tick marks the midpoint $M$. Right, the edge is split at $M$, which lies off the dashed line joining the barycenters $G_+,G_-$. Both constructions bisect the exterior edges.}\label{fig:splitpoints}
\end{figure}
\sect{When raising the trace orders changes the space}
Take $d=q=3$ and $\old=(1,1,2)$. At degree four, $(s_1,s_2)=(2,2)$ gives $(t_1,t_2)=(2,3)$. Increasing the edge order excludes some functions. At degree five, $(s_1,s_2)=(5,1)$ gives $(t_1,t_2)=(5,6)$. The function and all first derivatives on each triangular face are already polynomials. Their restrictions to the edges are therefore polynomials, so the local space is unchanged. Both cases appear in Table~\ref{tab:rank}. Figure~\ref{fig:orders} compares the two recursions.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper drawing]
\foreach \i/\k/\v/\w/\z/\na/\nb in {0/4/2/2/3/86/80,1/5/5/1/6/88/88}{
\begin{scope}[shift={(\i*7.78,0)},x=2.27cm,y=.434cm]
 \node[stage,font=\footnotesize\bfseries] at (1.13,7.22) {$k=\k$\quad $\dim\wt(K_3)=\na$\quad $\dim\Vt(K_3)=\nb$};
 \foreach \a in {1,...,6}{
   \draw[faint rule,opacity=.65] (0,\a)--(2.06,\a);
   \node[left=2pt,font=\footnotesize] at (0,\a) {$\a$};}
 \foreach \a in {0,1,2}{
   \draw[fine guide] (\a,0)--(\a,6);
   \node[below=2pt] at (\a,0) {$\a$};}
 \draw[axis rule] (0,0)--(2.35,0) node[right] {$m$};
 \draw[axis rule] (0,0)--(0,6.55);
 \draw[main curve] (0,1)--(1,\v)--(2,\z);
 \draw[alt curve] (0,1)--(1,\v)--(2,\w);
 \foreach \x/\y in {0/1,1/\v,2/\w}
  \filldraw[fill=white,draw=copper,line width=1pt] (\x,\y) circle[radius=3.35pt];
 \foreach \x/\y in {0/1,1/\v,2/\z}
  \fill[teal] (\x,\y) circle[radius=1.85pt];
 \node[right=3pt,teal] at (2,\z) {$t_2=\z$};
 \node[right=3pt,copper] at (2,\w) {$s_2=\w$};
 \node[above=3pt] at (1,\v) {$s_1=t_1$};
\end{scope}}
\end{tikzpicture}
\caption{Prescribed $s_m$ (open circles) and recursively computed $t_m$ (filled dots). The indices $m=0,1,2$ denote the tetrahedron, a facet and an edge. On the left the higher edge order eliminates six degrees of freedom. On the right polynomial facet traces already ensure the required edge regularity, so the two local spaces coincide. Dimensions refer to a single reference cell.}\label{fig:orders}
\end{figure}
\sect{Relation to earlier macro-elements}\label{sec:compare}
Two questions distinguish the constructions. How are the split points chosen, and do the local spaces coincide? Even for the same space, an edge moment and a point evaluation can give different coordinates for the same data.

\step{Unrefined triangles and the Clough--Tocher split}
For $q=0$, condition~\eqref{eq:construct} becomes $r_{m+1}\ge2r_m$ and $k\ge2r_d+1$, recovering the conditions in~\cite{hlw,hlwy}. With $d=2$, $\old=(1,2)$ and $k=5$ we obtain the Argyris space $\PP_5$. On each edge the endpoint data determine the quintic trace. The quartic normal derivative has prescribed values and first derivatives at both ends, leaving only $cx^2(1-x)^2$. Evaluation at the midpoint and integration against $x^2(1-x)^2$ each determine $c$. The three vertices and three edges give $3\cdot6+3=21$ degrees of freedom.

Taking $q=1$, $\old=(1,1)$ and $k=3$ gives the full Hsieh--Clough--Tocher element~\cite{ct,ls}. Endpoint values and tangential derivatives determine the cubic edge trace. The quadratic normal derivative has only $cx(1-x)$ left undetermined. Thus its midpoint value can replace our edge moment. The three vertices and three edges give $3\cdot3+3=12$ degrees of freedom. Neither element has interior degrees of freedom, as verified in Section~\ref{sec:checks}. Equivalence here means that with the endpoint data retained, the two sets of degrees of freedom are related by an invertible linear transformation.

\step{The Alfeld split in arbitrary dimension}
On an Alfeld split every proper face of the original mesh is unrefined, so the first line of~\eqref{eq:construct} is empty. The second gives
\[
 r_2\ge r+\floor{r/2},\qquad r_{m+1}\ge2r_m\quad(2\le m\le d).
\]
For example, $d=2,r=2$ permits $r_2=3,k=7$. We fix the barycenter and impose no separate order of smoothness there beyond the interior $C^r$ condition. Lin, Speleers and Wu~\cite{lsw} allow an arbitrary interior point and prescribe additional smoothness there. This condition restricts the admissible local functions. Even when the degrees and the exterior matching orders agree, the split-point condition needs a separate check.

\step{Subdividing proper faces of the original mesh}
In two dimensions $q=2$ gives six subtriangles. In a standard construction of the quadratic Powell--Sabin element, the point splitting a shared edge lies on the line joining the interior points of the two neighboring triangles~\cite{ps,fabien}. With fixed barycenters and edge midpoints, these three points need not be collinear. For $\old=(1,1)$ and $s_1=2$, our construction works with $k=3$. Why can we not use quadratics under these conditions? A piecewise quadratic that is $C^2$ at the midpoint must be a single quadratic. Its three coefficients cannot fit the four independent endpoint values and slopes. Could one lower $s_1$? Section~\ref{sec:low} shows that extendability on all conforming meshes forces $s_1\ge2$.

In three dimensions the cases $q=2,3$ in Figure~\ref{fig:split} have the combinatorics of the Worsey--Farin 12-split and the Worsey--Piper 24-split, respectively. A standard split for cubic Worsey--Farin interpolation~\cite{wf,fabien} locates the point on a common facet by joining the incenters of the incident tetrahedra. We fix the barycenter of every subdivided face and allow arbitrary positions of adjacent cells subject to conformity. For $\old=(1,1,2)$ and $s_1=2$, edges remain unrefined at $q=2$ and the degree condition is $k\ge5$. Taking $q=3,s_2=3$ splits the edges as well, reducing the condition to $k\ge4$. These bounds are specific to our split points and assembly rule.

\step{Collinearity on the full barycentric subdivision}
One geometric condition for quadratic Worsey--Piper interpolation~\cite{wp} requires the interior points of two adjacent tetrahedra and the split point on their common facet to be collinear~\cite[Section~5]{nsz}. For a full barycentric subdivision this can be checked directly from the original vertices. Let $T_+$ and $T_-$ share a facet $F$, and let $a_+$ and $a_-$ be the vertices opposite $F$. Write $G_+,G_-$ for the tetrahedral barycenters and $G_F$ for the facet barycenter. Then
\[
 G_\pm-G_F=\tfrac14(a_\pm-G_F)
 \qquad\text{so}\qquad
 G_F\in[G_-,G_+]\ \Longleftrightarrow\ G_F\in[a_-,a_+] .
\]
The two tetrahedra in Figure~\ref{fig:wpcenters} are mirror images across their common facet. Yet $[a_-,a_+]$ meets $F$ at the vertex $O$, so the line through the tetrahedral barycenters misses $G_F$. Even reflection symmetry does not guarantee collinearity.

\begin{figure}[!htbp]\centering
\begin{tikzpicture}[paper drawing,
  wp point/.style={circle,fill=teal,draw=white,line width=.55pt,inner sep=0pt,minimum size=5.5pt},
  wp face/.style={rectangle,fill=copper,draw=white,line width=.55pt,inner sep=0pt,minimum size=5.3pt}]
\begin{scope}
 \node[stage] at (0,2.53) {Adjacent tetrahedra};
 \coordinate (o) at (-1.67,0);
 \coordinate (a) at (1.78,-1.63); \coordinate (b) at (1.78,1.63);
 \coordinate (u) at (-1.67,1.96); \coordinate (v) at (-1.67,-1.96);
 \coordinate (m) at ($(a)!.5!(b)$);
 \coordinate (p) at ($(o)!.5!(m)$);
 \coordinate (f) at ($(o)!{2/3}!(m)$);
 \coordinate (gp) at ($(f)!.25!(u)$); \coordinate (gm) at ($(f)!.25!(v)$);
 \fill[blue!3] (u)--(b)--(a)--(v)--cycle;
 \fill[teal!10] (o)--(a)--(b)--cycle;
 \draw[fine guide] (u)--(a) (v)--(b);
 \draw[muted,semithick] (u)--(b)--(a)--(v)--cycle;
 \draw[blue,thick] (o)--(a)--(b)--cycle;
 \draw[main curve] (gp)--(gm);
 \foreach \t in {gp,gm,p}{\node[wp point] at (\t) {};}
 \node[wp face] at (f) {};
 \node[left] at (o) {$O$};
 \node[right] at (b) {$e_2$}; \node[right] at (a) {$e_1$};
 \node[left] at (u) {$e_3$}; \node[left] at (v) {$-e_3$};
 \node[right=2pt,text=teal] at (gp) {$G_+$}; \node[right=2pt,text=teal] at (gm) {$G_-$};
 \node[text=blue] at (1.35,0) {$F$};
\end{scope}
\begin{scope}[xshift=5.32cm]
 \node[stage] at (0,2.53) {Shared facet $F$};
 \coordinate (o) at (-1.80,-1.66);
 \coordinate (a) at (1.92,-1.66); \coordinate (b) at (-1.80,2.06);
 \coordinate (m) at ($(a)!.5!(b)$);
 \coordinate (p) at ($(o)!.5!(m)$);
 \coordinate (f) at ($(o)!{2/3}!(m)$);
 \filldraw[fill=teal!6,draw=blue,thick] (o)--(a)--(b)--cycle;
 \draw[faint rule] (a)--($(o)!.5!(b)$) (b)--($(o)!.5!(a)$);
 \draw[muted,semithick] (o)--(m);
 \draw[teal,thin] (p)--(.12,-1.15) node[right,text=teal] {$P$};
 \draw[copper,thin] (f)--(-1.05,.28) node[above,text=copper] {$G_F$};
 \node[wp point] at (p) {}; \node[wp face] at (f) {};
 \node[below left] at (o) {$O$};
 \node[below] at (a) {$e_1$}; \node[left] at (b) {$e_2$};
\end{scope}
\begin{scope}[xshift=10.54cm]
 \node[stage] at (0,2.53) {Section at $x=y$};
 \coordinate (p) at (-.44,0); \coordinate (f) at ({-.44+1.72*sqrt(2)/3},0);
 \coordinate (gp) at (-.44,1.72); \coordinate (gm) at (-.44,-1.72);
 \fill[teal!6] (gp)--(f)--(gm)--cycle;
 \draw[blue,thick] (-1.96,0)--(1.96,0) node[above left,text=blue] {$F$};
 \draw[muted,thin] (-.59,0)--(-.59,.15)--(-.44,.15);
 \draw[main curve] (gp)--(gm);
 \draw[alt curve] (gp)--(f)--(gm);
 \foreach \t in {gp,gm,p}{\node[wp point] at (\t) {};}
 \node[wp face] at (f) {};
 \node[left=2pt,text=teal] at (gp) {$G_+$}; \node[left=2pt,text=teal] at (gm) {$G_-$};
 \node[below left=1.5pt,text=teal] at (p) {$P$}; \node[below right=1.5pt,text=copper] at (f) {$G_F$};
\end{scope}
\end{tikzpicture}
\caption{Let $T_\pm=[O,e_1,e_2,\pm e_3]$, where $O$ is the origin. The line through the tetrahedral barycenters meets $F$ at $P=(1/4,1/4,0)$ (dot). The facet barycenter is $G_F=(1/3,1/3,0)$ (square). In the right panel the dashed line bends at $G_F$, whose distance from the line $G_+G_-$ is $|PG_F|=\sqrt{2}/12$.}\label{fig:wpcenters}
\end{figure}

If collinearity holds on all interior facets, we can also check coplanarity around an edge~\cite[Section~5]{nsz}. Suppose any two tetrahedra containing an edge $E$ can be joined by a chain of tetrahedra in which consecutive members share a facet containing $E$. In each tetrahedron, the midpoint of $E$ and the opposite edge determine a plane. It contains the tetrahedral barycenter and the barycenters of both facets containing $E$. For two consecutive tetrahedra, both planes contain the line through their barycenters. This line meets the common facet only at its barycenter. The line and the midpoint of $E$ therefore determine a unique plane. Following the chain shows that the midpoint of $E$ and the barycenters of all facets and tetrahedra incident to $E$ are coplanar.

\sectionstart{Unisolvence and sufficiency}\label{sec:lift}
\sect{Role of the construction bounds}
For the proof of Theorem~\ref{th:dof} in this section and Section~\ref{sec:prooflift}, assume~\eqref{eq:construct}. In the general criterion we apply these bounds to $\tv$.
We use~\eqref{eq:construct} to prove surjectivity of the boundary restriction map (Lemma~\ref{th:lift}). Consider a correction on a face $E$ of codimension $m$. Starting with a derivative of order $j$, we take $n$ further transverse derivatives, with $j+n\le r_m$. The two bounds control the regularity of the trace and the order of vanishing of the correction.

\textit{Extending a trace to a face of one higher dimension.} If $m<q$, the trace has regularity at least $s_m-j-n$ on $E$. The first line gives
\[
 s_m-j-n\ \ge\ s_m-r_m\ \ge\ s_{m-1}.
\]
Thus the coefficient of the transverse term has enough regularity even at the highest prescribed order. Lemmas~\ref{th:retained} and~\ref{th:containing} use this estimate to compare polynomial pieces across an interface. For $m\ge q$, the face $E$ is unsubdivided and the coefficient is already a single polynomial.

\textit{Preserving data on other faces.} The second line bounds the increments $\delta_m=r_{m+1}-r_m$ from below. Lemma~\ref{th:cutoffs} uses these bounds to choose the transverse exponents. Lemma~\ref{th:otherfaces} then gives vanishing order at least $r_h-j+1$ on each face $H$ of codimension $h$ not containing $E$. All derivatives through order $r_h-j$ are preserved there. The increments also control matching when integration endpoints exchange order in Lemma~\ref{th:retained}. At $m=d$, the identity $\delta_d=k-1-r_d$ gives the degree bound $k\ge r_d+a_d+1$.

Once the lifting is available, linear independence of the bubble basis makes the Gram matrix of the moment equations positive definite without further use of either bound. Conditions~\eqref{eq:construct} suffice for this direct construction. If the prescribed $\ssv$ violates the first line, the recursively defined $\tv$ may still yield the same space by Theorem~\ref{th:main}.
One convenient choice is to take equality in the first line and choose each $r_{m+1}$ successively from the second. For $d=q=3$ and $r=1$, take $r_2=1,s_1=2$ and then $r_3=2,s_2=3$. This gives $(a_1,a_2,a_3)=(0,1,1)$ and allows $k=4$. Corollary~\ref{th:min} gives the corresponding minimum degree. Figure~\ref{fig:stages} gives the interpolation order for these parameters. Section~\ref{sec:checks} verifies the counts.
In this quartic tetrahedral element the first normal derivatives on an edge have regularity $C^{s_2-1}=C^2$, just enough for extension into a facet with $s_1=2$. Likewise, a first normal derivative on a facet has regularity $C^{s_1-1}=C^1$, as required in the interior where $s_0=1$.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper drawing]
\foreach \i/\what/\how in {
0/Vertices/{$4\times10=40$},
1/Edges/{$6\times2=12$},
2/Facets/{$4\times7=28$},
3/Cell interior/{$0$}}{
\begin{scope}[xshift=\i*3.92cm]
 \coordinate (A) at (-1.35,.44);
 \coordinate (B) at (.36,0);
 \coordinate (C) at (1.37,.79);
 \coordinate (D) at (-.30,2.33);
 \node[stage] at (0,2.76) {\what};
 \ifnum\i=3
   \fill[blue!6] (A)--(D)--(C)--(B)--cycle;
   \fill[blue!13] (D)--(B)--(C)--cycle;
 \else
   \fill[light] (D)--(B)--(C)--cycle;
 \fi
 \ifnum\i=2
   \fill[teal!21] (A)--(B)--(D)--cycle;
 \fi
 \draw[fine guide] (A)--(C);
 \draw[blue!65,line width=.75pt] (A)--(D)--(C)--(B)--cycle (D)--(B);
 \ifcase\i
    \foreach \v in {A,B,C,D} \filldraw[fill=teal,draw=white,line width=.65pt] (\v) circle (3pt);
 \or
    \draw[teal,line width=2.5pt] (A)--(B);
    \node[below=1pt,teal] at ($(A)!.5!(B)$) {$E$};
 \or
    \draw[teal,line width=1.2pt] (A)--(D)--(B)--cycle;
    \node[teal] at (-.46,.96) {$F$};
 \or
    \node[blue] at (-.46,.96) {$K$};
 \fi
 \node at (0,-.55) {\how};
\end{scope}}
\foreach \i in {0,1,2} \draw[-{Stealth[length=5pt]},muted,line width=.7pt]
    (\i*3.92+1.56,1.3)--(\i*3.92+2.33,1.3);
\end{tikzpicture}
\caption{The $80$ degrees of freedom of the quartic tetrahedral element. Each stage counts only the new data. Each edge $E$ carries one moment for each of two normal directions. Each facet $F$ carries one moment of the function and six of its normal derivative.}\label{fig:stages}
\end{figure}

For uniform notation in the proofs of this section and the next, set $s_m=s_{m-1}+r_m$ successively for $\max(1,q)\le m\le d$. These faces are unrefined, so the convention affects neither the space nor~\eqref{eq:increment}. The index $s_d$ is purely formal and imposes no extra condition at vertices.
\sect{Face spaces and the boundary restriction map}
Let $\cod F=c$ and $0\le j\le r_c$. Write $\cW(F,j)$ for the space on a face $F$ corresponding to one normal derivative component of order $j$. If $F$ is a vertex, put $\cW(F,j)=\mathbb R$. If $\dim F>0$, membership $g\in\cW(F,j)$ is defined by the following conditions.
\begin{enumerate}
\item On each subcell of $F$, the function $g$ belongs to $\PP_{k-j}$, and $g\in C^{s_c-j}(F)$.
\item Let $H$ be a nonempty proper face of $F$ with $\cod H=h$. For $0\le p\le r_h-j$, every derivative within $F$ of order $p$ is single-valued on $H$. If $\dim H>0$, its restriction to $H$ must also belong to $C^{s_h-j-p}(H)$.
\end{enumerate}
The arguments of $\cW(F,j)$ are the geometric face and the derivative order. Its subdivision is always $F_q$. For $F=K$ the only component is the function itself, so $\cW(K,0)=\wt(K_q)$.
For a nonempty proper face $E\subsetneq F$, write $N_F E=T F\cap N E$ for the normal space of $E$ within $F$. Fix a basis of this space and use $D_{N_F E}^\alpha$ for mixed directional derivatives along its basis vectors. Define the boundary restriction map by
\[
 T_{F,j}g=\bigl(D_{N_F E}^\alpha g|_E\bigr)_{
 \varnothing\ne E\subsetneq F,\ |\alpha|\le r_{\cod E}-j}.
\]
The target space $\mathcal B(F,j)$ consists of boundary data satisfying two requirements. First, on $E$ each normal derivative component of order $n$ belongs to $\cW(E,j+n)$. Second, if $H\subsetneq E$, differentiate this component within $E$ a further $p$ times and restrict to $H$. Whenever $n+p\le r_{\cod H}-j$, the result must agree with the corresponding data prescribed directly on $H$. To compare the data, decompose all directions into tangential and normal components relative to $H$ and compute tangential derivatives from the traces. We call the second property compatibility.

For example, differentiating the trace on a triangle along one of its edges must give the same result as differentiating the prescribed edge trace in that direction. Compatibility holds whenever the data come from a single function. We now prove the converse.

\begin{lemma}[Surjectivity of the boundary restriction map]\label{th:lift}
For every face $F$ of positive dimension and each $0\le j\le r_{\cod F}$, the map $T_{F,j}:\cW(F,j)\to\mathcal B(F,j)$ is onto. More precisely, there is a linear lifting $\mathcal L_{F,j}$ such that
\[
 T_{F,j}\mathcal L_{F,j}b=b\qquad\text{for every }b\in\mathcal B(F,j).
\]
\end{lemma}
Section~\ref{sec:oneface} constructs this right inverse from corrections on individual faces. We first use it to recover a local function from prescribed degrees of freedom.
\sect{Degrees of freedom and unisolvence}
Lemma~\ref{th:lift} proves existence. Several functions may realize the same boundary data. For instance, prescribing data on the three edges of a triangle can leave degrees of freedom in its interior. To identify them, write
\[
 \mathcal N_{F,j}=\ker T_{F,j}
 =\{g\in\cW(F,j): T_{F,j}g=0\},\qquad n_{F,j}=\dim\mathcal N_{F,j}.
\]
We call $\mathcal N_{F,j}$ the bubble space. Its functions vanish on the boundary together with all derivatives subject to matching. For every positive-dimensional face $F$ and each $j$, fix a basis $\{\psi_{F,j,l}\}_{l=1}^{n_{F,j}}$. If the space is zero, no degrees of freedom are added at this stage.
\begin{proof}[Proof of Theorem~\ref{th:dof}]
\step{Step 1. Recover boundary data from subfaces}
The vertex derivatives are given. Recover the function and its normal derivatives on successive faces in increasing dimension. On $F$ consider one component $g=D_{n_F}^{\beta}u|_F$ with $|\beta|=j$. Suppose the prescribed components on every proper face of $F$ have already been determined and are compatible under restriction to nested faces.

Let $E\subsetneq F$ and $\cod E=m$. The boundary data of $g$ on $E$ require further derivatives along $N_F E$ of order $n$, where $0\le n\le r_m-j$. The orthogonal decomposition
\[
 N E=N F\oplus N_F E
\]
shows that all $j+n$ directions lie in $N E$. Thus the required derivative is a constant linear combination of the previously determined normal components on $E$ of order $j+n$. On further restriction to $H\subsetneq E$, the induction hypothesis says that differentiating on $E$ and restricting to $H$ gives the same result as using the data on $H$ directly. Hence the boundary data $b$ belong to $\mathcal B(F,j)$. Lemma~\ref{th:lift} yields a function $g_0=\mathcal L_{F,j}b$ realizing them.

\step{Step 2. Determine the remaining component by moments}
Abbreviate $N=n_{F,j}$ and $\psi_l=\psi_{F,j,l}$. The functions with boundary data $b$ are precisely
\[
 g=g_0+\sum_{l=1}^N a_l\psi_l .
\]
If $N=0$, then $g_0$ is already unique. If $N>0$, write $M_i(g)=\int_F g\psi_i\,\mathrm dS$ and denote the prescribed moments by $\mu_i$. Substitution gives
\[
 Ga=\mu-M(g_0),\qquad G_{il}=\int_F\psi_i\psi_l\,\mathrm dS .
\]
For every real vector $a$ the Gram matrix $G$ satisfies
\[
 a^\top G a=\int_F\left|\sum_l a_l\psi_l\right|^2\,\mathrm dS .
\]
If the right-hand side vanishes, $\sum_l a_l\psi_l$ is zero almost everywhere on each subcell. A polynomial nonzero at an interior point is nonzero in a neighborhood of that point. The combination must therefore vanish identically on every subcell. Linear independence gives $a=0$, so $G$ is positive definite. Thus for every $\mu$ the system has exactly one solution. Correcting $g_0$ by this solution preserves the boundary data.

\step{Step 3. Prove local unisolvence and interelement continuity}
Repeat the first two steps for every normal component on $F$, then pass to faces of higher dimension. The last step, $F=K,j=0$, gives the unique function $u$ attaining all the prescribed values. Hence the chosen degrees of freedom form a basis of $\cW(K,0)^*$.

Two cells sharing a face use the same normal frames and bubble bases on that face and its subfaces. When their shared degrees of freedom agree, the successive interpolation problems give identical normal derivatives. Tangential differentiation then gives agreement of all derivatives required by $\old$. Conversely, agreement of these derivatives implies equality of the vertex data and moments. Thus sharing the degrees of freedom imposes precisely the prescribed matching conditions.
\end{proof}
\begin{example}[The fifth datum on an edge]\label{ex:edge}
Take $d=q=3$, $\old=(1,1,2)$, $\ssv=(1,2,3)$ and $k=4$. Parametrize an edge by $0\le x\le1$. The trace $g$ of a first derivative in a fixed normal direction is piecewise cubic and $C^2$ at the midpoint $1/2$. The vertex gradients and Hessians already specify $g(0),g'(0),g(1),g'(1)$. Let $h$ be the single cubic Hermite polynomial interpolating these four data. All solutions with those endpoint data are given by
\[
 g=h+c\psi,\qquad \psi(x)=3x^2-4x^3+8(x-1/2)_+^3,\qquad z_+=\max\{z,0\}.
\]
The two cubics differ by a multiple of $(x-1/2)^3$, so the space has dimension $5$. The polynomial $h$ realizes arbitrary endpoint data. The function $\psi$ has zero values and slopes at both ends and $\psi(1/2)=1/4$, so it spans the one-dimensional kernel. After dividing out the constant arclength factor, the fifth datum is $\mu=\int_0^1g\psi\,\mathrm dx$. Hence
\[
 \int_0^1\psi^2\,\mathrm dx=\frac{13}{560},\qquad
 c=\frac{560}{13}\left(\mu-\int_0^1h\psi\,\mathrm dx\right).
\]
Here $h$ gives a right inverse of the boundary restriction map. The sole entry of the $1\times1$ Gram matrix is $13/560$. Repeating the calculation in the other normal direction accounts for the two edge moments in the introduction. Figure~\ref{fig:edge} shows that changing the moment leaves both endpoint values and slopes unchanged for $c=1,0,-1$.
\end{example}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper drawing]
\begin{scope}[x=6cm,y=10cm]
 \node[stage] at (.5,.312) {Bubble with zero endpoint data};
 \draw[faint rule] (0,.25)--(1,.25);
 \draw[fine guide] (.5,0)--(.5,.25);
 \draw[axis rule] (-.035,0)--(1.075,0) node[below] {$x$};
 \draw[axis rule] (0,-.012)--(0,.284);
 \draw[fill=teal!10,draw=none] (0,0)..controls (1/6,0) and (1/3,.25)..(.5,.25)
   ..controls (2/3,.25) and (5/6,0)..(1,0)--cycle;
 \draw[muted,thin] (0,0)--(1,0);
 \draw[main curve] (0,0)..controls (1/6,0) and (1/3,.25)..(.5,.25)
    ..controls (2/3,.25) and (5/6,0)..(1,0);
 \foreach \a/\b in {0/0,.5/.25,1/0} \fill[teal] (\a,\b) circle[radius=1.8pt];
 \node[left] at (0,.25) {$\tfrac14$};
 \node[teal] at (.5,.117) {$\psi(x)$};
 \foreach \a/\b in {0/0,.5/{\tfrac12},1/1} \node[below=2pt] at (\a,0) {$\b$};
\end{scope}
\begin{scope}[shift={(8.05,0)},x=6cm,y=2.5cm]
 \node[stage] at (.5,1.248) {Three traces with the same endpoint data};
 \draw[faint rule] (0,1)--(1,1);
 \draw[fine guide] (.5,0)--(.5,1);
 \draw[axis rule] (-.035,0)--(1.075,0) node[below] {$x$};
 \draw[axis rule] (0,-.045)--(0,1.136);
 \node[left] at (0,1) {$1$};
 \draw[blue,densely dotted,line width=1.1pt] (0,0)--(1,1);
 \draw[main curve] (0,0)..controls (1/6,1/6) and (1/3,7/12)..(.5,.75)
    ..controls (2/3,11/12) and (5/6,5/6)..(1,1);
 \draw[alt curve] (0,0)..controls (1/6,1/6) and (1/3,1/12)..(.5,.25)
    ..controls (2/3,5/12) and (5/6,5/6)..(1,1);
 \foreach \a/\b in {0/0,1/1} \fill[ink] (\a,\b) circle[radius=1.8pt];
 \foreach \v/\col in {.25/copper,.5/blue,.75/teal} \fill[\col] (.5,\v) circle[radius=1.7pt];
 \node[teal] at (.24,.81) {$x+\psi$};
 \node[text=blue,inner sep=1pt] at (.342,.458) {$x$};
 \node[copper] at (.78,.18) {$x-\psi$};
 \foreach \a/\b in {0/0,.5/{\tfrac12},1/1} \node[below=2pt] at (\a,0) {$\b$};
\end{scope}
\end{tikzpicture}
\caption{How the fifth datum selects a trace. With $h(x)=x$, the three curves on the right agree in value and slope at both ends. From top to bottom, their moments differ from that of $h$ by $13/560$, $0$ and $-13/560$.}\label{fig:edge}
\end{figure}

\sect{Local basis functions dual to the degrees of freedom}\label{sec:basis}
The proof yields an explicit reconstruction formula. For a fixed face and normal component write $\Psi=(\psi_1,\ldots,\psi_N)^\top$. The function determined by boundary data $b$ and the moment vector $\mu$ is
\begin{equation}\label{eq:recover}
 g=\mathcal L_{F,j}b+
 \Psi^\top G^{-1}\bigl(\mu-M(\mathcal L_{F,j}b)\bigr).
\end{equation}
Omit the second term when $N=0$. In particular, if $b=0$ and only moment $i$ is one, all others being zero, then $g=\sum_l(G^{-1})_{li}\psi_l$. If $F$ is a proper face, this component must still be extended to all higher-dimensional faces containing it, setting the additional moments there to zero.

Let $\Lambda_1,\ldots,\Lambda_D$ be all the degrees of freedom on a cell. Let $\mathcal R_K$ denote the linear reconstruction operator obtained by applying~\eqref{eq:recover} face by face in the order above. Let $e_i$ be the $i$th standard basis vector in $\mathbb R^D$. Then
\begin{equation}\label{eq:nodal}
 \phi_i=\mathcal R_K e_i,\qquad \Lambda_a(\phi_i)=\delta_{ai}.
\end{equation}
Thus $\{\phi_i\}_{i=1}^D$ is the required local dual basis. The formula applies in any dimension and distinguishes a basis of the bubble space from the basis dual to the finite element degrees of freedom.

\step{Choosing a basis of the bubble space}
On each subcell use homogeneous barycentric monomials of degree $k-j$. Express the continuity conditions of $\cW(F,j)$ together with $T_{F,j}g=0$ as a homogeneous linear system $Az=0$. Section~\ref{sec:rank} describes the coefficient comparisons. Let $\mathbf p(x)$ be the column of all piecewise monomials. Each entry equals its monomial in the interior of the corresponding subcell and zero in the interiors of all others. Choose a maximal independent set of columns of $A$ with index set $P$. For each $a\notin P$ solve $A_P c^{(a)}=A_a$ and put
\[
 \psi_a(x)=p_a(x)-\sum_{l\in P}c^{(a)}_l p_l(x).
\]
The columns of $A_P$ form a basis of the column space of $A$, so $c^{(a)}$ exists and is unique. The resulting functions satisfy all constraints and thus have consistent values on shared boundaries. Their coefficient vectors restricted to indices outside $P$ are precisely the standard basis vectors, proving independence. From any solution of $Az=0$ subtract the linear combination determined by its coefficients outside $P$. The remainder is supported on $P$. Since $A_P$ has full column rank, this remainder is zero, proving that the functions span.

\step{Computing a local basis directly from a linear system}
We can also compute the piecewise polynomial coefficients of $\phi_i$ on the macro-element directly. Let $\mathbf p_K(x)$ be the column of piecewise homogeneous monomials on $K$, and let $C$ be the constraint matrix for $\cW(K,0)$. Define a matrix $B$ so that, for each coefficient vector $z$ satisfying $Cz=0$, the entries of $Bz$ are the values of the degrees of freedom on $\mathbf p_K^\top z$. For pieces that do not yet match, choose on each subcell of a shared face an incident full-dimensional subcell from which to evaluate derivatives. This extends $B$ linearly to all coefficient vectors. By Theorem~\ref{th:dof} the system
\[
 Cz_i=0,\qquad Bz_i=e_i
\]
has a unique solution. In particular $\ker C\cap\ker B=\{0\}$, so for every nonzero $z$,
\[
 z^\top(C^\top C+B^\top B)z=\|Cz\|_2^2+\|Bz\|_2^2>0.
\]
Multiplying the two equations on the left by $C^\top$ and $B^\top$, respectively, and adding gives
\begin{equation}\label{eq:directbasis}
 \phi_i(x)=\mathbf p_K(x)^\top(C^\top C+B^\top B)^{-1}B^\top e_i .
\end{equation}
Existence of the interpolant guarantees that both equations can be satisfied simultaneously. Positive definiteness of $C^\top C+B^\top B$ alone guarantees at most one solution of the original system. In computations one can solve the system directly without forming an inverse.
For each global degree of freedom take the corresponding local dual function on every incident cell and zero on all other cells. By Theorem~\ref{th:dof}, these functions match on common faces and assemble to a global basis.
\begin{corollary}[Global dimension]\label{th:count}
Under~\eqref{eq:construct}, let $N_0$ denote the number of original vertices. Then
\begin{equation}\label{eq:count}
 \dim\wt(\TT_q)=N_0\binom{d+r_d}{d}
  +\sum_{\substack{F\in\TT\\1\le c=\cod F<d}}\sum_{j=0}^{r_c}
      \binom{c+j-1}{c-1}n_{F,j}
  +\sum_{K\in\TT,\ \dim K=d} n_{K,0}.
\end{equation}
\end{corollary}
\begin{proof}
Each vertex supplies all mixed derivatives in $d$ variables of total order at most $r_d$. On a positive-dimensional proper face of codimension $c$, there are $\binom{c+j-1}{c-1}$ mixed normal components of order $j$, each contributing $n_{F,j}$ moments. The last term counts all interior moments of the macro-elements. By Theorem~\ref{th:dof} the face data can be prescribed independently, with each face counted once.
\end{proof}
\sect{Extension by shared degrees of freedom}\label{sec:suff}
A finite element space in the sense of Definition~\ref{def:fem} is automatically extendable. Retain all degrees of freedom on $\TT'$ and assign zero to all remaining ones. Each local interpolation problem has a unique solution. Neighboring cells use identical data on common faces, so these solutions fit together to give the extension. In Figure~\ref{fig:extension} the two prescribed triangles share just one vertex, whose data are counted once.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper drawing]
\foreach \i in {0,1}{
\begin{scope}[xshift=\i*8.35cm,x=2.27cm,y=1.65cm]
 \coordinate (O) at (0,0);
 \foreach \a in {0,...,5}{\coordinate (v\a) at ({cos(30+60*\a)},{sin(30+60*\a)});}
 \ifnum\i=1
  \fill[blue!4] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
  \draw[blue!62,line width=.72pt] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle
    (v1)--(O)--(v4);
 \fi
 \foreach \a/\b in {0/5,2/3}{
   \filldraw[draw=teal,fill=teal!14,line width=1pt] (O)--(v\a)--(v\b)--cycle;}
 \foreach \a/\b in {O/v0,O/v2,O/v3,O/v5,v0/v5,v2/v3}
   \node[fill=teal,draw=white,line width=.55pt,minimum size=5.5pt,inner sep=0pt] at ($(\a)!.5!(\b)$) {};
 \foreach \a in {O,v0,v2,v3,v5}
   \filldraw[fill=teal,draw=white,line width=.5pt] (\a) circle[radius=3.25pt];
 \ifnum\i=1
   \foreach \a in {v1,v4} \filldraw[fill=white,draw=copper,line width=1pt] (\a) circle[radius=2.95pt];
   \foreach \a/\b in {O/v1,O/v4,v0/v1,v1/v2,v3/v4,v4/v5}
    \node[fill=white,draw=copper,line width=.95pt,minimum size=5pt,inner sep=0pt] at ($(\a)!.5!(\b)$) {};
   \node[stage] at (0,1.25) {Full mesh $\TT$};
   \node at (0,-1.27) {$7\times3+12=33$};
 \else
   \node[stage] at (0,1.25) {Submesh $\TT'$};
   \node at (0,-1.27) {$5\times3+6=21$};
 \fi
\end{scope}}
\draw[-{Stealth[length=6pt]},muted,line width=.85pt] (2.7,0)--(5.65,0);
\node[above,text=teal] at (4.17,.09) {Keep $21$};
\node[below,text=copper] at (4.17,-.09) {Set $12$ more to zero};
\end{tikzpicture}
\caption{Extension with the full Hsieh--Clough--Tocher element. Each circle represents a vertex value and gradient, each square a normal derivative moment over an edge. Filled marks retain their values. Open marks are assigned zero. The extension can be nonzero on the new triangles. The internal three-way splits are omitted.}\label{fig:extension}
\end{figure}
Any nonsingular affine map preserves barycenters and the induced subdivision. Derivatives of a fixed order transform by an invertible constant matrix. Equality of the two local spaces on a reference simplex therefore gives equality on every cell. Since $\tv\ge\ssv$, we always have $\Vt\subseteq\wt$.
\begin{proof}[Sufficiency in Theorem~\ref{th:main}]
Suppose \textup{(iii)} holds. Apply the construction of Section~\ref{sec:lift} to $(\old,\tv)$. The first line of~\eqref{eq:construct} follows from the definition of $\tv$. The second line is exactly the numerical condition in~\eqref{eq:criterion}. By Theorem~\ref{th:dof} we have shared degrees of freedom for $\Vt$. The local spaces agree and both assemble with matching orders $\old$. Thus the same degrees of freedom give precisely $\wt$, proving \textup{(i)}. Formula~\eqref{eq:count} still applies with bubble spaces computed using $\tv$. The argument at the start of this subsection gives \textup{(i)} implies \textup{(ii)}. Section~\ref{sec:force} establishes the remaining implication from \textup{(ii)} to \textup{(iii)}.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{th:simple}]
On every subdivided proper face the recursion gives $t_m=s_m$. On unsubdivided faces the traces are already polynomials. Thus the two local spaces coincide. The first $d-1$ inequalities are independent of $k$, and the last gives the claimed minimum degree.
\end{proof}
\sectionstart{Extending compatible boundary data face by face}\label{sec:prooflift}
To prove Lemma~\ref{th:lift} we need to correct one term on one face while preserving the data already assigned. We start with a vertex example. We then deduce surjectivity from Lemma~\ref{th:correction} and prove the latter separately.
\begin{example}[Prescribing a second derivative at a vertex of a quartic macro-element]\label{ex:beta}
Take $d=q=3$, $\old=(1,1,2)$, $\ssv=(1,2,3)$ and $k=4$. Write $X$ for the barycentric coordinate of the chosen vertex and $Y=(y,Y_2,Y_3)$ for the others. To supply the quadratic term $y^2$ at this vertex while preserving the required data on the opposite face $X=0$, take
\[
 H_1(t,y)=y^2-(y-t)_+^2,\qquad
 U=\int_0^X2(X-t)\bigl[y^2-(y-t)_+^2\bigr]\,\mathrm dt .
\]
Direct integration gives
\[
 U=X^2y^2-\tfrac23 Xy^3+\tfrac16 y^4-\tfrac16(y-X)_+^4 .
\]
The leading term near the chosen vertex is $y^2$. The difference across $X=y$ contains the factor $(X-y)^4$. On the side $X\le y$, we have $U=\tfrac23 X^3y-\tfrac16 X^4$, so all derivatives through order two vanish on the opposite face. The term $X^2y^2$ alone could leave a nonzero second derivative at another vertex of that face. The truncated term in the integral removes it. Figure~\ref{fig:correction} compares the second derivatives along one edge before and after correction.

Here $a_3=\floor{s_2/2}=1$, so the degree bound is $k\ge r_3+a_3+1=4$. If we take $k=3$ and retain the target term $y^2$, the coefficient $f$ in~\eqref{eq:lift} changes from $X^2$ to $X$. On the side $X\le y$ the same correction gives
\[
 U_3=\int_0^X \bigl[y^2-(y-t)^2\bigr]\,\mathrm dt
    =X^2y-\tfrac13 X^3 .
\]
Along $AB$ in Figure~\ref{fig:correction} put $y=1-X$. Then $U_3=X^2-\tfrac43X^3$ has second derivative $2$ with respect to $X$ at $B$. Thus the cubic correction changes data already prescribed at $B$. This calculation locates the failure of this formula. Lemma~\ref{th:degree} proves the general degree bound.
\end{example}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper drawing]
\begin{scope}
 \node[stage] at (2.48,3.55) {Triangular face $Y_3=0$};
 \coordinate (A) at (0,0); \coordinate (B) at (5,0);
 \coordinate (C) at (2,2.85); \coordinate (N) at (2.5,0);
 \fill[teal!11] (A)--(C)--(N)--cycle;
 \fill[blue!7] (B)--(C)--(N)--cycle;
 \draw[blue,line width=.85pt] (A)--(C)--(B)--cycle;
 \draw[copper,line width=1.7pt] (C)--(B);
 \draw[blue,densely dashed,line width=.9pt] (C)--(N);
 \node[fill=white,inner sep=1pt,text=blue] at (2.185,1.8) {$X=y$};
 \node[teal] at (1.29,.74) {$X>y$};
 \node[blue] at (3.28,.74) {$X<y$};
 \node[copper,above right=-1pt] at (3.55,1.45) {$X=0$};
 \fill[teal] (A) circle(2.6pt);
 \foreach \v in {B,C} \fill[copper] (\v) circle(2pt);
 \node[below=2pt] at (A) {$A$};
 \node[below=2pt] at (B) {$B$};
 \node[above] at (C) {$C$};
 \node[below=2pt] at (N) {$y=\tfrac12$};
 \draw[muted,thin] (N)--++(0,-.08);
\end{scope}
\begin{scope}[shift={(7.25,1.05)},x=6.2cm,y=.86cm]
 \node[stage] at (.5,2.907) {Second derivatives along $AB$};
 \foreach \v in {-1,1,2}{\draw[faint rule] (0,\v)--(1,\v);\node[left] at (0,\v) {$\v$};}
 \draw[fine guide] (.5,-1)--(.5,2);
 \draw[axis rule] (0,-1.15)--(0,2.47);
 \draw[axis rule] (0,0)--(1.12,0) node[below] {$y$};
 \draw[alt curve] (0,2) ..controls (1/3,-2) and (2/3,-2)..(1,2);
 \draw[main curve] (0,2) ..controls (1/6,{-2/3}) and (1/3,-1.5)..(.5,-.5)
    ..controls (2/3,.5) and (5/6,{2/3})..(1,0);
 \node[copper,fill=white,inner sep=1pt] at (.78,1.54) {$P''$};
 \node[teal,fill=white,inner sep=1pt] at (.566,.66) {$U''$};
 \fill[teal] (0,2) circle[radius=1.9pt];
 \fill[teal] (1,0) circle[radius=1.9pt];
 \fill[copper] (1,2) circle[radius=1.9pt];
 \node[left] at (0,0) {$0$};
 \foreach \a/\b in {0/A,1/B} \node[below] at (\a,-1.17) {$\b$};
 \node[below] at (.5,-1.17) {$\tfrac12$};
\end{scope}
\end{tikzpicture}
\caption{Vertex correction. The target vertex is $A$, and $BC$ lies on the opposite facet $X=0$. On $AB$ set $X=1-y$ and compare $P=X^2y^2$ with the correction $U$. Both second derivatives equal $2$ at $A$. At $B$ the correction reduces the derivative from $2$ to $0$.}\label{fig:correction}
\end{figure}

\Needspace{16\baselineskip}
\sect{From a correction on one face to a boundary lifting}\label{sec:oneface}
Fix $F$ and $j$, and put $c=\cod F$. Let $E\subsetneq F$ be a nonempty face of codimension $m$. Write $X$ for the barycentric coordinates of the vertices of $E$ and $Y$ for those of the remaining $m-c$ vertices of $F$. Thus $E$ is given by $Y=0$. We use homogeneous representatives of the polynomial pieces and take derivatives on the affine section where the coordinates sum to one.

\begin{lemma}[Correction on one face]\label{th:correction}
Let $n=|\alpha|\le r_m-j$ and $f\in\mathcal N_{E,j+n}$, with $\mathcal N_{E,j+n}=\mathbb R$ at a vertex. Homogenize $f$ to degree $k-j-n$. There is a correction $U_\alpha[f]\in\cW(F,j)$, linear in $f$, with the following properties.
\begin{enumerate}
\item Near $\Reg E$ the homogeneous representatives on each piece satisfy
\[
 U_\alpha[f](X,Y)=Y^\alpha f(X)+O\bigl(|Y|^{r_m-j+1}\bigr).
\]
\item On every face $H\subseteq F$ that does not contain $E$, all derivatives of $U_\alpha[f]$ through order $r_{\cod H}-j$ vanish.
\end{enumerate}
\end{lemma}

\Needspace{16\baselineskip}
\begin{proof}[Proof of Lemma~\ref{th:lift} using Lemma~\ref{th:correction}]
Given $b\in\mathcal B(F,j)$, start with $g=0$ and process the proper faces of $F$ in increasing dimension. On each $E$ correct the normal derivatives in order $n=0,\ldots,r_m-j$. Let $T_n$ denote the symmetric tensor of normal derivatives of order $n$ in the residual $b-T_{F,j}g$ on $E$, with $T_0$ denoting the difference of function values. Each component belongs to $\cW(E,j+n)$. On every nonempty proper face $H$ of $E$, $g$ already realizes all the prescribed data. Differentiate a component of $T_n$ in $p$ directions tangent to $E$. Whenever $n+p\le r_{\cod H}-j$, compatibility identifies its restriction to $H$ with the corresponding residual on $H$, which is zero. Thus each component belongs to $\mathcal N_{E,j+n}$.

Choose a vertex $V_\ast$ of $E$. For the vertex $V_i$ corresponding to $Y_i$, let $w_i$ be the orthogonal projection of $V_i-V_\ast$ onto $N_F E$. Affine independence of the vertices makes the $w_i$ a basis of $N_F E$. For $n>0$, decompose each direction into its tangential and normal parts. Every term involving a tangential derivative is a tangential derivative of a lower-order normal residual already set to zero, so it vanishes on each piece. It therefore suffices to correct the mixed derivatives along the $V_i-V_\ast$ to the values of $T_n$ on the corresponding $w_i$. Set
\[
 f_\alpha(X)=\frac{1}{\alpha!}
 T_n(X)[\underbrace{w_1,\ldots,w_1}_{\alpha_1},\ldots,
 \underbrace{w_{m-c},\ldots,w_{m-c}}_{\alpha_{m-c}}].
\]
For $n=0$ take $f_0=T_0$. Replace $g$ by $g+\sum_{|\alpha|=n}U_\alpha[f_\alpha]$. By \textup{(i)} the added derivatives of order $n$ are precisely $T_n$ and the lower derivatives do not change. Indeed, increasing $Y_i$ along $V_i-V_\ast$ decreases $X_\ast$ by the same amount. On differentiating $Y^\alpha f_\alpha(X)$ a total of $n$ times and setting $Y=0$, only terms in which all derivatives fall on $Y^\alpha$ can survive. The derivative with multi-index $\alpha$ gives $\alpha! f_\alpha$, and every other derivative of the same order gives zero. No other face processed earlier contains $E$, so \textup{(ii)} preserves all its data.

After the last correction $T_{F,j}g=b$. With the ordering and bases fixed, each update is linear in $b$. Thus $\mathcal L_{F,j}b=g$ defines the desired linear lifting.
\end{proof}

It remains to prove Lemma~\ref{th:correction}. We choose the exponents in the integral and verify its leading term on $E$. On faces $H$ not containing $E$ it suffices to prove a vanishing estimate. On faces strictly containing $E$ we must check that the derivatives are single-valued and that their traces have the required regularity.

\sect{Vanishing orders and transverse exponents}
Write $\delta_i=r_{i+1}-r_i$. By~\eqref{eq:construct}, $\delta_i\ge a_i$ for $1\le i\le d$. The $a_i$ are nondecreasing. No monotonicity of the $\delta_i$ is needed. Whenever $a_m<r_m$, we have
\begin{equation}\label{eq:limits}
 \begin{aligned}
 &m\le q,\qquad a_m=\floor{s_{m-1}/2},\qquad
 a_m\ge r_{m-2}\quad(m\ge2),\\
 &a_m+a_{m+1}\ge s_{m-1}\qquad (m<d).
 \end{aligned}
\end{equation}
For $2\le m\le q$, the inequalities $s_{m-2}\ge r_{m-2}$ and $r_{m-1}\ge r_{m-2}$ give $s_{m-1}\ge2r_{m-2}$. For the last inequality note that $r_{m+1}\ge r_m\ge a_m+1$. If $m<q$, then $s_m\ge s_{m-1}+1$. If $m=q<d$, then $a_{m+1}=r_{m+1}$. In either case $a_{m+1}\ge\ce{s_{m-1}/2}$.

Retain the notation of Lemma~\ref{th:correction} and put $L=r_m-j-n$. For $\sigma_X=\sum_i X_i>0$, the homogeneous representative $\sigma_X^{k-j-n} f(X/\sigma_X)$ preserves the vanishing orders on nonempty faces. Call the coordinates identically zero on a face the missing coordinates. If exactly $u\ge1$ of the $X$ coordinates are missing, membership in $\mathcal N_{E,j+n}$ gives a vanishing order of at least
\begin{equation}\label{eq:vanishing}
 D_u=r_{m+u}-j-n+1=r_{m+u}-r_m+L+1.
\end{equation}
More explicitly, in each incident polynomial piece of $f$ every nonzero monomial has total degree at least $D_u$ in the missing coordinates. If all $X$ coordinates vanish, then $u=d+1-m$ and $r_{d+1}=k-1$ gives $D_u=k-j-n$, exactly the homogeneous degree.

For each transverse exponent $\alpha_i$ choose an integer $0\le C_i\le\alpha_i$. In the integral below, $C_i$ controls the matching of two polynomial pieces, while $\nu_i=\alpha_i-C_i$ controls vanishing on other faces. We will need the following simultaneous bounds.

\Needspace{12\baselineskip}
\begin{lemma}[Choice of transverse exponents]\label{th:cutoffs}
Let $\mathcal I=\{i:\nu_i>0\}$ index the truncated exponents. If $a_m=r_m$, take $C_i=\alpha_i$. If $a_m<r_m$, write $A=a_m$ and $B=\floor{s_{m-2}/2}$ (take $B=A$ for $m=1$). In this case one can choose the $C_i$ to satisfy
\begin{equation}\label{eq:trunc}
 \begin{aligned}
 &0\le C_i\le A,\quad C_i+C_l\le A+B\ (i\ne l),\\
 &i\in\mathcal I\ \Longrightarrow\ C_i\ge B,\quad C_i+n-\alpha_i\ge A,\\
 &|\mathcal I|\ge2\ \Longrightarrow\ \max_i C_i\le B .
 \end{aligned}
\end{equation}
For any subset $I$ of the transverse indices, put $v=|I|$ and $C_I=\sum_{i\in I} C_i$. For $0\le u\le d+1-m$ and $h=m+u-v$ this choice also satisfies
\[
 C_I\le r_{m+u}-r_h
\qquad\text{if } u\ge1\ \text{or}\ |\mathcal I\setminus I|\ge2 .
\]
\end{lemma}
\begin{proof}
When $a_m<r_m$, order the indices so that $\alpha_1\ge\alpha_2\ge\cdots$ and put $\eta=n-\alpha_1$. We may have $B>r_{m-1}$, but always $B\le A$. Set
\[
 \begin{array}{ll}
 \eta<A-B: & C_1=\min(\alpha_1,A-\eta),\quad C_i=\alpha_i\quad (i>1),\\
 \eta\ge A-B: & C_i=\min(\alpha_i,B)\quad(1\le i\le m-c).
 \end{array}
\]
In the first case $\sum_i C_i\le A$ and only the first exponent can be truncated. In the second case the estimates follow from $n-\alpha_i\ge\eta\ge A-B$.

We next bound $C_I$. Equality holds for $v=0$, so assume $v>0$.

\step{Case $u\ge1$}
If $a_m=r_m$, the last increment alone suffices since $\delta_{m+u-1}\ge a_m=r_m\ge n\ge C_I$. Assume $a_m<r_m$.
If $h\ge m$, then $r_{m+u}-r_h$ is the sum of $v$ increments, each at least $A$. If $u=1,v=2$, then $h=m-1$. When $B\le r_{m-1}$ we have $\delta_m+\delta_{m-1}\ge A+B\ge C_I$. When $B>r_{m-1}$ we have $\delta_m\ge A\ge B>r_{m-1}$, whence $r_{m+1}-r_{m-1}\ge r_m\ge C_I$.

In the two remaining cases it suffices to prove $r_{m+u}-r_m\ge r_h$. If $u=1,v\ge3$, then $h\le m-2$ and~\eqref{eq:limits} gives $\delta_m\ge A\ge r_{m-2}\ge r_h$. If $u\ge2,h<m$, then~\eqref{eq:limits} yields
\[
 r_{m+u}-r_m\ge\delta_m+\delta_{m+1}\ge a_m+a_{m+1}\ge s_{m-1}\ge r_h .
\]
Thus in both cases
\[
 r_{m+u}-r_h=r_m+(r_{m+u}-r_m)-r_h\ge r_m\ge n\ge C_I .
\]
\step{Case $u=0$ and $|\mathcal I\setminus I|\ge2$}
Here $a_m<r_m$ and at least two $\alpha_i$ outside $I$ are at least $B+1$. Thus $r_m-C_I\ge n-C_I\ge2B+2$. If $v\ge2$, then $2B+2\ge s_{m-2}\ge r_h$. If $v=1$ and $B>r_{m-1}$, then $2B+2>r_h$. Finally, if $v=1$ and $B\le r_{m-1}$, then~\eqref{eq:trunc} gives $C_I\le B=a_{m-1}\le\delta_{m-1}=r_m-r_h$.
\end{proof}

\sect{The integral and its leading term on the target face}
Fix the choice in Lemma~\ref{th:cutoffs}, breaking ties by the original coordinate indices.
Put $D=\sum_i\partial_{X_i}$ and $M=\min_i X_i$, where $\one$ is the vector of ones. If $\nu_i=0$, take $H_i(t,y)=y^{\alpha_i}$. If $\nu_i>0$, set
\[
 H_i(t,y)=\frac{\displaystyle\int_0^{\min(t,y)}z^{\nu_i-1}(y-z)^{C_i}\,\mathrm dz}
 {\displaystyle\int_0^1 z^{\nu_i-1}(1-z)^{C_i}\,\mathrm dz}.
\]
Each piece of $H_i$ is a homogeneous polynomial of degree $\alpha_i$. For $t\ge y$ the substitution $z=yw$ gives $H_i=y^{\alpha_i}$. For $t<y$ the function $H_i$ contains the factor $t^{\nu_i}$. Computing $D^{L+1}f$ on each polynomial piece of $f$, define
\begin{equation}\label{eq:lift}
 {U(X,Y)=\int_0^M \frac{t^L}{L!}\,(D^{L+1} f)(X-t\one)
                    \prod_i H_i(t,Y_i)\,\mathrm dt .}
\end{equation}
The role of the normalization is evident from the difference of the two branches. For $t<y$ and $\nu_i>0$ the substitution $z=t+w(y-t)$ gives
\[
 y^{\alpha_i}-H_i(t,y)=
 (y-t)^{C_i+1}\,
 \frac{\int_0^1(t+w(y-t))^{\nu_i-1}(1-w)^{C_i}\,\mathrm dw}
 {\int_0^1z^{\nu_i-1}(1-z)^{C_i}\,\mathrm dz}.
\]
Thus the two polynomial pieces of $H_i$ differ by a multiple of $(y-t)^{C_i+1}$. We will use this fact to check derivative matching.

\Needspace{7\baselineskip}
\begin{lemma}[Piecewise degree and leading term]\label{th:leading}
Formula~\eqref{eq:lift} defines a homogeneous polynomial of degree $k-j$ on each cell of the given subdivision of $F$ and satisfies property \textup{(i)} of Lemma~\ref{th:correction}.
\end{lemma}
\begin{proof}
The order of the $X$ coordinates is unchanged along $X-t\one$, so for fixed $X$ we may use a single polynomial piece of $f$ throughout. Set
\[
 G(t)=\sum_{a=0}^L\frac{t^a}{a!}(D^a f)(X-t\one),\qquad
 G'(t)=-\frac{t^L}{L!}(D^{L+1} f)(X-t\one).
\]
At $t=M$, at least one of the coordinates $X_i-t$ vanishes. If $u$ coordinates attain the minimum, the resulting point belongs to the closure of the region of the chosen polynomial branch. By~\eqref{eq:vanishing}, $D_u\ge L+1$, so every term of $G(M)$ vanishes. If all coordinates attain the minimum, the same conclusion follows from homogeneity of degree $k-j-n\ge L+1$. This includes the case in which $E$ is a vertex. Replacing each $H_i(t,Y_i)$ by $Y_i^{\alpha_i}$ would give the integral $Y^\alpha[G(0)-G(M)]=Y^\alpha f(X)$. If $\mathcal I$ is empty, the expressions coincide. Otherwise, near the relative interior of $E$ the difference comes entirely from integration over $0\le t\le\max_{i\in\mathcal I}Y_i$. Each endpoint is zero or one of the $Y_i$. Counting total degree in $t$ and $Y$, the product of the $H_i$ contributes degree $n$ and $t^L\,\mathrm dt$ contributes degree $L+1$. After termwise integration, each monomial in the difference has degree at least $n+L+1=r_m-j+1$ in $Y$. Thus on every piece
\[
 U(X,Y)-Y^\alpha f(X)=O\bigl(|Y|^{r_m-j+1}\bigr).
\]

It remains to show that no further subdivision is needed. Restricting the ordering to $X$ leaves all previously unordered $X_i$ among the largest $\ell$ entries, so the polynomial piece of $f$ is fixed. If $\mathcal I=\varnothing$, then $U=Y^\alpha f(X)$. Otherwise $m\le q$, so $X$ has at least $\ell$ entries and every $Y_i$ below $M$ is in the ordered part.

If $M$ is in the ordered part, all integration endpoints have a fixed order. If it is among the first $\ell$ entries, $X$ has exactly $\ell$ entries and all $Y_i\le M$. Put $b=\max_iY_i$. The last integral is $Y^\alpha[G(b)-G(M)]=Y^\alpha G(b)$, independently of which $X_i$ is smallest. All remaining endpoints are linear. Differentiation lowers the degree by $L+1$, the factor $t^L\,\mathrm dt$ restores $L+1$ degrees and $\prod_i H_i$ contributes $n$ more. The total degree is $k-j$.
\end{proof}

\sect{Derivatives of the correction on other faces}
On a nonempty face $H\subseteq F$, let $u$ count the missing $X$ coordinates and let $I$ index the retained $Y_i$. Counting vertices gives
\[
 v=|I|,\qquad h=\cod H=m+u-v,\qquad C_I=\sum_{i\in I} C_i .
\]
Thus $u\ge1$ means that $H$ does not contain $E$, while $u=0,v\ge1$ means that $H$ strictly contains $E$.

\begin{lemma}[Faces not containing $E$]\label{th:otherfaces}
If $u\ge1$, the order of vanishing of $U$ on $H$ is at least $r_h-j+1$ on every piece incident to $\Reg H$.
\end{lemma}
\begin{proof}
Fix a coordinate ordering near a generic point of $H$. Since $M$ is a missing $X$ coordinate, each integration endpoint is zero or a missing coordinate. Rescale each interval to $[0,1]$. Then $t$ and the differences $X_i-t$ for missing $X_i$ are linear combinations of missing coordinates. By~\eqref{eq:vanishing}, $D^{L+1}f$ contributes order at least $D_u-L-1$, and $t^L\,\mathrm dt$ restores $L+1$ orders. If all $X$ coordinates are missing, homogeneity gives the same estimate.

For a missing $Y_i$ the factor $H_i$ contributes order $\alpha_i$. For a retained $Y_i$ the factor $t^{\nu_i}$ on the branch $t<Y_i$ contributes order at least $\nu_i$. By Lemma~\ref{th:cutoffs} the resulting order is at least
\[
 D_u+\sum_{i\notin I}\alpha_i+\sum_{i\in I}\nu_i
 =r_{m+u}-j+1-C_I\ge r_h-j+1 .
\]
The estimate holds on each piece and persists when positive coordinates coincide.
\end{proof}

\Needspace{9\baselineskip}
Now let $H\supsetneq E$, allowing $H=F$. Then $h=m-v$. Set $n_{\rm out}=\sum_{i\notin I}\alpha_i$. Denote by $U_I$ the integral in~\eqref{eq:lift} with only the factors $H_i$ for $i\in I$ retained and with $L$ unchanged.

\begin{lemma}[Integral in the retained coordinates]\label{th:retained}
In the relative interior of $H$ one has
\begin{equation}\label{eq:kept}
 U_I\in C^{s_h-j-n_{\rm out}}(\Reg H)\qquad (s_h-j-n_{\rm out}\ge0).
\end{equation}
\end{lemma}
\begin{proof}
Order the positive coordinates. It suffices to compare the polynomials before and after each adjacent exchange. First fix the integration endpoints and vary the branch of $f$. If $m\ge q$, then $E$ is unsubdivided and $f$ has a single piece. If $m<q$, the difference of the two pieces of $f$ across $X_i=X_l$ contains the factor
\[
 (X_i-X_l)^{s_m-j-n+1},\qquad s_m-j-n\ge s_{m-1}\ge s_h .
\]
Since $D(X_i-X_l)=0$ and simultaneous translation of the $X$ coordinates preserves $X_i-X_l$, differentiation and translation preserve this factor. If $I\cap\mathcal I=\varnothing$, then $U_I=f\prod_{i\in I}Y_i^{\alpha_i}$ and the claim follows.

Suppose $I\cap\mathcal I\ne\varnothing$, so that $m\le q$. If an exchange changes both the branch of $f$ and the upper limit, insert an intermediate integral with the new polynomial branch and the original endpoints. The integral on each subinterval is evaluated as a polynomial, so the branch extends beyond its original region. The divisibility argument above covers the first difference. For the second, keep the branch fixed and vary only the endpoints. Between two endpoints $a,b$ put $t=a+w(b-a)$. Each of $\mathrm dt$, $a-t$ and $b-t$ supplies a factor $b-a$. Only three types of exchange can affect the integral.

\step{Two $X$ coordinates exchange the minimum}
Here $X_i$ and $X_l$ are the two smallest $X$ coordinates. Setting both to zero while keeping the other coordinates fixed gives a point in the closure of the region of the chosen branch. We may therefore use the vanishing order for two missing coordinates on this branch. Between the endpoints both $X_i-t$ and $X_l-t$ contain a factor $X_i-X_l$. By~\eqref{eq:vanishing}, at least $D_2-L-1$ powers remain after differentiation. Including the differential gives at least $D_2-L=r_{m+2}-r_m+1\ge s_{m-1}+1$ powers by~\eqref{eq:limits}. For just two $X$ coordinates the same estimate follows from homogeneity.

\step{A coordinate $Y_i$ crosses $M$}
Only $i\in I\cap\mathcal I$ matters. The difference of the two branches of $H_i$, the vanishing order of $D^{L+1}f$ and the differential give at least the following power of $Y_i-M$
\[
 (C_i+1)+(D_1-L-1)+1=C_i+\delta_m+2 .
\]
For $v=1$, use $C_i+n_{\rm out}\ge A$ and $\delta_m\ge A$ to obtain
\[
 C_i+\delta_m+2+n_{\rm out}\ge 2A+2
 =2\floor{s_{m-1}/2}+2\ge s_{m-1}+1 .
\]
This explains the floor of half the trace order in~\eqref{eq:increment}. For $v\ge2$ use $C_i\ge B$, $\delta_m\ge B$ and $2B+1\ge s_{m-2}$. Both cases give the bound in~\eqref{eq:kept}.

\step{Two $Y$ coordinates exchange below $M$}
Write $H_i$ as $Y_i^{\alpha_i}$ plus a correction supported where $t<Y_i$. Only the product of two corrections involves $\min(Y_i,Y_l)$, which requires both exponents to be truncated. By~\eqref{eq:trunc} we have $C_i=C_l=B$, so integration gives at least the following power of $Y_i-Y_l$
\[
 (C_i+1)+(C_l+1)+1=2B+3\ge s_{m-2}+1.
\]
Other adjacent transpositions leave the integration endpoints unchanged. When several coordinates coincide, successive adjacent interchanges of the tied coordinates connect all relevant permutations. Thus~\eqref{eq:kept} holds at these points as well.
\end{proof}

\begin{lemma}[Derivatives on faces containing $E$]\label{th:containing}
Let $E\subsetneq H\subseteq F$. For $0\le p\le r_h-j$ (only $p=0$ is needed for $H=F$), every derivative of $U$ of order $p$ along $F$ is single-valued on $\Reg H$. If $s_h-j-p\ge0$, its trace belongs to $C^{s_h-j-p}(\Reg H)$.
\end{lemma}
\begin{proof}
Let $J=\mathcal I\setminus I$ consist of the indices $i$ with $Y_i|_H=0$ and $\nu_i>0$. Write
\[
 U=\Big(\prod_{i\notin I}Y_i^{\alpha_i}\Big)U_I+W.
\]
To differentiate the first term along $F$, write $Z=(X,(Y_i)_{i\in I})$ for the retained coordinates and $\sigma$ for their sum. By the integral formula, $U_I$ is homogeneous of degree $k-j-n_{\rm out}$ in $Z$. For $\sigma>0$,
\[
 U_I(Z)=\sigma^{k-j-n_{\rm out}} U_I(Z/\sigma).
\]
The right-hand side uses only the values on $H$ and is independent of the missing coordinates. Thus the regularity in Lemma~\ref{th:retained} extends to the positive cone in the retained coordinates. Derivatives along $F$ are obtained by restricting to the affine hyperplane on which all coordinates sum to one.

If $p<n_{\rm out}$, the differentiated first term still contains a missing variable and vanishes on $H$. If $p\ge n_{\rm out}$ and $m\le q$, then $s_h\ge r_h$. Lemma~\ref{th:retained} leaves regularity of order $s_h-j-p$ after at most $p-n_{\rm out}$ further differentiations. If $m>q$, then $f$ is one polynomial and no exponent is truncated, so the claim is immediate.

If $J=\varnothing$, then $W=0$. Otherwise, near each point of $\Reg H$ the integral for $W$ is confined to $0\le t\le\max_{i\in J}Y_i$, where $t$ is smaller than every retained positive coordinate.

\step{Case $|J|\ge2$}
For $i\in I$, the factor $H_i$ contains $t^{\nu_i}$. The order of vanishing of $W$ in the missing variables is at least
\begin{equation}\label{eq:rest}
 L+1+n_{\rm out}+\sum_{i\in I}\nu_i=r_m-j+1-C_I .
\end{equation}
The case $u=0$ of Lemma~\ref{th:cutoffs} gives $C_I\le r_m-r_h$, so this order is at least $r_h-j+1$. Thus $W$ contributes nothing to the derivatives in question.

\step{Case $J=\{i\}$}
The bound in~\eqref{eq:rest} need not exceed $p$, but the upper limit for $W$ is now $Y_i$. In the integrand of~\eqref{eq:lift} replace $H_i$ by $H_i(t,Y_i)-Y_i^{\alpha_i}$. The other missing variables occur only as monomials, and every retained factor uses its branch for $t<Y_l$. Thus the formula is independent of the ordering of the missing coordinates. Only the polynomial branch of $f$ can vary.

If $m=q$, then $f$ has just one piece. If $m<q$, the divisibility argument in the proof of Lemma~\ref{th:retained} shows that the difference of adjacent pieces of $D^{L+1}f(X-t\one)$ retains the factor $(X_a-X_b)^{s_m-j-n+1}$. This factor is independent of $t$ and can be taken outside the integral. Since $s_m-j-n\ge s_{m-1}\ge s_h\ge r_h$, the derivatives of $W$ of order $p$ are single-valued and their traces are at least $C^{s_h-p}$, as required.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{th:correction}]
Take $U_\alpha[f]=U$ from~\eqref{eq:lift}. Lemma~\ref{th:leading} gives the piecewise degree and property \textup{(i)}. On $\Reg E$, the derivatives through order $r_m-j$ are determined by $Y^\alpha f(X)$. For $p\ge n$, taking $p$ derivatives and restricting to $E$ differentiates $f$ at most $p-n$ times. Since $f\in\mathcal N_{E,j+n}$, the resulting traces have the required regularity. For $p<n$ they vanish. Lemmas~\ref{th:otherfaces} and~\ref{th:containing} treat the relative interiors of all remaining faces.

At a point $z\in\partial H$ we check separately that the derivatives are single-valued and that their traces have the required regularity. Take the unique face $H'\subsetneq H$ with $z\in\Reg H'$. The derivatives already agree on $H'$ for all subcells containing $z$, and $r_{\cod H'}\ge r_h$. This includes subcells meeting $H$ only on its boundary.

It remains to compare derivatives along $H$. Fix the trace of a derivative of order $p$ and suppose $s_h-j-p\ge0$. Order all coordinates on $H$. The orderings incident to $z$ differ only within blocks of tied coordinates, including the block of zeros. Adjacent exchanges within each block connect all its permutations. The interface for each exchange contains $z$ and has relative interior meeting $\Reg H$. On this interface the derivatives of the two trace polynomials in all directions tangent to $H$ agree through order $s_h-j-p$. They therefore agree at $z$ by continuity on the closure. This argument also applies when the required tangential order exceeds $r_h-j-p$.

Hence $U\in\cW(F,j)$, and Lemma~\ref{th:otherfaces} gives property \textup{(ii)}. Linearity in $f$ follows from~\eqref{eq:lift}.
\end{proof}
\sectionstart{Necessity of the extendability conditions}\label{sec:force}
First we vary the positions of neighboring cells to identify the one-sided derivatives determined by the face data. We then obtain a degree bound by considering interpolation at the two endpoints of an edge. Finally, the lifting from Section~\ref{sec:prooflift} produces a test function ruling out forced matching orders above $\old$.
Throughout this section the family $V$ is extendable, $\PP_k(K)\subseteq V(K_q)\subseteq\wt(K_q)$, and the matching rule is that of Theorem~\ref{th:max}. Here $V$ may be a proper subspace of $\wt$. Only in Section~\ref{sec:finish}, when we exclude additional directional derivatives, shall we use $V=\wt$.

\sect{Auxiliary orders}
Prescribed data may determine one-sided derivatives of orders higher than $r_m$. To avoid assuming in advance that the orders equal $r_m$, introduce the auxiliary orders $\RR$ and $S_m$. Set $R_0=0$ and $R_1=S_0=r$ and define recursively
\begin{equation}\label{eq:aux}
 \begin{gathered}
 A_m=\begin{cases}\min\{R_m,\floor{S_{m-1}/2}\},&m\le q,\\R_m,&m>q,\end{cases}
 \qquad S_m=\max\{s_m,S_{m-1}+R_m\},\\
 R_{m+1}=\max\{r_{m+1},R_m+A_m\}\qquad(m<d).
\end{gathered}
\end{equation}
Compute $A_m$ up to $m=d$. Set $s_d=0$ to define $S_d$, with no extra vertex condition. The recursion gives $R_m\ge r_m$ and $S_m\ge t_m$ for $m<d$, and the sequence $A_m$ is nondecreasing. Until the degree bound is established we use $R_{m+1}\ge R_m+A_m$ only for $m<d$.
\sect{Transferring face data between simplices}
Write $\D_H$ for the values and derivatives on $H$ and all its nonempty subfaces prescribed by $\old$. We call such data realizable if they come from a local function on some macro-element having $H$ as a face. We use the same physical coordinates to compare derivatives on different cells. A cell vertex outside $H$ is called an exterior vertex relative to $H$.

\begin{lemma}[Transfer and simultaneous realization of face data]\label{th:transfer}
Every realizable $\D_H$ can be realized on any macro-element with face $H$. Suppose the added directions of $U=[H,P]$ and $W=[H,Q]$ have linearly independent projections onto $N H$. If realizable data $\D_U,\D_W$ induce on $H$ the same data $\D_H$, some macro-element containing $U,W$ supports a local function realizing both sets of data.
\end{lemma}
\begin{proof}
Fix $O\in\Reg H$ and let $\cod H=m$. A cell with face $H$ is completed by $m$ exterior vertices. Their displacement vectors from $O$ project onto a basis of $N H$. First replace a single vertex. If the old and new vertices lie on opposite sides of the common facet, the two cells form a conforming mesh. Extension from the old cell preserves $\D_H$. If the vertices lie on the same side, first move to an auxiliary vertex on the opposite side and then to the desired vertex. For two arbitrary bases, insert the target vectors successively. Each new vector has a nonzero coefficient on a basis vector yet to be fixed, since otherwise it would lie in the span of the previously inserted vectors. Replacing that basis vector preserves nondegeneracy and gives the desired cell in finitely many steps.

For simultaneous realization, let $w_1=P-O$ and $w_2=Q-O$. Choose $w_3,\ldots,w_m\in N H$ so that together with the orthogonal projections of $w_1,w_2$ onto $N H$ they form a basis of $N H$. No extra vectors are needed if $m=2$. Choosing one point from each pair $O\pm w_i$, $1\le i\le m$, and taking the convex hull with $H$ gives $2^m$ cells. Upon projection, coordinates with opposite signs vanish on the intersection, so the cells meet in common faces. Select two cells with opposite sign patterns beginning with $(+,-)$ and $(-,+)$. Realize the two sets of data separately on these cells by the first part. They intersect precisely in $H$. Extend the two functions to the whole mesh and restrict the extension to the cell with all signs positive.
This cell meets the first prescribed cell in a face containing $U$ and the second in a face containing $W$. Its restriction therefore realizes both sets of data.
\end{proof}

\sect{One-sided directional derivatives and trace regularity}
\begin{lemma}[Derivatives determined by face data]\label{th:jets}
Let $\cod H=m\ge1$ and let $z\in\Reg H$ be generic. Fix realizable data $\D_H$. For any function $g$ realizing the data, put $U=[H,P]$ and $f_U=g|_U$. For $0\le n\le R_m$ there is a homogeneous polynomial of degree $n$, denoted by $J_n^H(z;u)$ and determined by the data, such that
\begin{equation}\label{eq:unique}
 D_u^n f_U(z)=J_n^H(z;u),\qquad u=P-z+w,\quad w\in T H .
\end{equation}
The derivative on the left is taken from within $U$. For $w\in T H$ we have
$J_n^H(z;w)=D_w^n(g|_H)(z)$. On each region of $H$ defined by a strict ordering of its barycentric coordinates, the coefficients of $J_n^H$ as a polynomial in $u$ are polynomials in $z$. If $\dim H>0$, then
\begin{equation}\label{eq:trace}
 (D^\alpha g)|_H\in C^{S_m-|\alpha|}(H),\qquad |\alpha|\le r_m.
\end{equation}
\end{lemma}

We first compare two distinct directions and then set them equal. The next lemma allows us to take this last step in a polynomial identity. Let $\pi$ denote orthogonal projection onto $N H$. For a nonempty finite set $I\subseteq\{0,1,\ldots\}$, let $\mathcal P_I$ denote the space of polynomials whose nonzero homogeneous components have degrees in $I$.

\begin{lemma}[Joint polynomial extension by separate interpolation]\label{th:joint}
Suppose $\dim N H\ge2$ and let
\[
 \mathcal O=\{(u,v)\in\mathbb R^d\times\mathbb R^d:
                  \pi u,\pi v\ \text{are linearly independent}\}.
\]
Let $B$ be defined on $\mathcal O$. For each fixed $u$ with $\pi u\ne0$, suppose $B(u,\cdot)$ is the restriction of a polynomial in $\mathcal P_I$. Assume the same for $B(\cdot,v)$ whenever $\pi v\ne0$. Then $B$ extends uniquely to a joint polynomial in $u,v$ whose homogeneous degrees in each group of variables belong to $I$.
\end{lemma}
\begin{proof}
Point evaluations on any nonempty open set span $\mathcal P_I^*$, since otherwise a nonzero polynomial would vanish on that set. Choose vectors $v_1,\ldots,v_N$ with nonzero projections whose point evaluations form a basis of $\mathcal P_I^*$. Take $L_i\in\mathcal P_I$ with $L_i(v_j)=\delta_{ij}$. Write $P_i$ for the polynomial extension of $B(\cdot,v_i)$ and set
\[
 \widetilde B(u,v)=\sum_{i=1}^N P_i(u)L_i(v).
\]
If $\pi u$ avoids all lines $\mathbb R\pi v_i$, interpolation in the second variable gives $\widetilde B(u,v)=B(u,v)$ for every admissible $v$. Such $u$ form a dense open set. Now fix any $v$ with $\pi v\ne0$. The two polynomials in $u$ agree on the intersection of this open set with $\{u:(u,v)\in\mathcal O\}$, hence on the entire slice. Uniqueness follows because $\mathcal O$ is nonempty and open.
\end{proof}

The next lemma quantifies the extra vanishing at the origin forced by varying the slope of an interface while keeping the transverse derivatives fixed.

\begin{lemma}[Divisibility for a variable slope]\label{th:tilted}
Let $p\ge1$ and $M\ge0$ be integers. Suppose that for every $\tau\in\mathbb R$ the polynomial $\Delta_\tau(x,y)$ satisfies
\begin{equation}\label{eq:moving}
 (x-\tau y)^p\mid\Delta_\tau,\qquad
 \Delta_\tau\equiv\Delta_0\pmod{y^{M+1}}.
\end{equation}
Then for $0\le i\le M$,
\[
 x^{p+M-i}\mid \partial_y^i\Delta_0(x,0).
\]
\end{lemma}
\begin{proof}
It suffices to show that the coefficient of $x^{t-i}y^i$ in $\Delta_0$ vanishes whenever $i\le M$ and $t<p+M$. For $t<p$ this follows from divisibility. Fix $p\le t<p+M$ and write the homogeneous part of degree $t$ of $\Delta_\tau$ as $x^t h_\tau(y/x)$. By the congruence,
\[
 h_\tau(z)\equiv d(z)=\sum_{i=0}^{M}d_i z^i \pmod{z^{M+1}},
\]
where the $d_i$ are independent of $\tau$. Divisibility makes $h_\tau(z)/(1-\tau z)^p$ a polynomial of degree at most $t-p<M$. Its coefficient of $z^M$ is therefore zero, giving
\[
 0=[z^M]\,d(z)(1-\tau z)^{-p}
   =\sum_{i=0}^M d_i\binom{p+M-i-1}{M-i}\tau^{M-i}.
\]
The polynomial in $\tau$ on the right vanishes identically. The powers are distinct and all binomial coefficients are nonzero, so every $d_i$ vanishes.
\end{proof}

We now compare mixed derivatives in two directions. For this step we assume Lemma~\ref{th:jets} only in smaller codimensions.

\begin{lemma}[Mixed derivatives in two directions]\label{th:polarized}
Let $m\ge2$ and assume the conclusions of Lemma~\ref{th:jets} in codimensions $1,\ldots,m-1$. Fix a face $H$ of codimension $m$, a generic point $z$ of $H$ and realizable data $\D_H$. For $r_m<n\le R_m$ put
\[
 R=R_{m-1},\quad S=S_{m-2},\quad
 a=\max(0,n-R),\quad I=\{a,\ldots,n-a\}.
\]
Take $U=[H,P]$ and $W=[H,Q]$ with realizable data $\D_U,\D_W$ compatible with $\D_H$.
Let $u=P-z+w$ and $v=Q-z+w'$, where $w,w'\in T H$ and $(u,v)\in\mathcal O$. For $j\in I$ write
\[
 c_j(U,u;v)=\lim_{x\downarrow0}
      \frac{\mathrm d^{\,n-j}}{\mathrm dx^{n-j}}J_j^U(z+xu;v).
\]
We suppress the dependence of $c_j$ on $\D_U$. These limits exist and satisfy
\begin{equation}\label{eq:mix}
 \sum_{j\in I}\binom{n-2a}{j-a}c_j(U,u;v)
 =\sum_{j\in I}\binom{n-2a}{j-a}c_{n-j}(W,v;u).
\end{equation}
\end{lemma}
\begin{proof}
Since $n>r_m$, equation~\eqref{eq:aux} gives $n\le R+A_{m-1}\le2R$. Thus $I$ is nonempty, and both $j$ and $n-j$ are at most $R$. For all sufficiently small $x>0$, the point $z+xu$ stays in one region of $U$ with strictly ordered coordinates. By the induction hypothesis the coefficients of $J_j^U(z+xu;v)$ are polynomials in $x$ on this interval. Hence the limit exists and $c_j(U,u;v)$ is homogeneous of degree $j$ in $v$.

Use Lemma~\ref{th:transfer} to realize the two sets of data simultaneously and consider the section $z+xu+yv$ in $[H,P,Q]$. In the first quadrant near the origin, the barycentric coordinates of $P,Q$ are precisely $x,y$. Denote the polynomial pieces next to the $x$- and $y$-axes by $F_x,F_y$, respectively. If the section is unsplit, put $F_x=F_y$. For $p_x=z+xu$ we have $v-(Q-p_x)\in T U$. The induction hypothesis gives
$\partial_y^j F_x(x,0)=J_j^U(p_x;v)$. Differentiate for $x>0$ and take the one-sided limit. Applying the same argument on the other axis gives
\[
 \partial_x^{n-j}\partial_y^j F_x(0,0)=c_j(U,u;v),\qquad
 \partial_x^{n-j}\partial_y^j F_y(0,0)=c_{n-j}(W,v;u).
\]
If the interface $x=y$ occurs, then $m-1\le q$, so $a\le A_{m-1}\le\floor{S/2}$.
The face $[H,P,Q]$ has codimension $m-2$. For $m=2$ use the $C^{S_0}$ regularity on the macro-element, and for $m>2$ use~\eqref{eq:trace} in the induction hypothesis. In either case $(x-y)^{S+1}\mid F_x-F_y$. Apply the operator
\[
 \partial_x^a\partial_y^a(\partial_x+\partial_y)^{n-2a}
\]
to this difference. Differentiation along the interface by $\partial_x+\partial_y$ preserves the power of $x-y$, and the remaining derivatives lower it by at most $2a\le S$. The result vanishes at the origin. Expanding the operator by the binomial theorem gives~\eqref{eq:mix}. For an unsplit section the identity follows directly from $F_x=F_y$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{th:jets}]
We induct on the codimension $m$. In codimension zero we use only the $C^{S_0}$ regularity on the macro-element. For $0\le n\le r_m$ the data $\D_H$ already specify the derivative of order $n$. Evaluating this symmetric tensor on $n$ copies of $u$ gives $J_n^H(z;u)$ in~\eqref{eq:unique}. This covers all orders when $m=1$.

\step{One-sided derivatives of order greater than $r_m$}
Suppose $r_m<n\le R_m$, so $m\ge2$. Use the notation of Lemma~\ref{th:polarized}. For any $u$ with $\pi u\ne0$ we may take $P=z+u$. Complete $[H,P]$ to a macro-element and apply Lemma~\ref{th:transfer} to transfer $\D_H$ to that cell. This produces compatible data $\D_U$. Choose $\D_W$ in the same way for $v$.

On $\mathcal O$ denote the common value in~\eqref{eq:mix} by $B(u,v)$. Fix $u,v$. If we change $P$ or $\D_U$, we may use the same $\D_W$ for both comparisons, so the right-hand side remains unchanged. The same reasoning applies with the roles reversed. Thus $B$ depends only on $u,v$ and the fixed $\D_H,z$. For fixed $u$, the left-hand side belongs to $\mathcal P_I$ in $v$. For fixed $v$, the right-hand side belongs to $\mathcal P_I$ in $u$. By Lemma~\ref{th:joint}, $B$ has a unique joint polynomial extension.

Let $C_j(u,v)$ be the homogeneous component of this extension of degree $j$ in $v$, divided by $\binom{n-2a}{j-a}$. For fixed $u$ with $\pi u\ne0$, comparison of the homogeneous components in $v$ on the left of~\eqref{eq:mix} gives $C_j(u,v)=c_j(U,u;v)$ for all $v$. In particular, we can now set $v=u$ without constructing a degenerate simplex. Since $u\in T U$, tangential compatibility at the previous induction step gives
\[
 C_j(u,u)=\lim_{x\downarrow0}
       \frac{\mathrm d^{\,n-j}}{\mathrm dx^{n-j}}D_u^j f_U(z+xu)
       =D_u^n f_U(z).
\]
The homogeneous degrees of $C_j(u,u)$ belong to $j+I$. For $j=a$ the largest possible degree is $n$, and for $j=n-a$ the smallest possible degree is $n$. The two polynomials agree for all $u$ with $\pi u\ne0$. They therefore define the same homogeneous polynomial of degree $n$. Taking it for $J_n^H(z;u)$ proves~\eqref{eq:unique}.

\step{Tangential compatibility and piecewise polynomial coefficients}
Fix $P$ and substitute $u=P-z+tw$ into~\eqref{eq:unique}, with $w\in T H$. For each fixed $t$, a sufficiently short segment from $z$ into $U$ along $u$ lies in the same polynomial piece, since $z$ is generic. Comparing the coefficients of $t^n$ gives $J_n^H(z;w)=D_w^n(g|_H)(z)$.

Choose vectors $u_i$ with nonzero projections whose point evaluations determine homogeneous polynomials of degree $n$ uniquely. Fix $z_0\in H$ and put $P_i=z_0+u_i$. By Lemma~\ref{th:transfer}, for each $i$ we may fix a local function realizing $\D_H$. Since $u_i-(P_i-z)=z-z_0\in T H$, the value $J_n^H(z;u_i)$ comes from the same polynomial piece of that function as $z$ varies in a region of strict ordering. The interpolation matrix is independent of $z$, so all coefficients are polynomials in $z$.

\step{Trace regularity from varying the exterior vertex}
Suppose $\dim H>0$. If $H$ is unrefined, each prescribed derivative trace is a single polynomial. Otherwise choose a relative interior point of an interior interface of $H$. Let $x$ be the difference of the two barycentric coordinates that exchange order and extend $x$ constantly along $N H$. Fix a unit normal $e\in N H$ and let $y$ be the physical coordinate along $e$. For each $\tau\in\mathbb R$, choose $P_0\in\operatorname{aff}H$ with $x(P_0)=\tau$ and put $P=P_0+e$. By Lemma~\ref{th:transfer}, realize the same data $\D_H$ on $[H,P]$.

Near the chosen point the new barycentric coordinate $y$ is the smallest. Writing a point as $(1-y)Z+yP$ with $Z\in H$, we see that the difference of the two original barycentric coordinates is $(1-y)x(Z)=x-\tau y$. Order the two pieces by the sign of this difference and denote their polynomial difference by $\Delta_\tau$. Hold the other tangential coordinates fixed. We verify both hypotheses of Lemma~\ref{th:tilted}.
\begin{enumerate}
\item The face $[H,P]$ has codimension $m-1$. Trace regularity at the previous step (or $C^{S_0}$ regularity for $m=1$) gives the factor $(x-\tau y)^{S_{m-1}+1}$ in the difference of the two polynomials.
\item At $y=0$ apply~\eqref{eq:unique} on each open side of the interface. Since $e-(P-z)=z-P_0\in T H$, the one-sided derivative of order $i$ along $e$ equals $J_i^H(z;e)$ and is independent of $\tau$ for $0\le i\le R_m$. By polynomial identity, the coefficient of $y^i$ on each branch is independent of $\tau$. Thus $\Delta_\tau\equiv\Delta_0\pmod{y^{R_m+1}}$.
\end{enumerate}
Take $p=S_{m-1}+1$ and $M=R_m$. Lemma~\ref{th:tilted} yields
\[
 x^{S_{m-1}+R_m+1-i}\mid\partial_y^i\Delta_0(x,0)
 \qquad (0\le i\le R_m).
\]
The remaining tangential coordinates range over an open set, so this divisibility holds identically in those variables as well. For $i\le r_m$ these one-sided derivatives give the two polynomial branches of the normal derivative trace prescribed by $\D_H$. Varying the unit normal $e$ and using homogeneity and polarization gives the same divisibility for every mixed normal derivative of order $i$.

For $|\alpha|\le r_m$, decompose each direction into its normal and tangential parts. A term with $i$ normal derivatives requires $|\alpha|-i$ further derivatives along $H$. The difference of the two pieces therefore retains a factor $x^{S_{m-1}+R_m+1-|\alpha|}$. Together with the condition in~\eqref{eq:space}, this gives trace regularity of order at least
\[
 \max\{s_m,S_{m-1}+R_m\}-|\alpha|=S_m-|\alpha|.
\]
Whenever several coordinates coincide, including zero coordinates on the boundary, adjacent exchanges within the tied blocks connect all incident orderings. The derivative identities for each exchange extend to the closure of the corresponding interface. Hence~\eqref{eq:trace} holds on all of $H$, completing the induction.
\end{proof}

\begin{remark}
Equation~\eqref{eq:unique} asserts that one-sided directional derivatives taken in a face containing $H$ and of dimension one higher are determined by $\D_H$. When $n>r_m$, this alone does not establish agreement of derivatives of order $n$ on all incident subcells of a macro-element. On taking $s_1=\cdots=s_{d-1}=0$ we have $R_m\ge r_m$ and hence $S_m\ge s_m^\ast$. Thus~\eqref{eq:trace} proves the inclusion of Theorem~\ref{th:max}. Its maximality assertion follows from Corollary~\ref{th:simple}.
\end{remark}

\sect{A degree bound from the two endpoints of an edge}
\begin{lemma}\label{th:degree}
Under the hypotheses of this section, $k\ge R_d+A_d+1$.
\end{lemma}
\begin{proof}
Partition $[-1,2]^d$ into unit cubes and triangulate each cube by ordering its local coordinates. These orderings agree on common faces. Take the body diagonal of the central cube $[0,1]^d$ as an edge. In each of $[-1,0]^d$ and $[1,2]^d$ choose a simplex containing the corresponding endpoint. The two simplices are disjoint, so polynomials may be prescribed independently on them. Since $V(K_q)$ contains $\PP_k(K)$, the same polynomial may be used on any cell incident to the corresponding endpoint. By~\eqref{eq:unique} the extended edge trace must therefore have that polynomial's endpoint derivatives through order $\min(k,R_d)$.

If $k\le R_d$, prescribe the constants $0,1$ at the two ends. The adjacent edge segments must then be identically $0,1$, respectively. There are at most two segments, contradicting continuity. If $k>R_d$, arbitrary Taylor polynomials in an affine coordinate along the edge allow $2(R_d+1)$ independent endpoint data in total. Comparing with the dimension of the univariate spline space gives
\begin{equation}\label{eq:degree}
 2(R_d+1)\le k+1+\mathbf1_{\{q=d\}}\max(0,k-S_{d-1})
 \quad\Longrightarrow\quad k\ge R_d+A_d+1.
\end{equation}
Only for $q=d$ is the edge bisected. The difference between the two polynomial pieces must vanish to order at least $S_{d-1}+1$ at the midpoint. If $q<d$ or $k\le S_{d-1}$, the displayed inequality gives $k\ge2R_d+1$ directly. Otherwise $2k\ge2R_d+1+S_{d-1}$. Rounding up and using~\eqref{eq:aux} yields~\eqref{eq:degree}.
\end{proof}
\sect{Functions with homogeneous boundary data}\label{sec:finish}
Now assume $V=\wt$. Set $R_{d+1}=k-1$ and $\delta_i=R_{i+1}-R_i$. Lemma~\ref{th:degree} and~\eqref{eq:aux} give $\delta_i\ge A_i$ for all $1\le i\le d$. Hence $(\RR,(S_0,\ldots,S_{d-1}))$ satisfies~\eqref{eq:construct}. For the rest of this section we use $\cW$ and the lifting formula with these auxiliary orders, replacing $a_i$ by $A_i$ in~\eqref{eq:limits} as well.

To prove $R_m=r_m$ we need a function on a face $H$ of codimension $m$ that is positive in its relative interior and has zero prescribed derivatives on every proper subface. Using it as the coefficient of the term of order $R_m$ in the lifting tests whether the lower-order data already determine that derivative.
\begin{lemma}\label{th:bubble}
Let $H$ have codimension $m\ge1$ and $N=d+1-m$ barycentric coordinates $X_i$. Put $D_\ast=k-R_m$. There exists $f\in\cW(H,R_m)$ of homogeneous degree $D_\ast$, positive on $\Reg H$, that vanishes on every nonempty proper subface with $u$ missing coordinates to order at least $e_u=R_{m+u}-R_m+1$.
\end{lemma}
\begin{proof}
If $H$ is a vertex, take $f=1$, represented on the cone by $X_1^{D_\ast}$.
If $N\ge2$ and $H$ is unsubdivided, then $m\ge q$. Take
\[
 f=X^\beta,\qquad \beta=(\delta_m+1,\delta_{m+1},\ldots,\delta_d).
\]
For $m\le i<d$, the inequalities $i+1>q$ and $R_i\ge1$ give
\[
 \delta_{i+1}\ge A_{i+1}=R_{i+1}=R_i+\delta_i\ge\delta_i+1.
\]
In particular, $\delta_{m+1}\ge\delta_m+1$, so $\beta$ remains nondecreasing after the increment of its first entry. Only the bounds on unsubdivided faces have been used here. By the definition of $\delta_i$, the entries of $\beta$ sum to $k-R_m$ and the smallest $u$ entries sum to $R_{m+u}-R_m+1$.

If $H$ is subdivided, then $m<q$. Put $P=\ce{(S_m-R_m)/2}$. Since $P$ can be much larger than $R_m$, the degree left for the integral construction need not be nonnegative. From $R_m\ge1$ and~\eqref{eq:aux}, for $i\ge m+u$ and $1\le u<N$ we have
\begin{equation}\label{eq:estimate}
 \delta_i\ge A_i\ge\min(R_{m+u},P),\qquad
 D_\ast=e_u+\sum_{i=m+u}^d\delta_i
 \ \ge\ e_u+(N-u)\min(R_{m+u},P).
\end{equation}
Here we used $\floor{S_m/2}\ge P$ and $R_{d+1}=k-1$.

\textbf{If $D_\ast\le NP$,} distribute $D_\ast$ as evenly as possible among $N$ nonnegative integers $\beta_i$ differing pairwise by at most one. Take $f=X^\beta$, a polynomial satisfying every smoothness condition. If $R_{m+u}\ge P$, each of the $N-u$ retained entries is at most $P$. By~\eqref{eq:estimate} the missing $u$ entries therefore sum to at least $e_u$. If $R_{m+u}<P$, suppose that the missing entries sum to less than $e_u$. Each is then at most $e_u-1$, so each retained entry is at most $e_u\le R_{m+u}$. The total is less than $e_u+(N-u)R_{m+u}$, contradicting~\eqref{eq:estimate}.

\textbf{If $D_\ast>NP$,} put $b=D_\ast-NP-1\ge0$ and take
\begin{equation}\label{eq:positive}
 f(X)=\int_0^{\min_i X_i} t^b\prod_{i=1}^N(X_i-t)^P\,\mathrm dt.
\end{equation}
On each subcell the upper limit is a fixed barycentric coordinate. If neighboring pieces use $X_i$ and $X_l$, their difference is the integral from $X_l$ to $X_i$. With $t=X_l+\tau(X_i-X_l)$, the product $(X_i-t)^P(X_l-t)^P$ supplies a factor $(X_i-X_l)^{2P}$ and the differential supplies another factor $X_i-X_l$. Thus $f$ is at least $C^{2P}$, with $2P\ge S_m-R_m$. For $u$ missing coordinates the vanishing order is at least $b+1+uP=D_\ast-(N-u)P$. If $R_{m+u}\ge P$, this is at least $e_u$ by~\eqref{eq:estimate}. If $R_{m+u}<P$, it exceeds $uP\ge R_{m+u}\ge e_u$. Both constructions give strict positivity in the relative interior.
\end{proof}
\sect{Eliminating the auxiliary orders}
\begin{proof}[Necessity in Theorem~\ref{th:main}]
Assume \textup{(ii)}. If $R_m>r_m$ for some index, then $m\ge2$. On any face $H$ of codimension $m$ take the function $f$ from Lemma~\ref{th:bubble}.
In~\eqref{eq:lift} set $F=K,E=H,j=0,n=R_m$ and prescribe the leading term $Y_1^{R_m} f(X)$. The vanishing orders just proved are exactly those in~\eqref{eq:vanishing}. The result satisfies $u\in\cW(K,0)\subseteq\wt(K_q)$ since $\RR\ge\old$ and $S_i\ge s_i$. On $H$ all derivatives of $u$ of order less than $R_m$ vanish, in particular those through order $r_m$. By property \textup{(ii)} of Lemma~\ref{th:correction}, $u$ also satisfies the appropriate homogeneous boundary conditions on all proper subfaces of $H$. Hence $\D_H=0$. Yet for the coordinate $Y_1$ with exterior vertex $P_1$ and a generic point $z\in H$, along $z+t(P_1-z)$ we obtain
\[
 u(z+t(P_1-z))=t^{R_m}(1-t)^{k-R_m}f(z)+O(t^{R_m+1}).
\]
Thus the directional derivative of $u$ of order $R_m$ is $R_m! f(z)>0$. The zero function has identical data $\D_H$ but zero directional derivative, contradicting~\eqref{eq:unique}. Here we use $V=\wt$. If $V$ were merely a subspace of $\wt$, the lifted function $u$ might not belong to $V(K_q)$.

Consequently $\RR=\old$, and the recursion gives $S_m=t_m$ ($m<d$) and $A_m=b_m$. Equation~\eqref{eq:aux} and Lemma~\ref{th:degree} yield all the numerical conditions in the extendability criterion. By~\eqref{eq:trace} we have $\wt(K_q)\subseteq\Vt(K_q)$, while $\tv\ge\ssv$ gives the reverse inclusion. This proves \textup{(iii)}.
\end{proof}
\sectionstart{Simplified criterion, maximality and sharp bounds}\label{sec:rank}
Even when $s_m<t_{m-1}+r_m$, raising the order to $t_m$ may leave the space unchanged. We express regularity by divisibility of differences of adjacent polynomials and identify several cases admitting immediate decisions. The divisibility conditions serve two purposes. They give matrices for dimension calculations and form the basis of the integer criterion in Section~\ref{sec:integer}.

\sect{Divisibility of homogeneous coefficients and dimension calculation}
Take $\widehat K=[0,e_1,\ldots,e_d]$. Homogenize the polynomial on each subcell in barycentric coordinates to degree $k$ and stack all coefficients in one column. We construct a rational matrix $M(\ssv)$ such that the conditions in~\eqref{eq:space} hold precisely when the column lies in the nullspace of $M(\ssv)$. To compare adjacent regions, order even the largest $\ell$ coordinates within each subcell, using the same unknown coefficients for all permutations of that subcell. For two permutations differing by an adjacent transposition of $x,y$, let $P$ be the difference of the corresponding homogeneous polynomials.

\textbf{Interior conditions.} Substitute $x=y+z$ and set the coefficients in $P$ of $z^0,\ldots,z^r$ identically equal to zero. If the permutations describe the same subcell, $P$ vanishes identically and no equations are needed.

\textbf{Conditions on original faces.} Take the vertices indexed by the first $a$ entries of the permutation and let $H$ be the face they span, where $1\le a\le d$. The face $H$ has codimension $h=d+1-a$. The remaining $h$ coordinates vanish on $H$ and are the missing variables. Expand $P$ in their monomials. Consider any coefficient of total missing degree $w\le r_h$. If both $x,y$ are missing, set this coefficient to zero. If both $x,y$ are retained, require divisibility by $(x-y)^{1+\max\{r_h,s_h\}-w}$. If exactly one is missing, only one ordering meets the relative interior of the face and this comparison imposes no condition.

\begin{proposition}[Reference simplex test]\label{th:rank}
The nullspace of the matrix above is isomorphic to $\wt(\widehat K_q)$. Equality of the two local spaces in the extendability criterion is equivalent to
\begin{equation}\label{eq:rank}
 \operatorname{rank} M(\ssv)=\operatorname{rank}M(\tv).
\end{equation}
\end{proposition}
\begin{proof}
Where the coordinate sum is nonzero, homogenization is an invertible change of variables followed by multiplication by a smooth nonvanishing factor. Compensating in one retained coordinate when varying a missing coordinate expresses the transverse derivatives on the affine section in terms of missing-variable derivatives of the homogeneous polynomial, lower derivatives and their tangential derivatives. The inverse change has the same property. Each increase of one in derivative order lowers the required trace regularity by one, so the two descriptions impose equivalent conditions.

Swapping two missing coordinates leaves the ordering of positive coordinates unchanged. Equality of the coefficients for all $w\le r_h$ is exactly single-valuedness of the corresponding derivatives. 

When two retained coordinates are interchanged, the pieces meet within $H$ along $x=y$. Fix a coefficient of degree $w\le r_h$ in the missing variables. Taking $b$ more derivatives along $H$ gives total order $w+b$. The matching condition in the original space requires agreement whenever $w+b\le r_h$. Equation~\eqref{eq:space} also requires agreement whenever $w+b\le s_h$. Thus the coefficient must match through order $\max\{r_h,s_h\}-w$ at the interface, which is equivalent to the stated divisibility. Conversely, all prescribed mixed derivatives can be expressed in terms of these transverse coefficients and their tangential derivatives, so this condition suffices. In particular, if $s_h<r_h$, raising $s_h$ to $r_h$ leaves the space unchanged.

Adjacent transpositions of zero coordinates connect all incident pieces for a given ordering of positive coordinates. The same argument applies to tied positive coordinates. These conditions are therefore necessary and sufficient. The two matrices have the same number of columns and $\Vt\subseteq\wt$, so equal ranks are equivalent to equal nullspaces.
\end{proof}
For example, on the full barycentric subdivision of a tetrahedron take $\old=(1,2,3)$, $k=6$ and $(s_1,s_2)=(0,0)$. Let $u=X_1X_2(X_1-X_2)_+^2$. On the edge $X_3=X_4=0$ put $X_1=(1+t)/2$ and $X_2=(1-t)/2$. The trace is $(1-t^2)t_+^2/4$. Its left and right second derivatives at the midpoint are $0$ and $1/2$, violating the matching condition $r_2=2$. For $w=0$ the test requires a factor $(X_1-X_2)^3$ in the difference of the pieces, which excludes this function.

The matrix depends only on $d,q,k,\old,\ssv$. All coefficient comparisons can use integers. The test requires neither a collection of neighboring simplices of varying shapes nor a precomputed basis of shape functions.

\sect{Strict enlargement upon lowering a trace order}
\begin{lemma}\label{th:detect}
Assume the numerical inequalities in~\eqref{eq:criterion}. For $1\le m<q$ set
\[
 L_\ast=t_{m-1}+r_m,\qquad P=\floor{L_\ast/2}.
\]
If $P\le r_{m+1}$ but $s_m<L_\ast$, then $\Vt(\widehat K_q)\subsetneq\wt(\widehat K_q)$. Consequently $\wt$ is not extendable.
\end{lemma}
\begin{proof}
Choose a face of codimension $m$, denoted by $H$, with $N=d+1-m$ original barycentric coordinates $X_1,\ldots,X_N$ corresponding to its vertices. Set $p_1=L_\ast-1-P$ and $p_i=P$ for $2\le i\le N$. Then $0\le p_1\le P$ and $p_1+p_2=L_\ast-1$. For all $m<i\le d$, the bounds $t_m\ge L_\ast$ and $r_i\ge r_{m+1}\ge P$ imply $r_{i+1}-r_i\ge b_i\ge P$. Thus
\[
 k-1\ge r_{m+1}+(N-1)P\ge NP .
\]
Put $b=k-1-\sum_i p_i\ge0$. On the whole original simplex define
\begin{equation}\label{eq:detector}
 v(X)=\int_0^{\min_i X_i} t^b\prod_{i=1}^{N}(X_i-t)^{p_i}\,\mathrm dt.
\end{equation}
Outside $X$ there are only $m<q$ coordinates. The smallest $X_i$ is therefore among the ordered group of the smallest $q$ coordinates, so~\eqref{eq:detector} is homogeneous of degree $k$ on each subcell. For adjacent pieces with upper limits $X_i,X_l$, the substitution used in~\eqref{eq:positive} shows that the difference is divisible by $(X_i-X_l)^{p_i+p_l+1}$. Since $p_i+p_l+1\ge L_\ast$, we have $v\in C^{L_\ast-1}$.

If none of the $X_i$ vanishes identically on a face, its codimension satisfies $h\le m$ and $r_h,s_h\le L_\ast-1$, giving all required conditions there. If $u\ge1$ of the $X_i$ vanish identically, then $h\le m+u$ and each piece of $v$ vanishes on that face to order at least
\[
 b+1+\sum_{X_i\text{ missing}}p_i\ \ge\ k-(N-u)P\ \ge\ r_{m+u}+1\ge r_h+1.
\]
The last step includes $u=N$, with $r_{d+1}=k-1$. All prescribed traces vanish on these faces, and $v\in\wt(\widehat K_q)$.

Within $H$ choose $X_1=X_2=a>0$ with all remaining $X_i$ greater than $a$. In the difference of the two pieces put $t=X_1+w(X_2-X_1)$. After division by $(X_2-X_1)^{L_\ast}$ the value on the interface is
\[
 \pm a^b\prod_{i=3}^{N}(X_i-a)^{p_i}\int_0^1 w^{p_1}(1-w)^{p_2}\,\mathrm dw\ne0.
\]
Thus $v|_H$ fails to be $C^{L_\ast}$, whereas $t_m=L_\ast$, as required.
\end{proof}

\begin{proof}[Proof of the assertion on the original space in Theorem~\ref{th:max}]
For $q\le1$ all positive-dimensional proper faces are unsubdivided, so $\raw=\starS$. For $q\ge2$ take $s_m=0$ for every $1\le m<d$ to recover $\raw$. If this space were extendable, the numerical conditions would hold by the extendability criterion. In Lemma~\ref{th:detect} take $m=1$. We have $L_\ast=2r$ and $P=r\le r_2$, but $s_1=0<2r$, so the two local spaces differ, contrary to necessity in the extendability criterion. Together with the inclusion and maximality proved after Lemma~\ref{th:jets}, this completes the proof.
\end{proof}
\sect{Necessity in the simplified criterion}\label{sec:directproof}
\begin{proof}[Proof of Theorem~\ref{th:numbers}]
Theorem~\ref{th:dof} gives sufficiency. Suppose the family is extendable and let $m$ be the first index in $1\le m<q$ with $s_m<s_{m-1}+r_m$, if one exists. Write $x=s_{m-1}=t_{m-1}$ and $R=r_m$, so $t_m=x+R$. Theorem~\ref{th:main} and Lemma~\ref{th:detect} give
\[
 R+\min\{R,\floor{x/2}\}\le r_{m+1}<\floor{(x+R)/2}.
\]
If $x\le2R+1$, the left side is $R+\floor{x/2}\ge\floor{(x+R)/2}$, a contradiction. Thus $x\ge2R+2$, so $r_{m+1}\ge2R$ and $x+R\ge2r_{m+1}+2\ge4R+2$. Hence $x\ge3R+2$, excluding $m=1$. Since $m+1\le q$, we have $b_{m+1}=r_{m+1}$ and $r_{m+2}\ge2r_{m+1}$. This proves~\eqref{eq:twice}. Either hypothesis rules out a first violation. It follows that $t_m=s_m$ at every active level, and~\eqref{eq:criterion} supplies the second line of~\eqref{eq:construct}.
\end{proof}
\sect{Sharp bounds with freely chosen trace orders}\label{sec:optimalproof}
\begin{proof}[Proof of Theorem~\ref{th:choice}]
If some $\ssv$ works, then $t_h\ge s_h^\ast$. Decreasing $t_h$ to $s_h^\ast$ preserves the numerical bounds in~\eqref{eq:criterion}. We can now remove the truncation in $b_m$ by induction. Initially $s_0^\ast=r_1\le2r_1$. If $s_{m-1}^\ast\le2r_m$, the bound for $m\le q$ becomes $r_{m+1}\ge r_m+\floor{s_{m-1}^\ast/2}$. For $m<q$ this gives
\[
 2r_{m+1}-s_m^\ast\ge r_m+2\floor{s_{m-1}^\ast/2}-s_{m-1}^\ast
 \ge r_m-1\ge0 .
\]
This proves necessity of~\eqref{eq:choice}. Conversely, take $\ssv=\ssv^\ast$. Both conditions in~\eqref{eq:construct} follow from~\eqref{eq:choice}, so Theorem~\ref{th:dof} applies.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{th:min}]
The right side of~\eqref{eq:choice} is nondecreasing in all preceding orders and strictly increasing in $r_m$. Equality at each step gives~\eqref{eq:min}, with simultaneous attainment by $\ssv^\ast$. A strict increase $r_m>r_m^\ast$ propagates strictly through all later steps up to $k-1>r_{d+1}^\ast$. Thus the minimum degree forces $\old=\old^\ast$.
For these minimal orders and $1\le m<q$, we have $r_{m+1}^\ast\le2r_m^\ast$ and $s_m^\ast\le3r_m^\ast$, with $\ssv^\ast$ computed from $\old^\ast$. Hence
\[
 r_{m+2}^\ast\le2r_m^\ast+\floor{3r_m^\ast/2}<4r_m^\ast .
\]
This excludes successive doublings. Theorem~\ref{th:numbers} now gives the required trace bounds.
\par For any $r_1=r\ge1$, the first $q$ steps of~\eqref{eq:min} give $r_{i+1}^\ast=\rho_{i+1}$ and all later steps double the current order. Starting at $r_1^\ast$, we take $d-1$ steps to reach the vertex order and $d$ to reach $k_{\min}-1$. This gives $2^{d-1-h}\rho_{h+1}$ and $2^{d-q}\rho_{q+1}$, respectively. For the full subdivision, Theorem~\ref{th:choice} gives $r+\sum_{a=1}^{i-1}\rho_a\le2\rho_i$, so $\rho_{i+1}\le2\rho_i$. Hence using fewer subdivision stages cannot lower the vertex order below $\rho_d$.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{th:special}]
For $q\le2$ both extra hypotheses of Theorem~\ref{th:numbers} are vacuous. Substitution of $q=0,1,2$ into~\eqref{eq:increment} and~\eqref{eq:construct} gives the three criteria. For $q=0$ double $r$ a total of $d$ times. For $q=1$ start at $\floor{3r/2}$ and double $d-1$ times. The two degree bounds follow from $k=r_{d+1}+1$.
\end{proof}

\begin{theorem}[Growth of the minimum vertex order for $C^r$ macro-elements on the full barycentric subdivision]\label{th:rho}
In Corollary~\ref{th:min} take $q=d$. For any positive integer $r$, write $\rho_n=\rho_n(r)$ as in~\eqref{eq:rho-rec} and set
\[
 \alpha=1+\frac1{\sqrt2},\qquad \beta=1-\frac1{\sqrt2},\qquad
 B_n=r+\sum_{i=1}^{n}\rho_i,\qquad \varepsilon_n=B_n\bmod 2 .
\]
Here $B_0=r$ and $\varepsilon_n\in\{0,1\}$. Define
\begin{equation}\label{eq:rho-c}
 C_r=\frac r2-\frac14\sum_{j=0}^{\infty}
        \frac{\varepsilon_j}{\alpha^{j+2}},
 \qquad 0<\frac r2-\frac{\sqrt2-1}{2}\le C_r\le\frac r2 .
\end{equation}
As $d\to\infty$, the minimum vertex order and the minimum degree satisfy
\[
 r_d^\ast=\rho_d(r)\sim C_r\alpha^d,\qquad
 k_{\min}=1+\rho_{d+1}(r)\sim C_r\alpha^{d+1}.
\]
Both asymptotic equivalences hold uniformly for $r\ge1$. More precisely, for all $r\ge1$ and $d\ge2$,
\begin{equation}\label{eq:rho-round}
 \left|\rho_d(r)-C_r\alpha^d-\frac r2\beta^d\right|
 \le\frac1{2\sqrt2},\qquad
 \rho_d(r)=\left\lfloor C_r\alpha^d+\frac r2\beta^d+\frac12\right\rfloor .
\end{equation}
For fixed $d$ and $r\to\infty$,
\[
 \rho_d(r)=\frac{\alpha^d+\beta^d}{2}\,r+O_d(1),\qquad
 k_{\min}=\frac{\alpha^{d+1}+\beta^{d+1}}{2}\,r+O_d(1).
\]
\end{theorem}
\begin{proof}
The rounding error in~\eqref{eq:rho-rec} depends only on the parity of $B_{n-1}$. The identities
\[
 \rho_{n+1}=\rho_n+\tfrac12 B_{n-1}-\tfrac12\varepsilon_{n-1},
 \qquad B_n=B_{n-1}+\rho_n
\]
give two decoupled first-order recurrences. Set
\[
 X_n=\rho_n+B_{n-1}/\sqrt2,\qquad Y_n=\rho_n-B_{n-1}/\sqrt2.
\]
Then $X_1=r\alpha$, $Y_1=r\beta$ and
\[
 X_{n+1}=\alpha X_n-\tfrac12\varepsilon_{n-1},\qquad
 Y_{n+1}=\beta Y_n-\tfrac12\varepsilon_{n-1}.
\]
Dividing the first equation by $\alpha^{n+1}$ and summing gives
\[
 \frac{X_n}{\alpha^n}=r-\frac12\sum_{j=0}^{n-2}
                  \frac{\varepsilon_j}{\alpha^{j+2}} .
\]
Since $0\le\varepsilon_j\le1$, the series in~\eqref{eq:rho-c} converges and
$0\le r/2-C_r\le1/(4\alpha(\alpha-1))=(\sqrt2-1)/2$.
Estimating the tail of the first series and expanding the second recurrence gives
\[
 \begin{aligned}
 0\le X_n-2C_r\alpha^n
   &=\frac{\alpha^n}{2}\sum_{j=n-1}^{\infty}
      \frac{\varepsilon_j}{\alpha^{j+2}}
   \le\frac1{2(\alpha-1)}=\frac1{\sqrt2},\\
 0\le r\beta^n-Y_n
   &=\frac12\sum_{j=0}^{n-2}\varepsilon_j\beta^{n-2-j}
   <\frac1{2(1-\beta)}=\frac1{\sqrt2}.
 \end{aligned}
\]
Since $2\rho_n=X_n+Y_n$, the error in~\eqref{eq:rho-round} is half the difference of these two nonnegative quantities. Its absolute value is at most $1/(2\sqrt2)<1/2$, which proves both assertions in~\eqref{eq:rho-round}.

By~\eqref{eq:rho-c}, $C_r\ge\beta r$. Dividing the error estimate by $C_r\alpha^d$ yields
\[
 \left|\frac{\rho_d(r)}{C_r\alpha^d}-1\right|
 \le \frac1{2\beta}\left(\frac\beta\alpha\right)^d
       +\frac{\alpha^{-d}}{2\sqrt2\,\beta r}.
\]
The right-hand side tends to zero uniformly in $r\ge1$. Replacing $d$ by $d+1$ and using $k_{\min}=1+\rho_{d+1}(r)$ gives the asymptotic formula for the degree. For fixed $d$, both estimates in terms of $r$ follow by substituting $C_r=r/2+O(1)$.
\end{proof}

\step{When the second term can be omitted}
For $r=1$, we have $Y_2=\beta^2-1/2<0$ and the recurrence gives $-1/\sqrt2<Y_n<0$ for $n\ge2$. Combining this with the bound for $X_n$ yields
\[
 |\rho_d(1)-C_1\alpha^d|<\frac1{2\sqrt2},\qquad
 \rho_d(1)=\left\lfloor C_1\alpha^d+\frac12\right\rfloor .
\]
For any fixed $r$, equation~\eqref{eq:rho-round} guarantees that rounding $C_r\alpha^d$ alone recovers $\rho_d(r)$ whenever $r\beta^{d-1}<1$. In small dimensions the second term can affect the rounding. For instance, $\rho_2(16)=24$, whereas $C_{16}\alpha^2\le8\alpha^2=12+8\sqrt2<23.5$.

Retaining only the terms $0\le j<M$ in~\eqref{eq:rho-c} gives a truncation error of at most $\alpha^{-M-1}/(4(\alpha-1))$. For $M=80$ the error is less than $6\times10^{-20}$ and we obtain
\[
 C_1=0.3573928914330442\ldots,\quad C_2=0.9667597230889008\ldots,\quad
 C_3=1.3742997545882508\ldots .
\]

\sect{When higher regularity follows automatically}
If $s_m\ge\min(k,t_{m-1}+r_m)$, level $m$ already meets the requirements of $\tv$. Even if this inequality fails, a trace may be polynomial on the whole face. We study two reasons for this, first by restriction from higher-dimensional faces and then by comparing polynomial differences along distinct paths across interfaces.

\begin{proposition}[Polynomial traces inherited from higher-dimensional faces]\label{th:inherit}
Let $1\le h<m<q$. If every prescribed trace in codimension $h$ is a single polynomial and $\floor{h r_m/m}\le r_h$, the same holds for every prescribed trace in codimension $m$.
\end{proposition}
\begin{proof}
Fix a face of codimension $m$, denoted by $H$. Use the missing barycentric coordinates $Y_1,\ldots,Y_m$ as transverse variables and choose $\dim H$ tangential coordinates. For any derivative of total order at most $r_m$, denote the orders of differentiation in $Y_1,\ldots,Y_m$ by $\alpha_1,\ldots,\alpha_m$. The smallest $h$ entries have average no greater than the overall average, so their sum is at most $\floor{h r_m/m}$. Setting those $h$ variables to zero gives a face containing $H$ of codimension $h$, say $F$. Take the corresponding mixed derivative in these $h$ directions and restrict to $F$. Its trace is a single polynomial by hypothesis. All remaining differentiations are tangential to that face. Restriction to $H$ now gives the common trace of all incident pieces by single-valuedness. Thus all prescribed traces at level $m$ are polynomials for every choice of $s_m$.
\end{proof}

\begin{lemma}[Polynomial traces at smoothness order $k-1$]\label{th:cycle}
Suppose $1\le m<q$, $s_m=k-1$ and $k-r_m\ge2$. If $q<d$, all prescribed traces in codimension $m$ are single polynomials. If $q=d$ and the face has dimension at least two, the conclusion also holds provided all prescribed traces in codimension $m+1$ are already single polynomials.
\end{lemma}
\begin{proof}
On a face of codimension $m$ fix a derivative trace of order $j$, where $0\le j\le r_m$. It has degree at most $L=k-j\ge2$ and regularity $C^{L-1}$ within the face. Refine each piece by the full ordering. For an adjacent transposition of $x,y$ the two polynomials differ by $c(x-y)^L$ with constant $c$. Always take the polynomial on the side $x>y$ minus that on the side $x<y$.

Keep $x,y$ adjacent in the permutation. Interchanging $x,y$ and interchanging two other adjacent coordinates can be done in either order. The resulting paths have the same endpoints, so their polynomial differences agree. The two coordinate differences are not proportional because the pairs are disjoint. Their powers of degree $L$ are therefore linearly independent, and $c$ is unchanged. Next move the adjacent pair $x,y$ past a third coordinate $z$. Around the cycle of six permutations of these coordinates, the sum of successive polynomial differences is zero. The three polynomials involved are
\[
 (x-y)^L,\qquad (y-z)^L,\qquad (x-z)^L .
\]
They are independent since with $u=x-y,v=y-z$ only $(u+v)^L$ contains $u^{L-1}v$. Thus the two exchanges of the same pair on the cycle have the same coefficient under our sign convention. These operations can move the pair to any position and permute all remaining coordinates, so $c$ depends only on the pair.

If $q<d$, then $\ell\ge2$. Place $x,y$ in the two largest positions. Their interchange leaves the original subcell unchanged, so $c=0$. If $q=d$, choose another coordinate $z$, place it last and restrict to $z=0$. By hypothesis the two polynomials agree there, and $x-y$ is not identically zero there, so again $c=0$. Hence every two adjacent regions carry the same polynomial.
\end{proof}

\begin{example}[An extendable space in four dimensions violating the recursive lower bound]
Take $d=4,q=3,\old=(1,1,2,4),k=9$ and prescribe $(s_1,s_2)=(8,8)$. Then $t_1=8,t_2=9$. By Lemma~\ref{th:cycle} all prescribed derivative traces on codimension-two faces are polynomials, so the local spaces agree. Also $(b_1,b_2,b_3,b_4)=(0,1,2,4)$ satisfies~\eqref{eq:criterion}. In this example $s_1\le s_2<k$, yet $s_2<s_1+r_2$. Thus for general parameters $s_m\ge s_{m-1}+r_m$ is not necessary for extendability.
\end{example}

\sectionstart{Classification in dimensions two and three}\label{sec:low}
\sect{Subdivision in at most two stages}
For $q\le2$ the extra hypothesis in Theorem~\ref{th:numbers} is empty. This covers all planar cases and every three-dimensional case except full barycentric subdivision. In particular, the planar full barycentric criterion is simply
\[
 s_1\ge2r,\qquad r_2\ge r+\floor{r/2},\qquad
 k\ge r_2+\min\{r_2,\floor{s_1/2}\}+1.
\]
For example, when $r=1$ take $r_2=1,s_1=2$. The least degree is $3$ and only first-order matching is needed at vertices. In three dimensions this vertex condition fails even on the full subdivision, as Example~\ref{ex:vertex} shows.

\sect{Full barycentric subdivision in three dimensions}
Write $a=r_1,\ b=r_2,\ c=r_3,\ x=s_1,\ y=s_2$. The first three parameters specify matching orders on triangles, edges and vertices, respectively. The trace orders on triangles and edges are $x$ and $y$, respectively. They may be chosen independently, without assuming $x\le y$.
\begin{theorem}\label{th:dimthree}
Let $d=q=3$. The space in~\eqref{eq:space} is extendable if and only if
\begin{equation}\label{eq:three}
 \begin{gathered}
 x\ge2a,\qquad b\ge a+\floor{a/2},\qquad
 c\ge b+\min\{b,\floor{x/2}\},\\
 k\ge c+\min\{c,\floor{\max(y,x+b)/2}\}+1,\\
 {\quad y\ge\min(k,x+b)\quad\text{or}\quad
             (x\ge k\ \text{and}\ b\le2a+1).\quad}
 \end{gathered}
\end{equation}
\end{theorem}
\begin{proof}
Taking $m=1$ in Lemma~\ref{th:detect} shows that extendability requires $x\ge2a$. The remaining numerical bounds are those of~\eqref{eq:criterion}. We check equality of the local spaces under these inequalities. Now $t_1=x$ and $t_2=\max(y,x+b)$.

If $y\ge\min(k,x+b)$, then either $y\ge x+b$, giving $t_2=y$, or $y\ge k$, in which case all prescribed edge traces are polynomials. In either case the local spaces agree. Suppose henceforth that $y<\min(k,x+b)$.

\textbf{Case 1. $x<k$.} If $\floor{(x+b)/2}\le c$, Lemma~\ref{th:detect} gives $\Vt(\widehat K_q)\subsetneq\wt(\widehat K_q)$ directly. Otherwise $x+b\ge2c+2$ and hence $x>c$. Put $p=\min(k,x+b)$ and denote by $X_1,X_2$ the coordinates of the two endpoints of an edge. Take
\[
 v=(X_1-X_2)_+^p,\qquad w_+=\max(w,0).
\]
The full barycentric subdivision makes this function piecewise polynomial. Since $p>x$ and $p>y$ it has the regularity required by~\eqref{eq:space}, including matching through order $c$ at vertices. At the midpoint of this edge, however, the restriction of $v$ to the edge is not $C^p$ and fails the requirement of $t_2$.

\textbf{Case 2. $x\ge k$.} On the same edge write $Y_1,Y_2$ for the missing coordinates. Every prescribed trace on each triangle is already a polynomial. Use $X_1,Y_1,Y_2$ as affine coordinates, with $X_2=1-X_1-Y_1-Y_2$ determining the last coordinate. If $b\le2a+1$, apply Proposition~\ref{th:inherit} with $h=1,m=2$. Explicitly, every pair satisfying $i+j\le b$ has $i\le a$ or $j\le a$. If $i\le a$, first restrict to $Y_1=0$ the derivative $\partial_{Y_1}^i$, obtaining a polynomial. Differentiate within that triangle a further $j$ times and restrict to the edge. In the other case interchange the two coordinates. Since the pieces agree on the edge through order $b$, the result is the common derivative of all incident pieces. All edge traces through order $b$ are thus polynomials, independently of $y$.

If $b\ge2a+2$, then since $x\ge k$ the degree bound in~\eqref{eq:criterion} forces $k\ge2c+1$. Indeed, if $k\le2c$ then $\min(c,\floor{t_2/2})\ge\floor{k/2}$, so $k\ge c+\floor{k/2}+1$ or equivalently $\ce{k/2}\ge c+1$, a contradiction. Set $n=2a+2\le b$ and take
\[
 v=Y_1^{a+1}Y_2^{a+1}(X_1-X_2)_+^{k-n}.
\]
Since $k-n\ge c+1$, this function is globally $C^c$. On the two triangles $Y_i=0$ all traces through order $a$ vanish. On the other two triangles $X_i=0$ each prescribed trace comes from one polynomial branch and extends by continuity to the closed triangle. Every edge except the chosen one lies in a face $X_i=0$, so its traces through order $b$ are polynomials. On the chosen edge the mixed transverse derivative of order $n$ is a nonzero constant times $(X_1-X_2)_+^{k-n}$, which is not $C^{k-n}$. A trace of order $j$ vanishes for $j<n$ and for $n\le j\le b$ is at least $C^{k-j-1}$. Since $y<k$, these traces satisfy the conditions given by $y$. Since $t_2\ge k$, the indicated derivative of order $n$ fails the condition given by $t_2$. The local spaces therefore differ, completing the proof.
\end{proof}

\sect{Trace orders for quartic and quintic macro-elements}
\begin{corollary}\label{th:quartic}
On the full barycentric subdivision in three dimensions fix $\old=(1,1,2)$. The least extendable degree is $4$, and at that degree the only admissible trace orders on triangles and edges are $(s_1,s_2)=(2,3)$. For $k\ge5$ the necessary and sufficient conditions are
\[
 x\ge2,\qquad \bigl[x\ge k\quad\text{or}\quad y\ge\min(k,x+1)\bigr].
\]

\end{corollary}
\begin{proof}
Corollary~\ref{th:min} gives $k\ge4$. For $k=4$ the degree condition in~\eqref{eq:three} yields $\max(y,x+1)\le3$. Together with $x\ge2$ this gives $x=2$. The last line requires $y\ge3$, so $y=3$. These parameters do satisfy all conditions. For $k\ge5$, since $c=2$ the degree bound holds automatically and $b=1\le2a+1$. Substitution into~\eqref{eq:three} proves the claim.
\end{proof}

For $k=5$ the choices $(2,3),(2,4),(3,4)$ yield three spaces of different dimensions. The choices $(5,1)$ and $(5,5)$ give the same space, since the polynomial traces on the triangles determine all prescribed derivatives on the edges. By Lemma~\ref{th:cycle}, $(4,5)$ also gives this space. Table~\ref{tab:rank} compares the dimensions.

\sect{Two local counterexamples}
\begin{example}[First-order matching at vertices]\label{ex:vertex}
Let $k\ge2$ and $\old=(1,1,1)$. Index the eight cells $[0,\pm e_1,\pm e_2,\pm e_3]$ by signs. On $(+,-,+)$ prescribe $xy$ and on $(-,+,-)$ prescribe zero. The two cells meet only at the origin, where the first-order data agree. Any extendable candidate in Theorem~\ref{th:max} contains $\PP_k$ and must therefore extend both pieces simultaneously. By~\eqref{eq:trace} the function on $(+,+,+)$ restricted to the $xy$ coordinate plane is at least $C^2$. Along the $x$-axis we have $\partial_y u=x$, and along the $y$-axis we have $\partial_x u=0$. Differentiating along the respective axes at the origin forces the same mixed second derivative to equal both $1$ and $0$. Thus even reducing the local space cannot lower the vertex requirement to $C^1$ under these assembly assumptions.
\end{example}

\begin{example}[Failure of extension under original-face matching alone]\label{ex:wall}
Take $\old=(1,1,2),k=4$. On $[0,e_1,e_2,e_3]$ prescribe $u=(x-y)_+^2(x+y)$. It is piecewise of degree at most three, globally $C^1$, and vanishes to order at least three at both original vertices on $x=y$, so it belongs to $\raw(K_q)$. For the lower cell replace $e_3$ by $(1/2,0,-1)$. The barycentric coordinates corresponding to $e_1,e_2$ are now $x+z/2,y$. Near $(1/4,1/4,0)$ on the common face, the two lower pieces must differ by $(x-y+z/2)^2 B$. Matching the value and $\partial_z$ gives
\[
 B|_{z=0}=x+y,\qquad 0=(x-y)(x+y)+(x-y)^2\partial_z B|_{z=0}.
\]
Cancel $x-y$ and set $x=y=1/4$ to obtain a contradiction.
Only first-order conditions on the common face entered this argument. The second-order conditions at its vertices were unnecessary. The example also illustrates the change of interface slope in~\eqref{eq:moving}. Figure~\ref{fig:wall} shows both interfaces in a transverse section.
\end{example}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[paper drawing]
\begin{scope}[x=4cm,y=3.16cm]
 \node[stage] at (.53,1.24) {Shared facet $z=0$};
 \coordinate (O) at (0,0); \coordinate (A) at (1,0); \coordinate (B) at (0,1);
 \coordinate (M) at (.5,.5); \coordinate (G) at (1/3,1/3);
 \fill[blue!6] (O)--(B)--(M)--cycle;
 \fill[teal!13] (O)--(A)--(M)--cycle;
 \draw[faint rule] (A)--(G)--(B) (.5,0)--(G)--(0,.5);
 \draw[blue,line width=.8pt] (O)--(A)--(B)--cycle;
 \draw[main curve] (O)--(M);
 \draw[alt curve] (.5,0)--(0,.5);
 \fill[ink] (.25,.25) circle[radius=2.25pt];
 \node[left=2pt,inner sep=1pt] at (.237,.234) {$P$};
 \node[below left] at (O) {$0$};
 \node[below] at (A) {$e_1$};
 \node[left] at (B) {$e_2$};
 \node[above right,teal] at (.5,.5) {$x=y$};
 \node[anchor=west,copper] at (.817,.42) {$x+y=\tfrac12$};
 \draw[copper,thin] (.82,.42)--(.744,.42)--(.392,.108);
\end{scope}
\begin{scope}[shift={(9.17,1.58)}]
 \node[stage] at (0,2.34) {Section $x+y=\tfrac12$ through $P$};
 \fill[blue!6] (-2.55,-1.58) rectangle (2.55,1.58);
 \fill[teal!12] (0,1.58)--(2.55,1.58)--(2.55,-1.58)--(.79,-1.58)--(0,0)--cycle;
 \draw[faint rule] (-2.55,-1.58) rectangle (2.55,1.58);
 \draw[muted,line width=.82pt,-{Stealth[length=4pt]}] (-2.55,0)--(2.9,0) node[right] {$\xi$};
 \draw[fine guide] (0,0)--(0,-1.58);
 \draw[main curve] (0,1.58)--(0,0)--(.79,-1.58);
 \draw[muted,thin,-{Stealth[length=4pt]}] (0,1.58)--(0,1.93) node[right] {$z$};
 \fill[ink] (0,0) circle[radius=2.25pt];
 \node[above left=1pt] at (0,0) {$P$};
 \node[teal] at (1.15,.82) {$\xi=0$};
 \node[teal] at (1.58,-.86) {$\xi+z/2=0$};
 \node at (-1.36,.81) {Upper cell};
 \node at (-1.36,-.81) {Lower cell};
\end{scope}
\end{tikzpicture}
\caption{Two interfaces with the same trace on a shared facet. The dashed line on the left marks the section through $P=(1/4,1/4,0)$. On the right, near $P$, set $\xi=x-y$. The two interfaces meet at $P$ in different directions. Differentiating the lower factor $(\xi+z/2)^2$ with respect to $z$ leaves the linear term $\xi$ on the shared facet.}\label{fig:wall}
\end{figure}
\sectionstart{Integer test for strict inclusion of the local spaces}\label{sec:integer}
Theorem~\ref{th:main} reduces extendability to numerical bounds and equality of local spaces. We now express the second condition by integer inequalities as well. The proof uses the divisibility conditions on homogeneous pieces from Section~\ref{sec:rank} without assembling a matrix.

\sect{Testing a given set of parameters}\label{sec:algorithm}
Compute $\tv$ and $b_m$ from~\eqref{eq:tb}. If $r_{m+1}<r_m+b_m$ for some $m$, the family is not extendable. Assume henceforth that all these numerical bounds hold. Check only indices $1\le m<q$ with $s_m<\min(k,t_m)$. All other levels are unrefined or already meet the required conditions.

To distribute an integer $J\ge0$ as evenly as possible among $n\ge1$ variables, write $J=an+b$, $0\le b<n$. Assign $a$ to $n-b$ entries and $a+1$ to the other $b$. The sum of the $h$ smallest entries is
\begin{equation}\label{eq:balance}
 \sigma_h(n,J)=ha+\max(0,h+b-n),\qquad 0\le h\le n .
\end{equation}
Among nonnegative integer vectors of sum $J$, this distribution simultaneously maximizes the sum of the $h$ smallest entries for every $h$. Indeed, transfer one unit from a larger entry to a smaller one whenever they differ by at least two. A subset sum that decreases includes only the larger of the two. Replacing it by the smaller one gave an even smaller sum before the transfer. Thus the least sum cannot decrease. Each transfer strictly decreases the sum of squares, so the process ends at the stated distribution. Also $\sigma_h(n,J)$ is nondecreasing in $J$.

Fix an index $m$ to be tested. Write $N=d+1-m$ for the number of barycentric coordinates on that face. For $0\le j\le r_m$, set $r_0=0$, $s_0=r$ and compute
\begin{equation}\label{eq:orderp}
 \begin{aligned}
  \eta_h&=\sigma_h(m,j) \quad (0\le h\le m),\\
  p&=1+\max_{\substack{0\le h\le m\\ \eta_h\le r_h}}(s_h-\eta_h),
  \qquad P=\floor{p/2}.
 \end{aligned}
\end{equation}
Here $\eta_h$ denotes only a partial sum of transverse orders. Both $h=0$ and $h=m$ enter the maximum, so $p\ge r+1\ge2$ and $p\ge s_m-j+1$. The bound $p$ on the multiplicity of the interface factor uses only trace regularity and the interior $C^r$ condition. Proposition~\ref{th:rank} also requires matching of derivatives of total order at most $r_h$. The first bound alone suffices for necessity. For sufficiency we either apply Lemma~\ref{th:detect} or raise the exponent to at least $r_m+1$ in the construction and check the vanishing orders on lower-dimensional faces separately. Thus the integer test can use~\eqref{eq:orderp} directly.

\begin{theorem}[Integer test for equality of local spaces]\label{th:integer}
Under the first line of~\eqref{eq:criterion}, the inclusion $\Vt(\widehat K_q)\subsetneq\wt(\widehat K_q)$ is strict if and only if some $m,j$ as above and an integer $0\le u\le q-m-1$ satisfy
\begin{equation}\label{eq:integer}
 \begin{aligned}
 j+p&\le\min(k,t_m),\\
 D_u&:=k-j-p-(N-u-2)P\ge0,\\
 \sigma_v(u,D_u)&\ge r_{m+v}+1-j\qquad (1\le v\le u).
 \end{aligned}
\end{equation}
For $u=0$ the last line is empty and $\sigma_v(0,D_0)$ is never evaluated. If no such triple $(m,j,u)$ exists, the spaces agree and $\wt$ is extendable.
\end{theorem}

The first inequality allows a jump whose order falls short of the requirement at $t_m$. The second reserves degree $j$ for the transverse term, $p$ for the interface and $P$ for each of another $N-u-2$ variables. The third asks whether the remaining degree suffices for homogeneous data on lower-dimensional faces. At $m=q-1$ only $u=0$ is possible. At most $\sum_{m=1}^{q-1}(r_m+1)(q-m)$ triples are tested, each with $O(d)$ integer operations.

Lemma~\ref{th:detect} gives a shortcut. If $\floor{t_m/2}\le r_{m+1}$ for any of the indices $m$ selected above, the spaces already differ and the test stops. Only the remaining indices need the full test~\eqref{eq:integer}.

\begin{example}[Choosing $u$ in dimension four]\label{ex:integer}
Take $d=4,q=3,\old=(1,1,2,4),k=9$. Compare $(s_1,s_2)=(5,5)$ and $(6,5)$. Both have $(b_1,b_2,b_3,b_4)=(0,1,2,4)$. Only $m=2$ needs testing, with $N=3$, $u=0$ and $j=0,1$.
\[
 \begin{array}{cccccc}
 (s_1,s_2)&t_2&j&p&j+p&D_0\\ \hline
 (5,5)&6&0&6&6&0\\
 (5,5)&6&1&6&7&-1\\
 (6,5)&7&0&7&7&-1\\
 (6,5)&7&1&7&8&-2
 \end{array}
\]
The first row satisfies~\eqref{eq:integer}, so the first family is not extendable. For the second family $D_0$ is negative in both rows, so it is extendable. A direct matrix comparison starts with $60\binom{13}{4}=42900$ piecewise coefficients per space. The integer test takes only two rows per case.

For these parameters the number of subdivision levels forces $u=0$. To see why the test needs larger values in general, keep $\old$ and take $q=4,k=11$ and $(s_1,s_2,s_3)=(7,7,11)$. Again only $m=2$ needs checking. Now $t_2=8$ and both $j=0,1$ give $p=8$, so only $j=0$ passes the first inequality. For $u=0$ we obtain $D_0=-1$. For $u=1$ we have $D_1=3$ and $\sigma_1(1,3)=3=r_3+1$. Thus the spaces differ. A test confined to $u=0$ would miss this case.
\end{example}

\sect{Two algebraic facts about adjacent exchanges}
Refine each subcell by ordering the barycentric coordinates from largest to smallest. All ordering regions within a subcell carry the same polynomial. For a specified pair $x,y$ take the polynomial on the side $x>y$ minus the one on $x<y$.

\begin{lemma}[Sparse homogeneous polynomials]\label{th:sparse}
A nonzero homogeneous binary form divisible by $(v-w)^L$ has at least $L+1$ nonzero monomials. Its coefficients may be polynomials in other variables. In particular, if
\[
 (v-w)^L B(v,w)\in(v^L,w^L),
\]
then $B(v,v)$ is divisible by $v^{\floor{L/2}}$. Here $(v^L,w^L)$ consists of all sums $v^L A_1+w^L A_2$.
\end{lemma}
\begin{proof}
Set $w=1$. If there were only $a\le L$ nonzero terms with exponents $i_1,\ldots,i_a$, apply $(v\partial_v)^h$ for $0\le h<a$ and evaluate at $v=1$. The homogeneous system has entries $i_b^h$ and a nonzero Vandermonde determinant, a contradiction. For the second claim, take the component of $B$ homogeneous of degree $c<\floor{L/2}$ in $v,w$. After multiplication by $(v-w)^L$, each monomial has exponent at least $L$ in $v$ or $w$. There are at most $2(c+1)\le L$ such monomials. By the first claim this component vanishes.
\end{proof}

Let $f$ be piecewise homogeneous in $N$ variables, with every adjacent difference divisible by the $L$th power of the corresponding coordinate difference. For adjacent $x,y$ in an ordering define
\begin{equation}\label{eq:wallcoefficient}
 C_{xy}=\left.\frac{f_{x>y}-f_{x<y}}{(x-y)^L}\right|_{y=x}.
\end{equation}
The relative order of the other coordinates and their positions before or after the pair are fixed in this definition.

\begin{lemma}[Moving a coordinate pair]\label{th:move}
Exchanging two adjacent variables $z,w$ on the same side of $x,y$ changes $C_{xy}$ by a multiple of $(z-w)^L$. Moving the adjacent pair $x,y$ together past a neighboring variable $z$ changes $C_{xy}$ by a multiple of $(z-x)^{\floor{L/2}}$.
\end{lemma}
\begin{proof}
For the first exchange perform the swap on both sides of $x=y$. The difference of the numerators is divisible by $(z-w)^L$. This factor is coprime to $x-y$ and survives division and substitution of $y=x$. For the second move compare the orderings $zxy$ and $xyz$, and also $zyx$ and $yxz$. Each path exchanges only $z$ with $x$ and $z$ with $y$. The difference of the two numerators belongs to $((z-x)^L,(z-y)^L)$ and has the form $(x-y)^L B$. Apply Lemma~\ref{th:sparse} with $v=z-x,w=z-y$, keeping $x$ and all remaining variables as parameters.
\end{proof}

\sect{From a strict inclusion to the integer inequalities}
\begin{proof}[Necessity in Theorem~\ref{th:integer}]
\step{Choose a failing face of largest codimension}
Take $f\in\wt(\widehat K_q)\setminus\Vt(\widehat K_q)$. Among the faces failing the $\tv$ conditions choose one of largest codimension, say $H$ with $\cod H=m$. Then $s_m<\min(k,t_m)$ and every proper subface of $H$ meets the $\tv$ conditions. In homogeneous coordinates write $Y_1,\ldots,Y_m$ for the variables zero on $H$ and $X$ for the remaining $N$ variables. Append any ordering of $Y$ to each ordering of $X$ and take the coefficient $g(X)$ of $Y^\alpha$ in the incident piece. For $j=\lvert\alpha\rvert\le r_m$, the coefficient conditions of Proposition~\ref{th:rank} make it independent of the appended order of $Y$.

Failure on $H$ allows us to choose $\alpha$ so that some adjacent difference is not divisible by the corresponding coordinate difference to power $t_m-j+1$. Fix this $\alpha$. Let $L$ be the minimum multiplicity of the corresponding linear factor among all nonzero adjacent differences of $g$. Since $g$ is homogeneous of degree $k-j$, we have $j+L\le\min(k,t_m)$.

For $0\le h\le m$ let $c_h$ be the sum of the $h$ smallest entries of $\alpha$. If $\eta_h\le r_h$, then $c_h\le \eta_h\le r_h$. Setting the corresponding $h$ variables in $Y$ to zero gives a face containing $H$. Order these variables last among the $Y$ variables. First extract the transverse coefficient of order $c_h$ on that face and then the coefficient in the remaining $Y$ variables. The linear factor obtained in the first step is independent of $Y$ and survives the second. By~\eqref{eq:space} and the interior $C^r$ condition,
\[
 L\ge 1+s_h-c_h\ge 1+s_h-\eta_h,\qquad L\ge p .
\]

\step{Identify the variables that must contribute degree}
Choose a pair $x,y$ for which~\eqref{eq:wallcoefficient} is nonzero for $g$. Among the adjacent positions of this pair with nonzero $C_{xy}$, choose one preceded by the fewest variables. Denote the preceding set by $A$ and the following set by $B$. Put $P'=\floor{L/2}$. Swaps within the largest $\ell$ coordinates do not change the subcell, so
\[
 \lvert A\rvert\ge\ell-1,\qquad \lvert B\rvert\le N-\ell-1=q-m-1.
\]
Fix these two sets and allow all permutations within each. Write each $C_{xy}$ in the variables $x$, $z-x$ for $z\in A$, and $z$ for $z\in B$. If $z$ immediately precedes the pair, moving the pair ahead of $z$ gives zero coefficient. Lemma~\ref{th:move} implies that the original $C_{xy}$ is divisible by $(z-x)^{P'}$. This holds in each internal ordering, including those with $C_{xy}=0$.

Choose a nonzero monomial minimizing the sum of squared exponents over all these polynomials. Suppose two neighboring variables in the same set have exponents $a,b$ with $a\le b$ and $a<P'$. Swapping their positions preserves this monomial and its coefficient. To see this, fix all other exponents in the difference of the two polynomials. The two remaining variables have total degree $a+b$. An exponent strictly between $a$ and $b$ for the first variable would decrease the sum of squares, so such a term occurs in neither polynomial. At most $2(a+1)\le L$ monomials remain. By Lemma~\ref{th:move} the binary difference is divisible by the $L$th power of the difference of the two variables. In $A$ this linear form is unchanged by translating both variables by $x$. Lemma~\ref{th:sparse} gives zero binary difference. Thus the selected coefficient is unchanged. Only the order is swapped, with exponents attached to the named variables throughout.

Thus every exponent in $A$ is at least $P'$. Otherwise we could move a smaller exponent to the position immediately preceding the pair, contradicting divisibility. Let $u$ be the number of exponents below $P'$ in $B$, and collect them in $\gamma$. For any $1\le v\le u$, any $v$ of these variables can be moved to the last $v$ positions while preserving the selected coefficient.

\step{Use the conditions on lower-dimensional faces}
Let the last $v$ exponents sum to $e$. If $j+e\le r_{m+v}$, the $\tv$ condition already holds on the corresponding face of codimension $m+v$. Since
\[
 t_{m+v}\ge t_m+r_{m+v},\qquad
 t_{m+v}-(j+e)+1\ge t_m+1>L ,
\]
extracting these powers leaves a difference divisible by $(x-y)^{L+1}$. This extraction commutes with the division and substitution in~\eqref{eq:wallcoefficient} and the translations in $A$. The selected coefficient would vanish, a contradiction. Thus any $v$ entries of $\gamma$ sum to at least $r_{m+v}+1-j$. Counting degrees in $C_{xy}$ gives
\[
 k-j-L\ge(N-2-u)P'+\lvert\gamma\rvert .
\]
Since $L\ge p$ and $P'\ge P$, we obtain $D_u\ge\lvert\gamma\rvert$. Maximality and monotonicity in~\eqref{eq:balance} give the last line of~\eqref{eq:integer}.
\end{proof}

\sect{Constructing a function that distinguishes the spaces}
\begin{proof}[Sufficiency in Theorem~\ref{th:integer}]
Suppose~\eqref{eq:integer} holds. If $\floor{t_m/2}\le r_{m+1}$, then $s_m<t_m=t_{m-1}+r_m$ and Lemma~\ref{th:detect} applies. Assume henceforth that $\floor{t_m/2}>r_{m+1}$. We first record
\begin{equation}\label{eq:largesteps}
 r_{i+1}-r_i\ge r_m\quad(m\le i\le d),\qquad
 r_{i+1}-r_i\ge\min(r_i,P)\quad(m<i\le d).
\end{equation}
If $t_{m-1}<2r_m$, we would have $2r_{m+1}\ge 2r_m+2\floor{t_{m-1}/2}\ge t_m$, a contradiction. Hence $b_m=r_m$. The sequence $b_i$ is nondecreasing by~\eqref{eq:tb}. The second estimate follows from $2P\le p\le t_m$.
For the witness we may also assume $p\ge r_m+1$, ensuring the required derivative matching on the target face and its superfaces. If $p$ is smaller, raise it to $r_m+1$ only in the construction below and recompute $P$. Then $j+p\le2r_m+1\le t_m$ and $P\le r_m$. The first bound in~\eqref{eq:largesteps} gives
\[
 k\ge (d-m+2)r_m+1\ge j+p+(d-m-1)P .
\]
Thus $u=0$ works, the higher power retains every required divisibility, and the second bound in~\eqref{eq:largesteps} still holds.
\step{Allocate the exponents}
Fix $m,j$ and choose the smallest feasible $u$ in~\eqref{eq:integer}. Distribute $j$ evenly over $m$ variables $Y$ to obtain $\alpha$. For $u>0$ distribute $D_u$ evenly over $u$ variables $Z$ to obtain $\gamma$. For $u=0$ take $\gamma$ empty with $\lvert\gamma\rvert=0$. Every entry of a nonempty $\gamma$ is below $P$. Indeed, removing an entry at least $P$ leaves a total at most $D_u-P=D_{u-1}$ and preserves all applicable subset bounds. By~\eqref{eq:balance}, $u-1$ would be feasible, contradicting minimality.

Denote the remaining $n=N-u\ge\ell+1$ barycentric coordinates by $W_1,\ldots,W_n$. Set $c_1=p-1-P$, $c_i=P$ for $2\le i\le n$, and $\beta=D_u-\lvert\gamma\rvert$. On the whole simplex define
\begin{equation}\label{eq:explicitwitness}
 V=Y^\alpha Z^\gamma
 \int_0^{\min_i W_i} t^\beta\prod_{i=1}^{n}(W_i-t)^{c_i}\,\mathrm dt .
\end{equation}
The minimum among the $W_i$ is fixed on each subcell. The total degree is $j+\lvert\gamma\rvert+\beta+p+(n-2)P=k$. When the upper limit switches, the difference contains the coordinate difference to power $c_i+c_l+1\ge p$. Thus $V\in C^{p-1}\subseteq C^r$.

\step{Check every prescribed face trace}
First suppose no $W$ variable is missing. If only $h$ of the $Y$ variables are missing, their exponents sum to some $a\ge \eta_h$. If $a>r_h$, the prescribed traces vanish. If $a\le r_h$, then $p-1\ge s_h-\eta_h\ge s_h-a$. The only possibly nonzero coefficient in the missing variables has order $a$, so it meets the required condition.

If $v\ge1$ variables in $Z$ are missing, their exponents sum to at least $r_{m+v}+1-j$. When all $Y$ variables are missing, add $j$ to get vanishing of order $r_{m+v}+1$. If some $Y$ remains, the actual codimension is $h<m+v$. By~\eqref{eq:largesteps}, $r_{m+v}-r_h\ge r_m\ge j$, so the order is at least $r_h+1$ as well.

Finally suppose $w\ge1$ variables in $W$ and $v$ in $Z$ are missing. Put $h'=m+v+w\le d+1$, let $h\le h'$ be the actual codimension and let $a'$ sum the exponents of the retained $Y$ variables. On each incident piece the upper limit is a missing coordinate. Scale the integration variable by this upper limit. Each missing $W_i-t$ contributes $c_i$ orders and the differential contributes one. Thus the vanishing order is at least $1+\sum_{W_i\text{ missing}}c_i\ge wP$. This suffices if $r_{h'}<P$. Otherwise sum~\eqref{eq:largesteps} over $i\ge h'$ to get
\[
 k\ge r_{h'}+1+(d+1-h')P .
\]
For $h'=d+1$ this is the convention $r_{d+1}=k-1$. Exactly $d+1-h'$ variables among $W,Z$ are retained, each with exponent at most $P$. Homogeneity therefore gives vanishing order at least
\[
 k-(d+1-h')P-a'\ge r_{h'}+1-a'\ge r_h+1.
\]
For the last step use $a'=0$ if $h=h'$, and $r_{h'}-r_h\ge r_m\ge a'$ otherwise. The estimates hold on each incident piece. At intersections of faces include all zero coordinates among the missing variables. Hence $V\in\wt(\widehat K_q)$.

\step{Identify the failed order}
Extract the coefficient of $Y^\alpha$ on $Y=0$. Take $W_1=W_2=a>0$ with all remaining $W_i>a$ and all $Z$ positive. By the substitution in Lemma~\ref{th:detect}, the difference of the two coefficients divided by $(W_1-W_2)^p$ has interface value
\[
 \pm Z^\gamma a^\beta\prod_{i=3}^{n}(W_i-a)^{c_i}
       \int_0^1 z^{c_1}(1-z)^{c_2}\,\mathrm dz\ne0 .
\]
The multiplicity is exactly $p$. Since $j+p\le t_m$, the coefficient fails to be $C^{t_m-j}$, so $V\notin\Vt(\widehat K_q)$.
\end{proof}
\sectionstart{Proofs of the interval criteria}\label{sec:intervalproof}
\sect{Upper bounds from matching}
Expanding the recurrence in~\eqref{eq:tb} gives
\begin{equation}\label{eq:expanded}
 t_m=\max_{0\le i\le m}\left(s_i+\sum_{p=i+1}^{m}r_p\right),\qquad 0\le m<d .
\end{equation}
Given $k,\old$, the following equivalent formulation bounds the admissible trace vector $\ssv$. For example, if $q=d$ and $k<2r_d+1$, independence of the endpoint data on an edge requires $t_{d-1}\le2k-2r_d-1$. This restriction propagates to all higher-dimensional faces.

\begin{proposition}[Upper bounds at fixed degree]\label{th:envelope}
Put $\Delta_m=r_{m+1}-r_m$ and, for $0\le j<q$, define
\begin{equation}\label{eq:upper}
 U_j=\min_{\substack{j<m\le q\\ \Delta_m<r_m}}
 \left(2\Delta_m+1-\sum_{i=j+1}^{m-1}r_i\right),
 \qquad \min\varnothing=+\infty .
\end{equation}
Then the first line of~\eqref{eq:criterion} is equivalent to
\[
 \Delta_m\ge r_m\quad(q<m\le d),\qquad
 s_j\le U_j\quad(0\le j<q).
\]
These upper bounds are equivalently given by~\eqref{eq:backward}.
\end{proposition}
\begin{proof}
For $m\le q$ and $\Delta_m\ge r_m$ the corresponding condition is automatic. If $\Delta_m<r_m$, it is equivalent to $t_{m-1}\le2\Delta_m+1$. Substituting~\eqref{eq:expanded}, solving for each $s_j$ and taking the minimum over all its upper bounds gives~\eqref{eq:upper}. The condition for $m>q$ follows from $b_m=r_m$.
For $s_{m-1}$ in~\eqref{eq:upper}, separate the term indexed by $m$ from the terms indexed above $m$. The latter have minimum $U_m-r_m$, giving the backward recurrence.
\end{proof}
\sect{Reducing the subset bounds to two endpoints}
Assume the numerical bounds in~\eqref{eq:criterion}. Fix $1\le m<q$ and $0\le j\le r_m$, with $p,P,D_u$ as in~\eqref{eq:orderp} and~\eqref{eq:integer}. Suppose $j+p\le t_m$. If $D_0\ge0$, the choice $u=0$ already works. It remains to consider $D_0<0$.
\begin{lemma}[Reduction of the subset bounds]\label{th:endpoints}
Suppose $D_0<0$. For $1\le u<q-m$, the last two lines of~\eqref{eq:integer} are equivalent to
\begin{equation}\label{eq:shortendpoint}
 D_u\ge
 \begin{cases}
 r_{m+u}+1-j,& j\ge1,\\
 \max\{r_{m+u}+1,\ u(r_{m+1}+1)\},&j=0.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Put $a_v'=r_{m+v}+1-j$. Necessity follows from $v=u$ and, when $j=0$, from $v=1$. Conversely, assume~\eqref{eq:shortendpoint}. For any positive integer $a$ and $1\le v\le u$, we have
\begin{equation}\label{eq:inversesigma}
 \sigma_v(u,D)\ge a\quad\Longleftrightarrow\quad
 D\ge a+(u-v)\ce{a/v}\qquad(D\ge0).
\end{equation}
If the smallest $v$ entries sum to at least $a$, all remaining entries are at least $\ce{a/v}$. Conversely, distribute $a$ evenly over $v$ entries and give each remaining entry $\ce{a/v}$. This is a balanced distribution attaining the bound. Monotonicity of $\sigma_v$ proves the assertion.
\par Since $2P\le p\le t_m$, the numerical conditions give $r_{i+1}-r_i\ge\min(r_i,P)$ for $i>m$. Therefore
\[
 uP>D_u\ge a_u'\ge a_v'+(u-v)\min(r_{m+v},P).
\]
If $a_v'>vP$, then $r_{m+v}\ge vP+j\ge P$, a contradiction. Thus $\ce{a_v'/v}\le P$. For $j\ge1$ or $v\ge2$ we also have $\ce{a_v'/v}\le r_{m+v}$. Substitution in~\eqref{eq:inversesigma} gives all these subset bounds. The remaining case $j=0,v=1$ is included explicitly in~\eqref{eq:shortendpoint}.
\end{proof}
\sect{Successive trace orders at a fixed degree}
\begin{proof}[Proof of Theorem~\ref{th:intervals}]
\step{Separate the matching and degree bounds}Proposition~\ref{th:envelope} requires $r_{m+1}\ge2r_m$ for $q<m\le d$. With these bounds in force, we show that $r_1\le U_0$ is equivalent to the first line of~\eqref{eq:intervals}. For $q=0$ both conditions are vacuous. For $q\ge1$, if the first line holds, take $\ssv=\ssv^\ast$. Theorem~\ref{th:choice} and Proposition~\ref{th:envelope} give $r_1=s_0^\ast\le U_0$. Conversely, starting with $s_0^\ast=r_1\le U_0$, we obtain from~\eqref{eq:backward}
\[
 s_m^\ast=s_{m-1}^\ast+r_m\le U_{m-1}+r_m\le U_m\qquad(1\le m<q).
\]
Hence $\ssv^\ast$ satisfies both the numerical bounds and the trace recurrence. Corollary~\ref{th:simple} and Theorem~\ref{th:choice} give the first line. For prescribed $\ssv$, the remaining numerical bounds are exactly $s_m\le U_m$ for $1\le m<q$.

\step{Derive the lower bounds from equality of the local spaces}
After distributing $j$ evenly among $m$ variables, remove a largest entry. The other $m-1$ entries remain balanced and have sum $j-\ce{j/m}=\floor{(m-1)j/m}$. Repeating this operation leaves $h$ entries of sum $\sigma_h(m,j)$. In~\eqref{eq:inheritrow}, level $h$ contributes $s_h-\sigma_h(m,j)$ precisely when this sum is at most $r_h$. Level zero contributes $r$. Thus~\eqref{eq:orderp} becomes
\begin{equation}\label{eq:pj}
 p=1+H_m(j)=1+\max\{I_m(j),s_m-j\}\qquad(0\le j\le r_m).
\end{equation}
Write $F_i(p)=p+(d-i-1)\floor{p/2}$. At $p=2l$ and $p=2l+1$ the respective values are $(d+1-i)l$ and $(d+1-i)l+1$. For $p\ge1$ this gives
\[
 F_i(p)\le k-a\quad\Longleftrightarrow\quad p\le\Phi_i(a).
\]
The degree test for $u=0$ in~\eqref{eq:integer} is therefore $p\le\Phi_m(j)$. If this fails, $D_0<0$ and Lemma~\ref{th:endpoints} applies. With $i=m+u$, condition~\eqref{eq:shortendpoint} reads $F_i(p)\le k-a$, with $a=r_i+1$ for $j>0$ and $a=\max\{r_i+1,(i-m)(r_{m+1}+1)\}$ for $j=0$. Maximizing the allowed power over $m<i<q$ gives exactly~\eqref{eq:capacities}.
\par Since $j+p>s_m$, the inequality $j+p\le t_m$ is equivalent to $j+p\le T_m$. Thus a triple in~\eqref{eq:integer} exists at level $m$ exactly when some $0\le j\le r_m$ satisfies
\[
 1+\max\{I_m(j),s_m-j\}\le W_m(j).
\]
Excluding all such $j$ is equivalent to $s_m\ge L_m$. Proposition~\ref{th:envelope} and Theorem~\ref{th:integer} now give~\eqref{eq:intervals}.
\par Finally start with $t_0=r_1\le U_0$. If $t_{m-1}\le U_{m-1}$, then $L_m\le T_m\le U_m$. Every choice $s_m\in[L_m,U_m]$ gives $t_m\le U_m$. Induction proves that each interval is nonempty and every admissible choice can be continued to the last level.
\end{proof}
\sect{Degree bounds for fixed orders}
\begin{proof}[Proof of Corollary~\ref{th:window}]
Only the last numerical bound in~\eqref{eq:criterion} involves $k$, giving $k\ge K_-$. Assume the first $d-1$ bounds hold. Consider just the levels $1\le m<q$ with $s_m<t_m$. Put $p_j=1+H_m(j)$ and retain $F_i$ from the preceding proof. At each such level define
\[
 J_m=\max\{0\le j\le r_m:j+p_j\le t_m\}.
\]
By recursion $H_m(j)$ is nonincreasing in $j$ and $I_m(j)\le t_{m-1}$. For $0\le j<r_m$ we have $j+p_j\le\max(t_{m-1}+r_m,s_m+1)=t_m$. Hence $J_m$ is either $r_m$ or $r_m-1$. Write $J=J_m$.
The first line of~\eqref{eq:firstdegree} accounts for $u=0$. When $u>0$, retain the endpoint conditions $v=1$ and $v=u$. By Lemma~\ref{th:endpoints} these suffice if $D_0<0$. If $D_0\ge0$, the first line already detects a difference. For fixed $u>0$, both $F_{m+u}(p_j)$ and $j+u(r_{m+1}+1-j)$ are nonincreasing in $j$, so the second line only needs $j=J$. For each $k\ge K_-$ a triple in Theorem~\ref{th:integer} exists exactly when $k\ge K_+$. Any level with $s_m<t_m$ yields a finite upper endpoint by taking $j=0$ in the first line. Absence of such levels is equivalent to all active trace orders satisfying the recurrence.
\end{proof}
\sectionstart{Local dimensions and computational checks}\label{sec:checks}
\sect{Counting degrees of freedom on triangles and tetrahedra}
Take $r=1$. Table~\ref{tab:dim} uses the parameters in~\eqref{eq:min} and~\eqref{eq:star}. Entries count degrees of freedom per vertex, per edge, per triangular facet and in the cell interior. In two dimensions the triangle itself counts as the cell.
\begin{table}[!htb]\centering
\caption{Degrees of freedom of selected $C^1$ elements. A dash indicates an absent face type.}\label{tab:dim}
\begin{tabular}{@{}ccccrrrrr@{}}\toprule
$d$&$q$&$\old$&$k$&Vertex&Edge&Facet&Interior&Total\\\midrule
2&0&$(1,2)$&5&6&1&---&0&21\\
2&1&$(1,1)$&3&3&1&---&0&12\\
2&2&$(1,1)$&3&3&3&---&0&18\\\midrule
3&0&$(1,2,4)$&9&35&8&7&4&220\\
3&2&$(1,1,2)$&5&10&2&13&12&116\\
3&3&$(1,1,2)$&4&10&2&7&0&80\\\bottomrule
\end{tabular}
\end{table}
Consider the quartic macro-element on the full barycentric subdivision of a tetrahedron, with $\old=(1,1,2)$ and $\ssv=(1,2,3)$. The construction in Section~\ref{sec:lift} accounts for all $80$ degrees of freedom as follows.

At each vertex we take the value, three first partial derivatives and six second partial derivatives, giving $10$ degrees of freedom. On each edge $E$ the function trace is $C^3$ and the two first normal derivative traces are $C^2$. Computation gives $n_{E,0}=0$ and $n_{E,1}=1$. The vertex data at the two endpoints therefore determine the entire function trace on the edge. Each normal derivative requires one additional moment.

On each triangular face $F$ the function trace is $C^2$ and the first normal derivative trace is $C^1$. Since $n_{F,0}=1$ and $n_{F,1}=6$, once the edge and vertex data are given we still need one moment of the function and six of its first normal derivative. Finally $n_{K,0}=0$, so no interior degrees of freedom are needed. Thus
\[
 \dim \wt(K_q)=4\cdot10+6\cdot2+4\cdot7=80,\qquad \dim\raw(K_q)=124 .
\]
If $N_i$ counts the original faces of dimension $i$, then~\eqref{eq:count} gives global dimension $10N_0+2N_1+7N_2$. On a single macro-element the extra trace conditions reduce the dimension from $124$ to $80$. By Theorem~\ref{th:max}, among subspaces of $\raw(K_q)$ with the prescribed matching rule, any strict enlargement of $\starS(K_q)$ loses extendability on some conforming mesh.

\sect{Effect of trace regularity on local dimension}
Let $D_s,D_t$ denote the dimensions of $\wt(\widehat K_q)$ and $\Vt(\widehat K_q)$, respectively. Let $T$ be the matrix extracting the prescribed boundary data from the piecewise coefficients. Appending to $M(\tv)$ all rows of $T$ increases the rank by precisely the rank of the boundary map on $\Vt(\widehat K_q)$. Denote this increment by $B_t$. Then
\[
 B_t=\operatorname{rank}\begin{pmatrix} M(\tv)\\ T\end{pmatrix}
      -\operatorname{rank}M(\tv)
    =D_t-\dim\ker\bigl(T|_{\Vt(\widehat K_q)}\bigr).
\]
Table~\ref{tab:rank} lists examples on full barycentric subdivisions. When the numerical conditions of the extendability criterion hold, one can also compute, for each type of proper face $F$ and each normal order $j$, the bubble dimension $n_{F,j}$. The first two terms of~\eqref{eq:count} then provide an independent check of $B_t$.

\begin{table}[!htb]\centering
\caption{Local dimensions and ranks of the boundary restriction map for different trace orders. A dash indicates that the degree bound fails and the rank was not computed.}\label{tab:rank}
\small
\renewcommand{\arraystretch}{1.08}\begin{tabular}{ccccrrrl}
\toprule
$d=q$&$\old$&$k$&$(s_1,\ldots,s_{d-1})$&$D_s$&$D_t$&$B_t$&Outcome\\
\midrule
3&$(1,1,2)$&4&$(1,3)$&100&80&80&unequal spaces\\
3&$(1,1,2)$&4&$(2,2)$&86&80&80&unequal spaces\\
3&$(1,1,2)$&4&$(2,3)$&80&80&80&extendable\\
3&$(1,1,2)$&4&$(2,4)$&62&62&---&degree too low\\
3&$(1,1,2)$&5&$(2,3)$&212&212&188&extendable\\
3&$(1,1,2)$&5&$(2,4)$&194&194&170&extendable\\
3&$(1,1,2)$&5&$(3,4)$&122&122&98&extendable\\
3&$(1,1,2)$&5&$(4,2)$&94&88&64&unequal spaces\\
3&$(1,1,2)$&5&$(5,1)$&88&88&64&extendable\\
3&$(1,1,2)$&5&$(5,5)$&88&88&64&extendable\\
4&$(1,1,2,3)$&6&$(2,3,5)$&1140&1140&1020&extendable\\
4&$(1,1,2,3)$&7&$(2,3,6)$&2990&2990&2390&extendable\\
\bottomrule
\end{tabular}
\end{table}

In the first four rows, $(1,3)$ and $(2,2)$ satisfy the numerical conditions, yet their local dimensions exceed those after the recursion by $20$ and $6$, respectively. For $(2,4)$ the local spaces agree, but the degree is below the required $5$. Only $(2,3)$ passes both tests. In the four-dimensional examples the edge orders $5$ and $6$ give minimum degrees $6$ and $7$, respectively. The rank computations verify these parameters individually. The general conclusion about extendability uses Theorem~\ref{th:main}.
\sect{Two explicit trace functions}\label{sec:worked}
\begin{example}[One more derivative at the midpoint?]\label{ex:sextic}
On the full barycentric subdivision of a triangle take $\old=(2,3)$ and $k=6$. Each vertex carries derivatives through order three. Identify one edge with $[0,1]$. Prescribe zero at the left endpoint, one at the right endpoint and zero derivatives of orders one through three at both ends. The left piece must contain $x^4$. Obtain the right piece by reflection. To match through order five at the midpoint, we need a value of $1/2$ and zero second and fourth derivatives there on the left. Solving these three linear equations gives
\begin{equation}\label{eq:sextic}
 p(x)=30x^4-60x^5+32x^6,\qquad
 h(x)=\begin{cases}p(x),&0\le x\le1/2,\\
 1-p(1-x),&1/2\le x\le1.
 \end{cases}
\end{equation}
The factor $x^4$ in $p$ gives the endpoint conditions. By reflection, odd derivatives agree at the midpoint. Since $p(1/2)=1/2$ and $p''(1/2)=p^{(4)}(1/2)=0$, the function $h$ is $C^5$ there. The one-sided sixth derivatives are $\pm32\cdot6!$. Could a different $C^6$ function realize the same data? It would be a single polynomial of degree at most six. Its derivative would be divisible by $x^3(1-x)^3$ and have degree at most five, so it would vanish identically. This contradicts the different endpoint values.

Thus the data can be realized for $s_1=5$ but fail for $s_1=6$. More generally, $s_1=4,5$ both satisfy~\eqref{eq:construct}. For $j=0,1,2$ the normal derivative of order $j$ on the edge consists of two polynomials of degree at most $6-j$. There are $s_1-j+1$ matching conditions at the midpoint and $2(4-j)$ endpoint data in all. Lemma~\ref{th:lift} gives independence of the endpoint data, so
\[
 n_{E,j}=2(7-j)-(s_1-j+1)-2(4-j)=5+j-s_1 .
\]
Raising $s_1$ from $4$ to $5$ removes one moment from each of three components on every edge. The vertex data are unchanged. The boundary count drops from $30+3\cdot6=48$ to $30+3\cdot3=39$. Interior bubbles have zero boundary traces, so their space is unchanged. Exact elimination gives its dimension as $7$ and the two local dimensions as $55$ and $46$.
\end{example}

\begin{example}[Changing the normal derivative on a single facet]\label{ex:facet}
Take $d=3,q=2$, $\old=(1,1,2)$ and $k=5$. Each facet is split into three triangles and each edge remains intact. In barycentric coordinates $(x_1,x_2,x_3,y)$ let $F=\{y=0\}$ and $M=\min(x_1,x_2,x_3)$. A factor $y$ gives zero value on $F$ and allows a nonzero normal derivative there. To make the first derivatives vanish on the other three faces as well, put the factor inside an integral and replace it by $\min(z,y)$. This gains an order of vanishing as $M$ tends to zero. Specifically, set
\begin{equation}\label{eq:onefacet}
 U=\int_0^M (x_1-z)(x_2-z)\min(z,y)\,\mathrm dz,\qquad
 G=\int_0^M (x_1-z)(x_2-z)\,\mathrm dz .
\end{equation}
We first check membership for $s_1=2$. Each subtetrahedron fixes both the choice of $M$ and the ordering of $y$ and $M$. Splitting the integral at $z=y$ shows that $U$ has degree at most four. The difference across $y=M$ contains $(M-y)^2$. When the minimum switches between two of the $x_i$, at least one of $x_1-z$ and $x_2-z$ vanishes at an endpoint of the interval between the two upper limits. The difference of the integrals therefore vanishes at least quadratically in the difference of those limits. Hence $U$ is $C^1$. Near each vertex of $F$, the interval length, $\min(z,y)$ and at least one factor $x_i-z$ vanish to first order. Near the opposite vertex both factors do. Thus every piece has zero derivatives through order two at all four vertices.

On the three facets $x_i=0$ the bound $\min(z,y)\le z$ gives at least second-order vanishing of $U$. On $F$ we have $U=0$ and $D_nU|_F=(D_ny)G$ for the inward unit normal $n$, since $U=yG+O(y^2)$ near the relative interior of $F$. The constant $D_ny$ is nonzero. The function $G$ vanishes on all three edges of $F$ and belongs to $C^1(F)$ by the same comparison of upper limits. The only possibly nonzero boundary datum is therefore the normal derivative on $F$.

Near $x_1=x_3<x_2$, write $G_i$ for the polynomial obtained by replacing the upper limit in $G$ by $x_i$. Then
\[
 G_3-G_1=\int_{x_1}^{x_3}(x_1-z)(x_2-z)\,\mathrm dz
 =-\tfrac12(x_2-x_1)(x_3-x_1)^2+\tfrac13(x_3-x_1)^3 .
\]
The quadratic coefficient is nonzero, so $G$ fails to be $C^2$ along this interface. Raising $s_1$ to $3$ requires a $C^2$ normal trace within the facet and excludes $U$. Both choices admit conforming macro-elements. Exact elimination gives local dimensions $116$ and $80$ and boundary ranks $104$ and $68$, respectively. Both spaces have $12$ interior degrees of freedom. All $36$ lost degrees of freedom come from the four facets, nine per facet.
\end{example}
\sect{Checks of the two-cell counterexample and the lifting}
In Example~\ref{ex:wall}, imposing the local conditions on the $24\binom{7}{3}=840$ unknowns of the lower cell and imposing $C^1$ matching across the common face gives coefficient and augmented matrix ranks $773,774$, respectively. Adding second-order matching at the three shared vertices gives ranks $776,777$. First-order face matching alone already makes the augmented rank exceed the coefficient rank, so the system is inconsistent. The additional independent condition at each vertex is the pure second normal derivative. Indeed, if $Y_0=0$ describes the common face, the polynomials $Y_0^2Y_i^2$ for $i=1,2,3$ can vary those three derivatives independently without changing the first-order face data.

The program \texttt{verify.py} uses homogeneous monomials and integer row operations to compute ranks. The decisions from Theorem~\ref{th:integer} agree with the results for $40$ examples in dimensions two and three and two in dimension four. The script \texttt{integer\_checks.py} also compares $175980$ three-dimensional cases with~\eqref{eq:three} and enumerates exponents for $24605$ cases in dimensions four and five to check the use of~\eqref{eq:balance}. These enumerations test the implementation. The script \texttt{check\_counts.py} checks Table~\ref{tab:min} and \texttt{two\_cells.py} tests the lower-cell system in Example~\ref{ex:wall}.
The script \texttt{worked.py} checks the polynomial identities in Examples~\ref{ex:edge}, \ref{ex:sextic} and~\ref{ex:facet} over the rationals and uses the same integer elimination procedure to verify the dimensions and boundary ranks in the last two examples.
To check simultaneous truncation in several transverse directions, \texttt{verify\_lift4.py} uses $\old=(1,2,8,10)$ and $\alpha=(2,2,2)$. For $(\ell,k)=(1,17),(2,21)$ it compares the pieces of~\eqref{eq:lift} in all $120$ ordering regions and across all $240$ adjacent interfaces. A separate test checks the exponent estimates on $6720$ samples drawn with a fixed random seed. These finite computations check the implementation. The proof in Section~\ref{sec:prooflift} applies in arbitrary dimension.
\sect{A direct calculation of the dimension gap in the four-dimensional example}
We can check the two cases with $q=3$ in Example~\ref{ex:integer} using polynomials on triangles. On a triangular face $H$ of a four-simplex, let $Y_1,Y_2$ be the barycentric coordinates that vanish identically and write $W_1,W_2,W_3$ for the remaining coordinates. The smallest $W_i$ determines the piece of the three-way split of $H$. For $j=0,1$, every transverse monomial of order $j$ omits at least one $Y_i$. First restrict to the facet $Y_i=0$, then extract the coefficient of the other variable. Across an interface of $H$ the factor imposed by $C^{s_1}$ regularity on that facet involves only $W$. Thus the coefficient is still $C^{s_1}$ on $H$. Since $t_2=s_1+1$, the first-order coefficients already meet the requirement. Only the value trace needs checking.

Consider a piecewise polynomial of degree at most nine and class $C^{L-1}$ on the three-way split of a triangle, where $L=6$ or $7$. Use the affine coordinates $v=W_1-W_3$ and $w=W_2-W_3$. The three successive differences around the split sum to zero, giving
\[
 v^L A+w^L B+(v-w)^L C=0 ,
\]
where $A,B,C$ have degree at most $9-L$. Given $C$, the pair $A,B$ is unique because $2L>9$. The three differences determine the function modulo a single polynomial. By the proof of Lemma~\ref{th:sparse}, all terms of $C$ of degree less than $\floor{L/2}$ in $v,w$ vanish. For $L=7$ this forces $C=0$ and all three pieces agree. For $L=6$ only a homogeneous cubic in $v,w$ can remain. The possible exponents of $v$ in $(v-w)^6C$ are $0,1,2,3,6,7,8,9$. Setting $w=1$ and requiring a zero of multiplicity at least six at $v=1$ gives six independent constraints by the same Vandermonde determinant. Each triangle therefore contributes at most two extra degrees of freedom.

For $(s_1,s_2)=(5,5)$ define on the whole four-simplex
\[
 V_i=\int_0^{\min_l W_l}(W_i-t)^2\prod_{l\ne i}(W_l-t)^3\,\mathrm dt,
 \qquad i=1,2 .
\]
Both functions are $C^5$. On a face where one, two or three of the $W_l$ vanish identically, their vanishing orders are at least $3,6,9$, respectively. These bounds make all prescribed derivatives zero. Global $C^5$ regularity suffices on all other faces. Thus $V_i\in\wt(\widehat K_q)$, and both functions vanish on all other triangles. At $W_1=W_3<W_2$ the two differences have orders exactly six and seven, respectively. At $W_2=W_3<W_1$ the orders are reversed. Hence the two traces are linearly independent modulo global polynomials. Repeating this construction independently on each triangle gives
\[
 \dim\wt(\widehat K_q)-\dim\Vt(\widehat K_q)
 =\begin{cases}
 2\binom{5}{3}=20,&(s_1,s_2)=(5,5),\\
 0,&(s_1,s_2)=(6,5).
 \end{cases}
\]
This calculation uses only the three pieces on each triangle and their explicit extensions to the four-simplex.

\sectionstart{Discussion and open problems}\label{sec:end}
\sect{Matching across a face and smoothness within it}
Let $F$ be a common face of codimension $m$. The parameter $r_m$ specifies the highest order through which derivatives on $F$ must agree across adjacent macro-elements. The parameter $s_m$ prescribes the regularity of those derivatives upon restriction to $F$, measured within $F$. The geometry of neighboring cells links these two conditions. Holding $F$ fixed while moving an exterior vertex changes the slope at which an interface extends into the cell, while the prescribed derivatives remain unchanged. Equation~\eqref{eq:moving} gives the vanishing order required of the polynomial difference to accommodate all such slopes. A fixed mesh may offer only a few slopes for comparison, so the necessity proof does not immediately carry over to extension on that mesh alone.

Equation~\eqref{eq:min} gives the componentwise minimum of $\old$. The range of $\ssv$ also depends on existing relations between derivatives on different faces. Consider the full subdivision in three dimensions with $\old=(1,1,2)$. At degree four, the degree bound supplies upper bounds and the local space comparison gives lower bounds. Together they force $(s_1,s_2)=(2,3)$. At degree five, if $s_1=5$, the polynomial traces on the triangles determine all required edge derivatives. Varying $s_2$ then leaves the local space unchanged.

\sect{Finding trace orders at a given degree}
Consider the full subdivision in dimension four with $\old=(1,1,2,3)$ and the case in Table~\ref{tab:rank} with $k=6$. Using $\Delta=(0,1,1,2)$ in~\eqref{eq:upper} gives
\[
 (U_0,U_1,U_2,U_3)=(1,2,3,5).
\]
For example, $U_1=\min(3-r_2,5-r_2-r_3)=2$, where the two terms come from steps three and four. If $\wt$ is extendable, then $s_1\le2,s_2\le3,s_3\le5$. These bounds imply the hypotheses of Theorem~\ref{th:numbers}, which in turn requires $s_1\ge2$, $s_2\ge s_1+1$ and $s_3\ge s_2+2$. Thus in this four-dimensional case at minimum degree, $(2,3,5)$ is again the unique choice. For $k=7$ the last increment $\Delta_4=3$ ceases to give an upper bound. We still have $s_1=2,s_2=3$, while $s_3$ can be any integer at least $5$. Increasing the order beyond the polynomial degree no longer affects the space.

\sect{Extendability, local dimension and stability}
Theorem~\ref{th:max} compares spaces by inclusion under a fixed assembly rule. To minimize the interior degrees of freedom one must specify which boundary data and polynomials to retain. Another question is stability. Positive definiteness of the Gram matrix in Section~\ref{sec:lift} guarantees unique solvability of the moment equations. Uniform estimates on shape-regular families require bounds for the boundary lifting and the solution operator of the moment system.

\sect{Deciding extendability and computing bases}
Theorems~\ref{th:main} and~\ref{th:intervals} decide extendability by integer arithmetic alone. When the numerical bounds hold but the local spaces differ, formula~\eqref{eq:detector} or~\eqref{eq:explicitwitness} gives a function and a transverse order at which its trace lacks the required regularity. Computing the actual basis functions still requires bases of the bubble spaces $\mathcal N_{F,j}$.
Section~\ref{sec:basis} gives an elimination procedure. For general $q$, a direct description of the bases by monomial indices and a corresponding formula for $n_{F,j}$ remain open. Such a formula would evaluate the terms of~\eqref{eq:count} directly from the parameters.

\end{document}